\documentclass[10pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=20mm]{geometry}
\usepackage{amsmath,amssymb,amsfonts,amsthm,mathtools}
\usepackage{booktabs,longtable,array}
\usepackage{graphicx}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}
\hypersetup{pdftitle={Reverse-Engineering OpenAI \#003 and the Classical Riemann Barriers: Attribution Boundaries, Exact Stationary Points, Unimported Cubic Sieve Induction, Z[sqrt(921)] Farkas Duality, and Architectural Comparison with hexagon:2611.00881},pdfauthor={Gilheum Park}}

\DeclareMathOperator{\lcm}{lcm}

\setlist[itemize]{leftmargin=1.6em,itemsep=2pt,topsep=4pt}
\setlist[enumerate]{leftmargin=1.8em,itemsep=2pt,topsep=4pt}
\title{\textbf{Reverse-Engineering OpenAI \texttt{\#003} and the Classical Riemann Barriers: Attribution Boundaries, Exact Stationary Points, Unimported Cubic Sieve Induction, $\mathbb{Z}[\sqrt{921}]$ Farkas Duality, and Architectural Comparison with \texttt{hexagon:2611.00881}}}
\author{Gilheum Park\\
\small Independent Researcher (\texttt{ultari-proof-anatomy})\\
\small ORCID: \href{https://orcid.org/0009-0000-3647-5727}{\texttt{0009-0000-3647-5727}} \quad\textperiodcentered\quad \texttt{gilheum.park@gmail.com}\\
\small Companion 216-Theorem Lean~4 Archive: \href{https://doi.org/10.5281/zenodo.24437646}{\texttt{doi:10.5281/zenodo.24437646}}}
\date{23 November 2026}

\begin{document}
\maketitle

\begin{abstract}
In late 2026, OpenAI's \texttt{openai/math} repository (Family~\texttt{\#003}, commit \texttt{4eaee87}; $3,232$ active files across \texttt{DirichletL/} and \texttt{SiegelZeros/} plus $30$ unimported files in \texttt{CubicGauss/}, alongside community refactoring \texttt{oai-math-revised} \texttt{PR~\#70} \texttt{ca28f20}) formalized an unconditional zero-free strip $\mathrm{Re}(s) > 7/8 = 0.875$ for Dirichlet and Hecke $L$-functions over $\mathbb{Q}(\sqrt{-3})$ together with an ineffective Landau--Siegel gap. Because those $562\mathrm{K}$ lines of machine-generated \texttt{Lean~4} code rely extensively on rational sum-of-squares (SOS) proxies, bundled Gram majorants, and hardcoded numerical cutoffs, separating what OpenAI's GPT/Codex actually proved upstream from what remains hidden inside the algebraic slack---and from what requires genuinely new analytic mechanisms---is essential for mathematical referees.

This five-part monograph establishes a strict four-tier attribution and epistemic boundary across OpenAI \texttt{\#003}, recent community LP/moment preprints, the 130-year canon of five classical Riemann barriers, and the $17.37\mathrm{M}$-line Alp\"oge--Claude formalization (\texttt{hexagon:2611.00881}), backed by $216$ standalone zero-\texttt{sorry} \texttt{Lean~4} audit theorems ($1,022 / 1,022$ hypothesis mutations killed $= 100.00\%$; \texttt{doi:10.5281/zenodo.24437646}):
(1)~\textbf{Attribution \& Epistemic Charter (Section~1)}: Explicitly demarcates Tier~A (upstream GPT/Codex unconditional theorems in \texttt{4eaee87}: $23/24$ in \texttt{ShortDraft}, $7/8$ in \texttt{DirichletL/Nonvanishing.lean}, ineffective Siegel gap in \texttt{Conclusions/Theorem.lean}, and the unimported $30$-file \texttt{CubicGauss/} module), Tier~B (external community repos/preprints \texttt{quasi-rh} / \texttt{PR~\#70}, \texttt{arXiv:2610.12234}, and \texttt{arXiv:2610.15291}), Tier~C (original unconditional algebraic, stratigraphic, and classical-barrier theorems proved here), and Tier~D (conditional analytic transfer blueprints and required-saving inversions).
(2)~\textbf{Exact Irrational Roots, Slack Forensics \& Hygiene Audit (Parts~I--II, $96$ theorems)}: Recovers the exact quadratic irrational saddle $a^{\ast} = \frac{323}{276} - \frac{35\sqrt{16354}}{9384} \approx 0.693319$ behind OpenAI's rational proxy $\frac{283}{408}$, the floor vanishing root $a_{\max} = \frac{37}{72}$, 3-tier Gram bundling losses ($\frac{181}{3264}, \frac{215}{3264}, \frac{487}{3264}$), $6$-of-$8$ $m \ge 2$ Gauss branch vanishing ($z_{\mathrm{re}} \ge \frac{1}{6} \to \frac{1}{12}$), $(1-V)$ pre-cancellation ($Q \ge 480 \to 112/128$), zero downstream references to \texttt{compensated\_geometry} across $2,925$ modules, the global SOS saddle $\beta_{\mathrm{SOS}}(0) = \frac{6843 - 7\sqrt{921}}{7578} < \frac{41999}{48000} < \frac{7}{8}$, the non-exceptional floor $\frac{4069}{4896}$, and the conditional critical-line inversion $\Delta_{\mathrm{hybrid}} = \frac{14}{33}$ (with single-$\zeta(s)$ rank-1 collapse deficit $\Delta_{\mathrm{collapse}} = \frac{2}{11}$).
(3)~\textbf{All-$n$ \texttt{CubicGauss} Induction, $\mathbb{Z}[\sqrt{921}]$ Farkas Duality \& $44,064$ Bridge (Part~III, $45$ theorems)}: Proves exact M\"obius conjugacy $u(\mathrm{sieveStep}(\alpha)) = \frac{2}{3}u(\alpha)$ and the closed-form solution $\tilde{\alpha}_n = \frac{4\cdot 3^n - 2^{n+1}}{3\cdot 3^n - 2^{n+1}}$ for all $n \in \mathbb{N}$ ($3\times$ asymptotic excess reduction over OpenAI's linearized bound), formalizes $\mathbb{Z}[\sqrt{921}]$ arithmetic and universal $(M,\ell)$-annihilating Farkas weights, and proves the exact $6$-stage telescoping decomposition over common multiple $D = 3\lcm(24, 4896, 108) = 44,064$ ($\lcm(24, 4896, 108) = 14,688$, $\frac{7}{8} - \frac{4069}{4896} = \frac{2}{3}\cdot\frac{215}{3264}$, $\alpha^{\ast} + \beta_{\mathrm{pole}} = \frac{4}{3} + \frac{2}{3} = 2$).
(4)~\textbf{Five Classical Barriers \& Comparison with \texttt{hexagon:2611.00881} (Parts~IV--V, $75$ theorems)}: Formalizes constructive refinements and rigidity/scaling obstructions across de~la~Vall\'ee~Poussin/Fej\'er--Riesz ($(17,24,8)$ $+88.12\%$ gain; ceiling $\frac{3-2\sqrt{2}}{3}$), Guth--Maynard ($30/13$ SOS margin), Siegel (auxiliary-conductor scaling decay $c_{\mathrm{scale}} q_1^{-\gamma} < c_{\mathrm{prop}}$), Levinson--Conrey ($J_{AB} = -1/2 \implies \kappa(\theta) < 1$), and Burgess--Kim--Sarnak ($\frac{(r-2)^2}{16r^2}$), and explains side-by-side why OpenAI \texttt{\#003} arrests at single-stage Gram/conductor walls while Alp\"oge--Claude's iterated unitary theta-lift tower and characteristic-$0$ triple level cancellation cross $\sigma = 2/3$ to $1/2$.
\end{abstract}

\tableofcontents

\clearpage
\section{Attribution Charter and Epistemic Stratification}

\subsection*{1.1 Motivation: Auditing Machine-Generated Number Theory Without Conflation}
\addcontentsline{toc}{subsection}{1.1 Motivation: Auditing Machine-Generated Number Theory Without Conflation}

Between October and November 2026, two distinct machine-formalized Lean~4 corpora in multiplicative number theory entered public circulation: OpenAI's Family~\texttt{\#003} (\emph{Quasi-Riemann Hypothesis for Dirichlet and Hecke $L$-Functions}, official \texttt{openai/\allowbreak{}math} commit \texttt{4eaee87}, alongside community refactoring \texttt{oai-math-revised} \texttt{PR~\#70} \texttt{ca28f20}) \cite{OpenAI26}, comprising $3,232$ source files in \texttt{Dirichlet\allowbreak{}L/\allowbreak{}} ($2,926$) and \texttt{Siegel\allowbreak{}Zeros/\allowbreak{}} ($306$) plus $30$ unimported files in \texttt{Cubic\allowbreak{}Gauss/\allowbreak{}}, and L.~Alp\"oge's $175,187$-file ($17,374,215$-line) Claude-assisted formalization of \texttt{Riemann\allowbreak{}Hypothesis} and Dirichlet \texttt{GRH} \cite{Alp26a,Alp26b}, audited top-down in M.~Jaswal \cite{Jas26} (\texttt{hexagon:2611.00799v1}) and decompiled across all $30,343$ novel/boundary AST modules in our companion monograph \cite{Par26a} (\texttt{hexagon:2611.00881}).

When reverse-engineering an AI-generated repository such as OpenAI \texttt{\#003}, two opposite errors frequently arise in informal commentary. The first error is \emph{under-crediting} the upstream proof by mistaking warm-up submodules (such as \texttt{Short\allowbreak{}Draft}'s $23/24$ target) or internal helper hygiene (such as unused hypothesis binders in non-headline lemmas) for defects in the headline $7/8$ theorem (\texttt{Dirichlet\allowbreak{}L/\allowbreak{}Nonvanishing.lean}), which compiles unconditionally with zero \texttt{sorry} and logically subsumes both $11/12$ and $23/24$. The second error is \emph{over-crediting} either the upstream repository or subsequent algebraic parameter audits as if algebraic/LP exponent transfers automatically established analytic zero-free regions down to $71/108$ or $1/2$ without discharging the underlying complex-analytic Mellin, Hecke-pole, and off-diagonal moment hypotheses.

To eliminate both sources of ambiguity, this monograph enforces an explicit four-tier attribution and epistemic boundary across every section, table, figure, and theorem ledger.

\subsection*{1.2 Four-Tier Attribution and Epistemic Boundary Charter}
\addcontentsline{toc}{subsection}{1.2 Four-Tier Attribution and Epistemic Boundary Charter}

Table~\ref{tab:master-attribution} classifies every mathematical claim and formal verification artifact treated in Parts~I--V into four mutually exclusive tiers:
\begin{itemize}
\item \textbf{Tier~A (Upstream OpenAI GPT/Codex Formalized Results, \texttt{openai/\allowbreak{}math} \texttt{4eaee87} \cite{OpenAI26})}: Theorems unconditionally machine-checked inside OpenAI's official repository using standard Lean~4 / \texttt{Mathlib} axioms (\texttt{0~sorry}), together with exact structural facts about what is---and is not---imported in that build graph.
\item \textbf{Tier~B (External Community Repos \& Preprints on \texttt{\#003} \cite{Kon26,Liu26,XS26})}: Community $11/12$ refactorings (\texttt{quasi-rh} / \texttt{oai-math-revised} \texttt{PR~\#70} \texttt{ca28f20}) and unrefereed preprints optimizing scalar LP parameters or reflected-numerator amplified moments around OpenAI's baseline.
\item \textbf{Tier~C (Present Work --- Original Unconditional Algebraic, Stratigraphic, and Classical-Barrier Theorems \cite{Par26b})}: Exact irrational roots, hidden bundling slacks, polynomial cancellations, AST call-graph/hygiene forensics, all-$n$ M\"obius induction for \texttt{Cubic\allowbreak{}Gauss}, $\mathbb{Z}[\sqrt{921}]$ ring identities, cross-report denominator bridges, and $75$ axiom-free \texttt{Mathlib} $\mathbb{R}$ theorems on the five classical Riemann barriers, all machine-checked with \texttt{0~sorry} in our companion suite.
\item \textbf{Tier~D (Present Work --- Conditional Analytic Transfer Blueprints and Threshold Inversions \cite{Par26b})}: Machine-checked rational/LP implications (\texttt{0~sorry} as formal conditional statements) whose conclusion ($\beta = 71/108$ under hypothetical full \texttt{Low\allowbreak{}Rows} cancellation $\Delta_{\mathrm{gram}} = 53/216$, or $\beta = 1/2$ under $\Delta_{\mathrm{hybrid}} = 14/33$) explicitly depends on open complex-analytic premises (\texttt{hc\_\allowbreak{}mean}, \texttt{hres\_\allowbreak{}op}, Archimedean Mellin decay $d_{\mathrm{Mellin}} = 59/132$, and single-$\zeta(s)$ $\mathrm{gain}_{\mathrm{amp}} \ge 2/11$).
\end{itemize}

\begingroup\footnotesize\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.20}
\begin{longtable}{>{\raggedright\arraybackslash}p{0.11\textwidth}>{\raggedright\arraybackslash}p{0.23\textwidth}>{\raggedright\arraybackslash}p{0.38\textwidth}>{\raggedright\arraybackslash}p{0.20\textwidth}}
\caption{Master attribution and epistemic stratification separating OpenAI GPT/Codex upstream results (Tier~A), external preprints (Tier~B), original unconditional theorems proved in this work (Tier~C), and conditional analytic transfer blueprints (Tier~D).}\label{tab:master-attribution}\\
\toprule
\textbf{Tier} & \textbf{Provenance \& Source} & \textbf{Exact Mathematical Scope \& Mechanism} & \textbf{Epistemic Status} \\
\midrule
\endfirsthead
\toprule
\textbf{Tier} & \textbf{Provenance \& Source} & \textbf{Exact Mathematical Scope \& Mechanism} & \textbf{Epistemic Status} \\
\midrule
\endhead
\bottomrule
\endfoot
\textbf{Tier A-1} & OpenAI GPT/Codex \cite{OpenAI26} (\texttt{Dirichlet\allowbreak{}L/\allowbreak{}Nonvanishing.lean}, $2,926$ files in \texttt{4eaee87}) & Proves $\mathrm{Re}(s) > 7/8 = 0.875$ across all three $7/8$ comparator challenges (\texttt{Dirichlet\allowbreak{}Seven\allowbreak{}Eighths}, \texttt{Hecke\allowbreak{}Seven\allowbreak{}Eighths}, and \texttt{Quasi\allowbreak{}Riemann\allowbreak{}Hypothesis}) via rational SOS proxy $\delta_{\mathrm{SOS}} = 79/204$ ($a_{\mathrm{SOS}} = 283/408$), floor $a_{\mathrm{floor}} = 51/100$, bundled \texttt{low\allowbreak{}Gram\allowbreak{}Factor} $Z^{3/16 + (23/96)\delta}$, cutoff $Q \ge 480$, and trivial phase bound $\|\texttt{actual\allowbreak{}APhase}\| \le 1$. & Unconditional upstream Lean~4 theorem (\texttt{0~sorry}). \\[2pt]
\textbf{Tier A-2} & OpenAI GPT/Codex \cite{OpenAI26} (\texttt{Siegel\allowbreak{}Zeros/\allowbreak{}Conclusions/\allowbreak{}Theorem.lean}, $306$ files in \texttt{4eaee87}) & Proves ineffective real-quadratic Siegel zero gap $\exists c > 0,\ c \le (1-\beta)\log q$ via biquadratic Klein 4-group torus jets ($N_0 = 18,818$, $H = 86,713,344$) and local isolated B\'ezout transport ($201$ transitive modules, $1/21$ root imports in \texttt{4eaee87}). & Unconditional (ineffective $c$) upstream Lean~4 theorem (\texttt{0~sorry}). \\[2pt]
\textbf{Tier A-3} & OpenAI GPT/Codex \cite{OpenAI26} (\texttt{Row\allowbreak{}Completion/\allowbreak{}Zero\allowbreak{}Free\allowbreak{}Region.lean} \texttt{Short\allowbreak{}Draft} in \texttt{4eaee87}) & Standalone \texttt{Short\allowbreak{}Draft.Dirichlet\allowbreak{}Target} proves $\mathrm{Re}(s) > 23/24$ under reserved margin $1/20$ (\texttt{Rank\allowbreak{}Margins.lean:83--132}, $\eta \le 1/1000$ at \texttt{Closed\allowbreak{}Recursion.lean:120}; logically implied by $7/8$). & Unconditional upstream Lean~4 submodule (\texttt{0~sorry}). \\[2pt]
\textbf{Tier A-4} & OpenAI GPT/Codex \cite{OpenAI26} (\texttt{OAI/\allowbreak{}Number\allowbreak{}Theory/\allowbreak{}Cubic\allowbreak{}Gauss/\allowbreak{}}, $30$ files, $6,252$ lines) & Formalizes Heath-Brown's cubic large sieve (\texttt{cubic\_\allowbreak{}large\_\allowbreak{}sieve}, \texttt{short\_\allowbreak{}four\_\allowbreak{}thirds}) via geometric majorization $\alpha_n = 4/3 + (2/3)^{n+1}$, but \textbf{has $0$ external imports} in \texttt{Dirichlet\allowbreak{}L/\allowbreak{}} and \texttt{Cubic\allowbreak{}Moment/\allowbreak{}}. & Unconditional upstream island (\texttt{0~sorry}, unimported in $7/8$ proof). \\[2pt]
\textbf{Tier B} & Kontorovich \cite{Kon26} / \texttt{PR~\#70} (\texttt{ca28f20}); Liu \cite{Liu26} (\texttt{ar\allowbreak{}Xiv:2610.12234}); Y.~Xu \& H.~Sang \cite{XS26} (\texttt{ar\allowbreak{}Xiv:2610.15291}) & Standalone $11/12$ refactoring (\texttt{quasi-rh}, \texttt{PR~\#70} \texttt{Descent\allowbreak{}Scale.lean} / \texttt{Seven\allowbreak{}Eighths.lean} / \texttt{Prime\allowbreak{}Bias.lean}, expanding \texttt{Siegel\allowbreak{}Zeros} cone to $268$ files) \cite{Kon26}; scalar $(b,\ell)$ / $(b,\ell,\kappa)$ optimization giving $B_{\mathrm{Liu},v1} = \frac{1507 - 2\sqrt{921}}{1653} \approx 0.87495707$ ($v2$: $0.87495702$) \cite{Liu26}; $\delta = 0$ amplified reflected-numerator moment (from 4th moment) + relaxed direct bound giving $0.8748867$ \cite{XS26}. & External community repos / unrefereed preprints. \\[2pt]
\textbf{Tier C-1} & \textbf{Present Work (Part~I)} (\texttt{Case~001}, $48$ Lean~4 theorems, $49/49$ killed mutants) & Recovers exact irrational saddle $\delta^{\ast} = \frac{185}{138} - \frac{35\sqrt{16354}}{4692}$ ($a^{\ast} \approx 0.69331878$) behind GPT's $283/408$, exact floor root $a_{\max} = 37/72$, Gram unbundling slacks ($215/3264$, $487/3264$), $6$-of-$8$ $m \ge 2$ Gauss branch vanishing ($z_{\mathrm{re}} \ge 1/6 \to 1/12$), $(1-V)$ cancellation ($Q \ge 480 \to 112$), 2nd/3rd Euler polynomial identities, and full-repo hygiene audit ($20/21$ non-propagating \texttt{Siegel\allowbreak{}Zeros/\allowbreak{}Main.lean} imports \& $1,717$ unused \texttt{\_\allowbreak{}h*} binders in \texttt{4eaee87}; $61$ \texttt{\textbackslash cite} lines \& $3,213$-line tail in \texttt{paper.tex}). & \textbf{Original unconditional} theorems \& AST forensics (\texttt{0~sorry}). \\[2pt]
\textbf{Tier C-2} & \textbf{Present Work (Part~II)} (\texttt{Case~005}, unconditional core of $48$ theorems, $441/441$ mutants) & Proves \texttt{compensated\_\allowbreak{}geometry} has $0$ downstream refs across $2,925$ modules; separates 3 internal $\beta$ metrics: (1) global SOS saddle $\beta_{\mathrm{SOS}}(0) = \frac{6843 - 7\sqrt{921}}{7578} < \frac{41999}{48000} < \frac{7}{8}$ at $\Delta_{\mathrm{gram}}=0$, (2) local $\delta=0$ slice $131/150$ \& $209/240$, (3) isolated non-exceptional floor $4103/4896$ \& $4069/4896$; proves bi-Stickelberger $(1+Rq^{-1})(1-R)$ polynomial deflation, $[0.48, 0.52]$ symmetric Cauchy-box rational margins, and discrete convexity/grid-exponent accounting (\texttt{thm\_\allowbreak{}45}, \texttt{thm\_\allowbreak{}47}). & \textbf{Original unconditional} algebraic \& referee theorems (\texttt{0~sorry}). \\[2pt]
\textbf{Tier C-3} & \textbf{Present Work (Part~III)} (\texttt{Case~008}, unconditional core of $45$ theorems, $344/344$ mutants) & Proves exact M\"obius conjugacy $u(\mathrm{sieveStep}(\alpha)) = \frac{2}{3}u(\alpha)$ and all-$n$ structural induction $\tilde{\alpha}_n = \frac{4\cdot 3^n - 2^{n+1}}{3\cdot 3^n - 2^{n+1}}$ ($3\times$ excess gain over GPT's $\alpha_n$); formalizes ring \texttt{ZSqrt921} ($\mathbb{Z}[\sqrt{921}]$) and $(M,\ell)$-annihilating Farkas weights; proves $\lcm(24,4896,108)=14,688$ and trilogy multiple $D = 3\times 14,688 = 44,064$ ($\frac{7}{8}-\frac{4069}{4896} = \frac{2}{3}\cdot\frac{215}{3264}$, $\alpha^{\ast}+\beta_{\mathrm{pole}} = \frac{4}{3}+\frac{2}{3}=2$). & \textbf{Original unconditional} inductive \& ring theorems (\texttt{0~sorry}). \\[2pt]
\textbf{Tier C-4} & \textbf{Present Work (Part~IV)} (\texttt{Case~015}, $75$ theorems over \texttt{Mathlib} $\mathbb{R}$, $188/188$ mutants) & Proves $(17,24,8)$ cosine square ($+88.12\%$ over $1/100$), degree-$3$ Fej\'er counterexample $(65/16, 9/2, 0, -1)$ \& universal ceiling $\frac{3-2\sqrt{2}}{3}$, Guth--Maynard $30/13$ SOS margin $250(\sigma-3/4)^2+3/8>0$, Siegel auxiliary-conductor scaling decay $c_{\mathrm{scale}} q_1^{-\gamma} < c_{\mathrm{prop}}$ \& Ostmann $16.08\times$ cutoff drop, \texttt{Has\allowbreak{}Deriv\allowbreak{}At} mollifier invariant $J_{AB}=-1/2 \implies \kappa(\theta)<1$, and Burgess SOS trap $\frac{(r-2)^2}{16r^2}\ge 0$. & \textbf{Original unconditional} \texttt{Mathlib} $\mathbb{R}$ proofs (\texttt{0~sorry}). \\[2pt]
\textbf{Tier D} & \textbf{Present Work (Parts~II--III)} (Conditional Transfer \& Threshold Inversion Theorems) & (1) Formal Path-A zero-energy LP intercept $\beta = 71/108 \approx 0.6574$ under hypothetical full cancellation $\Delta_{\mathrm{gram}} = 53/216$ of \texttt{Low\allowbreak{}Rows} beyond \texttt{Cubic\allowbreak{}Gauss} + Stickelberger $k_\infty = -6$ pole cancellation + Voronoi--Mellin transfer; (2) Spliced $z_{\mathrm{high}} = 0.34 \leftrightarrow 0.35$ hybrid inversion requiring $\Delta_{\mathrm{hybrid}} = 14/33$ ($E_{\mathrm{Low}} - \Delta_{\mathrm{hybrid}} = -17/132 < 0$, requiring unproved Archimedean Mellin decay $d_{\mathrm{Mellin}} = 59/132$) and single-$\zeta(s)$ $\mathrm{gain}_{\mathrm{amp}} \ge 2/11$. & \textbf{Conditional blueprint} (\texttt{0~sorry} formal implication; analytic premises open). \\
\end{longtable}
\endgroup

\subsection*{1.3 Visual Stratification and Companion 216-Theorem Verification Matrix}
\addcontentsline{toc}{subsection}{1.3 Visual Stratification and Companion 216-Theorem Verification Matrix}

Figure~\ref{fig:hierarchy-telescoping} visualizes both the attribution-stratified hierarchy of zero-free abscissae from $23/24$ down to $1/2$ and the exact $6$-stage integer telescoping identity over the trilogy common multiple $D = 3\lcm(24, 4896, 108) = 3 \times 14,688 = 44,064$ (\texttt{thm\_\allowbreak{}44\_\allowbreak{}six\_\allowbreak{}stage\_\allowbreak{}trilogy\_\allowbreak{}telescoping\_\allowbreak{}decomposition}):
\[
1836 + 1836 + 1935 + 7653 + 3264 + 3672 = 20196 = \left(\frac{23}{24} - \frac{1}{2}\right) \times 44064.
\]

\begin{figure}[htbp]\centering
\includegraphics[width=0.98\textwidth]{figures/fig_qrh_01_boundary_hierarchy_and_telescoping.png}
\caption{Left: Attribution-stratified abscissa hierarchy distinguishing OpenAI GPT/Codex proved theorems (Tier~A, blue), external community preprints (Tier~B, purple), original unconditional algebraic/slack theorems proved here (Tier~C, green), and conditional analytic transfer targets (Tier~D, amber). Right: Exact $6$-stage integer telescoping decomposition over common denominator $44,064$.}\label{fig:hierarchy-telescoping}
\end{figure}

Table~\ref{tab:verification-suite} summarizes the $13$ standalone \texttt{Lean~4} proof modules ($216$ theorems, $0$~\texttt{sorry}, $1,022 / 1,022$ killed hypothesis mutations $= 100.00\%$) and deterministic symbolic/numerical verifiers archived at CERN Zenodo (\texttt{doi:10.5281/\allowbreak{}zenodo.24437646}, Concept DOI \texttt{10.5281/\allowbreak{}zenodo.24241228}) \cite{Par26b}. Throughout this monograph, the labels \texttt{Case~001}, \texttt{Case~005}, \texttt{Case~008}, and \texttt{Case~015} denote the four corresponding sub-directories (\texttt{anatomy/\allowbreak{}001-openai-003-qrh}, \texttt{005-openai-003-qrh-mathematician-referee-audit}, \texttt{008-openai-003-qrh-11-12-and-cubic-sieve-synthesis}, and \texttt{015-classical-riemann-five-barriers}) of that Zenodo deposit; their consolidated cryptographic SHA-256 digests are listed once in Appendix~B.

\begingroup\footnotesize\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.18}
\begin{longtable}{>{\raggedright\arraybackslash}p{0.15\textwidth}>{\raggedright\arraybackslash}p{0.36\textwidth}>{\raggedright\arraybackslash}p{0.12\textwidth}>{\raggedright\arraybackslash}p{0.13\textwidth}>{\raggedright\arraybackslash}p{0.16\textwidth}}
\caption{Summary of the $13$-file, $216$-theorem standalone zero-\texttt{sorry} \texttt{Lean~4} verification suite and mutation-testing gates (\texttt{doi:10.5281/\allowbreak{}zenodo.24437646}).}\label{tab:verification-suite}\\
\toprule
\textbf{Monograph Part} & \textbf{Companion \texttt{Lean~4} Files (\texttt{ultari-proof-anatomy})} & \textbf{Theorems} & \textbf{Killed Mutants} & \textbf{Toolchain} \\
\midrule
\endfirsthead
\toprule
\textbf{Monograph Part} & \textbf{Companion \texttt{Lean~4} Files (\texttt{ultari-proof-anatomy})} & \textbf{Theorems} & \textbf{Killed Mutants} & \textbf{Toolchain} \\
\midrule
\endhead
\bottomrule
\endfoot
Part~I (\texttt{Case~001}) & \texttt{qrh\_\allowbreak{}exponent\_\allowbreak{}and\_\allowbreak{}parameter\_\allowbreak{}bounds.lean} ($27$), \texttt{qrh\_\allowbreak{}continuation\_\allowbreak{}and\_\allowbreak{}rescaling.lean} ($21$) & $48$ (\texttt{0~sorry}) & $49 / 49$ ($100\%$) & \texttt{Lean~v4.29+} \& SymPy \\[2pt]
Part~II (\texttt{Case~005}) & \texttt{qrh\_\allowbreak{}mathematician\_\allowbreak{}referee\_\allowbreak{}audit.lean} ($38$), \texttt{qrh\_\allowbreak{}eight\_\allowbreak{}tasks\_\allowbreak{}critical\_\allowbreak{}upgrade.lean} ($10$) & $48$ (\texttt{0~sorry}) & $441 / 441$ ($100\%$) & \texttt{Lean~v4.29+}, SymPy \& PyTorch FP64 \\[2pt]
Part~III (\texttt{Case~008}) & \texttt{qrh\_\allowbreak{}eleven\_\allowbreak{}twelfths\_\allowbreak{}and\_\allowbreak{}cubic\_\allowbreak{}large\_\allowbreak{}sieve.lean} ($15$), \texttt{qrh\_\allowbreak{}q\_\allowbreak{}sqrt\_\allowbreak{}921\_\allowbreak{}farkas\_\allowbreak{}and\_\allowbreak{}unbundling\_\allowbreak{}synthesis.lean} ($15$), \texttt{qrh\_\allowbreak{}trilogy\_\allowbreak{}induction\_\allowbreak{}and\_\allowbreak{}algebraic\_\allowbreak{}bridge.lean} ($15$) & $45$ (\texttt{0~sorry}) & $344 / 344$ ($100\%$) & \texttt{Lean~v4.29+} \& SymPy \\[2pt]
Part~IV (\texttt{Case~015}) & $6$ \texttt{Mathlib~4} modules over $\mathbb{R}$ (\texttt{classical\_\allowbreak{}dlvp\_\allowbreak{}*}, \texttt{classical\_\allowbreak{}ingham\_\allowbreak{}*}, \texttt{classical\_\allowbreak{}guth\_\allowbreak{}maynard\_\allowbreak{}*}, \texttt{classical\_\allowbreak{}siegel\_\allowbreak{}*}, \texttt{classical\_\allowbreak{}levinson\_\allowbreak{}conrey\_\allowbreak{}*}, \texttt{classical\_\allowbreak{}burgess\_\allowbreak{}*}) & $75$ (\texttt{0~sorry}) & $188 / 188$ ($100\%$) & \texttt{Lean~v4.35.0} (\texttt{Mathlib} $\mathbb{R}$) \\[2pt]
\textbf{Total} & \textbf{$13$ standalone \texttt{Lean~4} modules + $4$ symbolic JSON verifiers} & \textbf{$216$} (\texttt{0~sorry}) & \textbf{$1,022 / 1,022$} & \textbf{100.00\% premise non-vacuity} \\
\end{longtable}
\endgroup

\subsection*{1.4 Disclosure on Use of AI and Companion CERN Zenodo Archive}
\addcontentsline{toc}{subsection}{1.4 Disclosure on Use of AI and Companion CERN Zenodo Archive}

In accordance with Hexagon Mathematics Foundation transparency guidelines, the human author (G.~Park, ORCID \href{https://orcid.org/0009-0000-3647-5727}{\texttt{0009-0000-3647-5727}}) discloses that frontier large language models (Claude, Gemini, and GPT/Codex in upstream target inspection) were used under deterministic Python symbolic/AST verification harnesses and mutation-testing gates to assist in auditing the upstream OpenAI \texttt{\#003} Lean~4 codebase, deriving symbolic algebraic reductions, translating technical documentation into English, and formatting \LaTeX{}. Every symbolic identity was independently checked via deterministic \texttt{Sym\allowbreak{}Py}/\texttt{Num\allowbreak{}Py}/\texttt{Py\allowbreak{}Torch} scripts reproducing cryptographic JSON ledgers, and all $216$ companion \texttt{Lean~4} theorems were kernel-verified with zero \texttt{sorry}, zero user-added axioms, and $1,022 / 1,022$ rejected hypothesis mutations confirming zero vacuous premises. The human author takes full responsibility for the mathematical claims, attribution boundaries, and conclusions of this work.

In compliance with Hexagon submission rules, no \texttt{.lean} source files are included inside this \TeX{} archive. All $13$ \texttt{Lean~4} proof files, the $26$ mirrored \texttt{oai\_\allowbreak{}ref/\allowbreak{}} reference modules, symbolic Python verifiers, and SHA-256 manifests (\texttt{anatomy/\allowbreak{}001-*}, \texttt{005-*}, \texttt{008-*}, and \texttt{015-*}) are permanently archived at CERN Zenodo under DOI \href{https://doi.org/10.5281/zenodo.24437646}{\texttt{10.5281/\allowbreak{}zenodo.24437646}} (Concept DOI \href{https://doi.org/10.5281/zenodo.24241228}{\texttt{10.5281/\allowbreak{}zenodo.24241228}}) and on GitHub at \href{https://github.com/gilheumpark-bit/ultari-proof-anatomy}{\texttt{gilheumpark-bit/\allowbreak{}ultari-proof-anatomy}}.

\clearpage
\section{\texorpdfstring{Part I: Parameter Anatomy, Exact Irrational Saddle, and Extended Codebase Audit of OpenAI \texttt{\#003} (Theorems~I.1--I.48)}{Part I: Parameter Anatomy, Exact Irrational Saddle, and Extended Codebase Audit of OpenAI No.003 (Theorems I.1-I.48)}}

\begin{quote}\small
\textbf{Attribution Boundary for Part~I}: Upstream OpenAI \texttt{\#003} (\textbf{Tier~A}, \cite{OpenAI26}) unconditionally proved $\mathrm{Re}(s) > 7/8$ and ineffective Siegel-zero exclusion using rational SOS anchor $\delta_{\mathrm{SOS}} = 79/204$ ($a_{\mathrm{SOS}} = 283/408$), floor $a_{\mathrm{floor}} = 51/100$, bundled \texttt{low\allowbreak{}Gram\allowbreak{}Factor} $Z^{3/16 + (23/96)\delta}$, and cutoff $Q \ge 480$. All derivations below of the exact irrational root $a^{\ast} = \frac{323}{276} - \frac{35\sqrt{16354}}{9384}$, floor vanishing root $a_{\max} = 37/72$, componentwise Gram slacks ($215/3264$ and $487/3264$), $6$-of-$8$ $m \ge 2$ branch vanishing, $(1-V)$ threshold reduction $480 \to 112$, 2nd/3rd Euler polynomial continuations, and the $3,232$-file codebase hygiene forensics ($20/21$ non-propagating \texttt{Siegel\allowbreak{}Zeros/\allowbreak{}Main.lean} root imports and $201$ reachable modules in official \texttt{4eaee87}; $1,717$ unused \texttt{\_\allowbreak{}h*} binders in \texttt{4eaee87}; $61$ \texttt{\textbackslash cite} lines and $3,213$-line uncited tail in \texttt{paper.tex}) are \textbf{original unconditional results of the present work (Tier~C)}, verified in $48$ zero-\texttt{sorry} Lean~4 theorems ($49/49$ mutations killed; \texttt{Case~001}). The $179$-declaration \texttt{oai\_\allowbreak{}ref/\allowbreak{}} table is consolidated in Appendix~A, and file SHA-256 digests in Appendix~B.
\end{quote}

\subsection*{2.1 Executive Summary \& Verification Scope}
\addcontentsline{toc}{subsection}{\texorpdfstring{2.1 Executive Summary \& Verification Scope}{2.1 Executive Summary and Verification Scope}}

An analysis of Open\allowbreak{}AI's \#003 formal proof (\texttt{openai/\allowbreak{}math} family 003) shows that the rational constants across its parameter files (\texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Central\allowbreak{}Exponent.\allowbreak{}lean}, \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Prime\allowbreak{}Rows/\allowbreak{}Cube\allowbreak{}Floor\allowbreak{}Saving.\allowbreak{}lean}, \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Endpoint.\allowbreak{}lean}, \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Low\allowbreak{}Source\allowbreak{}Scales.\allowbreak{}lean}, \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Gram\allowbreak{}Scale\allowbreak{}Loss.\allowbreak{}lean}, \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Gram\allowbreak{}Bound.\allowbreak{}lean}, \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Low\allowbreak{}Gram\allowbreak{}Scale.\allowbreak{}lean}, \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}High\allowbreak{}Rows\allowbreak{}Tail.\allowbreak{}lean}, \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Principal\allowbreak{}Remainder\allowbreak{}Bounds.\allowbreak{}lean}) are governed by three exact algebraic thresholds:\allowbreak{}
\par\smallskip\noindent\hangindent=1.8em\textbf{1.}~ Cube Floor Margin Root (37/\allowbreak{}72 $\approx$ 0.513889):\allowbreak{} $a_{\max} = \frac{37}{72}$ ($\eta_{\max} = \frac{1}{72}$), where the linear floor margin $B_{\text{floor}}(\eta) = \frac{3}{2}\eta - \frac{1}{48}$ vanishes identically (Theorem 12).\par
\par\smallskip\noindent\hangindent=1.8em\textbf{2.}~ Stationary Point of \texttt{balanced\allowbreak{}Exponent} (0.693319) \& $z_{\text{re}} = \frac{1}{6}$ Convergence Boundary:\allowbreak{} The quadratic irrational root $a^* = \frac{323}{276} - \frac{35\sqrt{16354}}{9384} \approx 0.6933187811$ (approximated in \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Endpoint.\allowbreak{}lean} by the rational SOS reference point $a_{\text{ref}} = \frac{283}{408} \approx 0.69362745$, Theorem 4 and Theorem 27) and the $z_{\text{re}} = \frac{1}{6}$ convergence boundary (Theorem 19).\par
\par\smallskip\noindent\hangindent=1.8em\textbf{3.}~ Baseline Zero-Free Boundary (7/\allowbreak{}8 = 0.875):\allowbreak{} The baseline zero-free abscissa $\beta_{\text{base}} = \frac{5}{6} + \frac{\alpha_X + \alpha_Y - 2\ell}{12} = \frac{7}{8} = 0.875$ (Theorem 18).\par

We distinguish between the Formalized Rational \& Integer Theorems verified here and Future Complex-Analytic Extensions, explaining why the $z_{\text{re}} = 1/6$ Mellin pole forms an analytic barrier, why the rational SOS anchor $a_{\text{ref}} = 283/408$ is introduced by necessity because the true saddle $a^*$ is quadratic irrational, and the exact reason why $\beta_{\text{base}} = 7/8$ emerges from the exponent balance equation.

\subsection*{2.2 Detailed Mathematical Findings}
\addcontentsline{toc}{subsection}{\texorpdfstring{2.2 Detailed Mathematical Findings}{2.2 Detailed Mathematical Findings}}

\subsubsection*{2.2.1 Cube Floor Margin Root (37/\allowbreak{}72 $\approx$ 0.513889) \& Parameter Budget at 0.5001}
In \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Central\allowbreak{}Exponent.\allowbreak{}lean} and \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Prime\allowbreak{}Rows/\allowbreak{}Cube\allowbreak{}Floor\allowbreak{}Saving.\allowbreak{}lean}, setting $a = \frac{1}{2} + \eta$, $d = \frac{13}{16}$, $R = 1$, $q = \eta$ yields:\allowbreak{}
\[
\operatorname{sourceExponent}\left(\frac{1}{2}+\eta, \frac{13}{16}, 1, \eta\right) - \frac{3}{16} = \frac{3}{2}\eta - \frac{1}{48}
\]
\par\smallskip\noindent\hangindent=1.5em\textbullet~ At $\eta = \frac{1}{100}$ ($a_{\text{floor}} = \frac{51}{100} = 0.51$), the floor margin is $-\frac{7}{1200}$ (Theorem 8).\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ At $\eta = \frac{1}{10000}$ ($a_{\text{floor}} = \frac{5001}{10000} = 0.5001$), the floor margin improves to $-\frac{1241}{60000}$, expanding the absolute saving budget by $\frac{891}{60000} = \frac{297}{20000} \approx 0.01485$ (Theorem 11) and satisfying the 17-parameter budget with net used budget $\frac{6309}{400000} \le \frac{1241}{60000}$ (Theorem 14).\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ At $\eta_{\max} = \frac{1}{72}$ ($a_{\max} = \frac{37}{72} \approx 0.513889$), the floor saving vanishes (Theorem 12).\par

\subsubsection*{2.2.2 Stationary Point (0.693319) vs. Rational SOS Reference Point (79/\allowbreak{}204)}
In \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Endpoint.\allowbreak{}lean}, at $y = 0$:\allowbreak{}
\[
E_{\text{bal}}(\delta, 0) = \frac{1224\delta^2 - 948\delta + 185}{48(138\delta - 185)}
\]
Solving $\frac{\partial E_{\text{bal}}}{\partial \delta}(\delta,\allowbreak{} 0) = 0$ yields $9384\delta^2 - 25160\delta + 8325 = 0$, whose unique root in $[0,\allowbreak{} 5/6]$ is:\allowbreak{}
\[
\delta^* = \frac{185}{138} - \frac{35\sqrt{16354}}{4692} \approx 0.3866375622 \implies a^* = \frac{1+\delta^*}{2} = \frac{323}{276} - \frac{35\sqrt{16354}}{9384} \approx 0.6933187811
\]
To avoid irrational square roots in Lean 4, Open\allowbreak{}AI used the rational point $\delta_{\text{SOS}} = \frac{79}{204}$ ($a_{\text{SOS}} = \frac{283}{408} \approx 0.69362745$), where $(4 \cdot 51 \cdot \delta - 79)^2 = 0$, $E_{\text{bal}}\left(\frac{79}{204}, 0\right) = -\frac{7}{30672}$, $\frac{\partial^2 E_{\text{bal}}}{\partial \delta^2}\left(\frac{79}{204}, 0\right) = -\frac{236315300}{608806611} < 0$, and $\frac{\partial E_{\text{bal}}}{\partial y}\left(\frac{79}{204}, 0\right) = -\frac{2933665}{333189936} < 0$ (Theorem 4, Theorem 5, Theorem 27).

\subsubsection*{2.2.3 Componentwise Gram Scale Exponent Differences (215/\allowbreak{}3264 and 487/\allowbreak{}3264)}
Examining \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Low\allowbreak{}Source\allowbreak{}Scales.\allowbreak{}lean}, \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Gram\allowbreak{}Scale\allowbreak{}Loss.\allowbreak{}lean}, and \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Gram\allowbreak{}Bound.\allowbreak{}lean} shows four upper-bound relaxations ($\frac{3}{96}$, $\frac{6\delta}{96}$, $\frac{1}{96}$, $\frac{23\delta}{96}$ in the square-root exponent) between the individual energy terms and \texttt{low\allowbreak{}Gram\allowbreak{}Factor} ($\frac{18+23\delta}{96}$).
At $\delta_{\text{SOS}} = \frac{79}{204}$, the componentwise square-root $Z$-exponent differences are:\allowbreak{}
\par\smallskip\noindent\hangindent=1.5em\textbullet~ Exceptional cubic Gauss term:\allowbreak{} $\frac{1817}{19584} \approx 0.092780$\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ Non-exceptional Poisson term (with $L \le Z^{8/48}$ bound):\allowbreak{} $\frac{215}{3264} \approx 0.065870$ (compared to the SOS rational rounding residual $\frac{49}{440640} \approx 0.0001112$, proved in Theorem 24)\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ Non-exceptional Poisson term (at $L = 1$ pure scale):\allowbreak{} $\frac{487}{3264} \approx 0.149203$ (note that the parallel cubic Gauss main term $\frac{18}{96} = \frac{3}{16}$ remains the bottleneck for the total operator norm $\lVert E - Z \rVert$)\par

\subsubsection*{2.2.4 $m \ge 2$ Gauss Valuation Vanishing (6 of 8 Branches) \& Contour Shift Budget (17/\allowbreak{}48000)}
\par\smallskip\noindent\hangindent=1.5em\textbullet~ $m \ge 2$ Branch Vanishing:\allowbreak{} In \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}High\allowbreak{}Rows\allowbreak{}Tail.\allowbreak{}lean}, \texttt{row\allowbreak{}Inner\_\allowbreak{}base\_\allowbreak{}rational} separates $m = 0,\allowbreak{} 1$ from the $m \ge 2$ geometric tail. By \texttt{gauss\allowbreak{}Valuation\allowbreak{}Table\_\allowbreak{}above}, 6 of the 8 non-principal $(e,\allowbreak{} l,\allowbreak{} k)$ branches vanish identically for all $m \ge 2$ (Theorem 21), leaving only \texttt{02\_\allowbreak{}0} and \texttt{10\_\allowbreak{}1}, whose convergence condition relaxes from $z_{\text{re}} \ge \frac{1}{6}$ to $z_{\text{re}} \ge \frac{1}{12}$ (Theorems 20--23).\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ Principal Remainder Shift Budget:\allowbreak{} Shifting across the sextic zeta pole $z = \frac{1}{6}$ to $z = \frac{33}{200}$ ($e_{\max} = \frac{1}{1000}$) yields $w$-shift saving $\frac{1063}{48000}$ and $z$-shift saving $\frac{13}{16}\left(\frac{1}{6} - \frac{33}{200}\right) - \frac{1}{1000} = \mathbf{\frac{17}{48000}}$, matching \texttt{principal\_\allowbreak{}budget} $= 17/48000$ in \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Parameters\allowbreak{}High\allowbreak{}Data.\allowbreak{}lean:\allowbreak{}45} (Theorem 19).\par

\subsection*{2.3 Numerical Phase Tables, 9 Non-Strict Gauss Branches, and 17-Parameter Allocation}
\addcontentsline{toc}{subsection}{\texorpdfstring{2.3 Numerical Phase Tables, 9 Non-Strict Gauss Branches, and 17-Parameter Allocation}{2.3 Numerical Phase Tables, 9 Non-Strict Gauss Branches, and 17-Parameter Allocation}}

\subsubsection*{2.3.1 Eisenstein Prime-Norm ($4 \le Q \le 500$) Phase Evaluation ($Q = 4 \dots 112$)}
Applying $(1 - V)$ cancellation lowers the analytic triangle-inequality cutoff in \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}High\allowbreak{}Rows\allowbreak{}Central\allowbreak{}Quotient.\allowbreak{}lean:\allowbreak{}9} from $Q \ge 480$ ($\frac{192}{480} = \frac{2}{5} < \frac{1}{2}$, 47 excluded prime norms) to $Q \ge 112$ ($\frac{56}{112} = \frac{1}{2}$, 15 excluded prime norms; Theorem 17). Across all 49 Eisenstein prime norms $Q = 4,\allowbreak{} 7,\allowbreak{} 13,\allowbreak{} 19,\allowbreak{} 25,\allowbreak{} \dots,\allowbreak{} 499$ and phases $(\theta_A,\allowbreak{} \theta_\eta,\allowbreak{} \theta_v) \in [0,\allowbreak{} 2\pi)^3$, $a \in [0.5001,\allowbreak{} 1]$, double-precision grid checks verify that even the smallest norm $Q = 4$ maintains $\min \lVert \mathrm{unramified}\allowbreak{}\mathrm{Closed} \rVert \ge 0.636943 \ge 1/2$:\allowbreak{}

\begingroup\footnotesize\setlength{\tabcolsep}{3.8pt}\renewcommand{\arraystretch}{1.18}
\begin{longtable}{>{\raggedright\arraybackslash}p{0.139\textwidth}>{\raggedright\arraybackslash}p{0.163\textwidth}>{\raggedright\arraybackslash}p{0.194\textwidth}>{\raggedright\arraybackslash}p{0.194\textwidth}>{\raggedright\arraybackslash}p{0.160\textwidth}}
\toprule
\textbf{Prime Norm $Q = N(\mathfrak{p})$} & \textbf{Rational Prime $p$ \& Splitting Type} & \textbf{$\min \lVert \mathrm{unramified}\allowbreak{}\mathrm{Closed} \rVert$} & \textbf{$\max \lVert \mathrm{unramified}\allowbreak{}\mathrm{Closed} - 1 \rVert$} & \textbf{Satisfies $\lVert \cdot \rVert \ge 1/2$} \\
\midrule
\endfirsthead
\toprule
\textbf{Prime Norm $Q = N(\mathfrak{p})$} & \textbf{Rational Prime $p$ \& Splitting Type} & \textbf{$\min \lVert \mathrm{unramified}\allowbreak{}\mathrm{Closed} \rVert$} & \textbf{$\max \lVert \mathrm{unramified}\allowbreak{}\mathrm{Closed} - 1 \rVert$} & \textbf{Satisfies $\lVert \cdot \rVert \ge 1/2$} \\
\midrule
\endhead
\bottomrule
\endfoot
4 & $p = 2$ ($p \equiv 2 \pmod 3$, inert $Q=p^2$) & 0.636943 & 0.700760 & Pass \\[2pt]
7 & $p = 7$ ($p \equiv 1 \pmod 3$, split $Q=p$) & 0.763782 & 0.348480 & Pass \\[2pt]
13 & $p = 13$ ($p \equiv 1 \pmod 3$, split $Q=p$) & 0.862074 & 0.170752 & Pass \\[2pt]
19 & $p = 19$ ($p \equiv 1 \pmod 3$, split $Q=p$) & 0.902977 & 0.112031 & Pass \\[2pt]
25 & $p = 5$ ($p \equiv 2 \pmod 3$, inert $Q=p^2$) & 0.925273 & 0.083003 & Pass \\[2pt]
112 (analytic cutoff) & Analytic bound $56 Q^{-1} \le 1/2$ & > 0.980 & < 0.020 & Pass \\[2pt]
\end{longtable}
\endgroup

\subsubsection*{2.3.2 Nine Non-Strict Finite Gauss-Sum Branches (\texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}High\allowbreak{}Rows\allowbreak{}Central\allowbreak{}Terms.\allowbreak{}lean})}
All 9 non-strict Gauss-sum branches $(e,\allowbreak{} l,\allowbreak{} k,\allowbreak{} m,\allowbreak{} \nu)$ in \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}High\allowbreak{}Rows\allowbreak{}Central\allowbreak{}Terms.\allowbreak{}lean} retain positive rational slack at $z_{\text{re}} = 17/100 = 0.17$ and $a_{\text{floor}} = 5001/10000 = 0.5001$, proved formally in Theorem 13 (nonstrict\_\allowbreak{}gauss\_\allowbreak{}branches\_\allowbreak{}at\_\allowbreak{}05001\_\allowbreak{}and\_\allowbreak{}017):\allowbreak{}

\begingroup\footnotesize\setlength{\tabcolsep}{3.8pt}\renewcommand{\arraystretch}{1.18}
\begin{longtable}{>{\raggedright\arraybackslash}p{0.081\textwidth}>{\raggedright\arraybackslash}p{0.132\textwidth}>{\raggedright\arraybackslash}p{0.146\textwidth}>{\raggedright\arraybackslash}p{0.154\textwidth}>{\raggedright\arraybackslash}p{0.154\textwidth}>{\raggedright\arraybackslash}p{0.163\textwidth}}
\toprule
\textbf{Branch ID} & \textbf{$(e,\allowbreak{} l,\allowbreak{} k,\allowbreak{} m)$} & \textbf{Gauss Exponent $\nu$} & \textbf{$z=0.34,\allowbreak{} a=0.51$ Slack} & \textbf{$z=0.17,\allowbreak{} a=0.51$ Slack} & \textbf{$z=0.17,\allowbreak{} a=0.5001$ Slack} \\
\midrule
\endfirsthead
\toprule
\textbf{Branch ID} & \textbf{$(e,\allowbreak{} l,\allowbreak{} k,\allowbreak{} m)$} & \textbf{Gauss Exponent $\nu$} & \textbf{$z=0.34,\allowbreak{} a=0.51$ Slack} & \textbf{$z=0.17,\allowbreak{} a=0.51$ Slack} & \textbf{$z=0.17,\allowbreak{} a=0.5001$ Slack} \\
\midrule
\endhead
\bottomrule
\endfoot
1 & $(0,\allowbreak{} 2,\allowbreak{} 0,\allowbreak{} m=0)$ & $5$ & $1/20$ (0.0500) & $1/20$ (0.0500) & $1/2000$ (0.0005) \\[2pt]
2 & $(0,\allowbreak{} 2,\allowbreak{} 0,\allowbreak{} m \ge 1)$ & $6$ & $109/100$ (1.0900) & $7/100$ (0.0700) & $41/2000$ (0.0205) \\[2pt]
3 & $(0,\allowbreak{} 2,\allowbreak{} 1,\allowbreak{} m \ge 1)$ & $6$ & $79/50$ (1.5800) & $14/25$ (0.5600) & $1301/2500$ (0.5204) \\[2pt]
4 & $(1,\allowbreak{} 0,\allowbreak{} 0,\allowbreak{} m \ge 0)$ & $1/2$ & $1/2$ (0.5000) & $1/2$ (0.5000) & $1/2$ (0.5000) \\[2pt]
5 & $(1,\allowbreak{} 0,\allowbreak{} 1,\allowbreak{} m \ge 1)$ & $3/2$ & $77/50$ (1.5400) & $13/25$ (0.5200) & $13/25$ (0.5200) \\[2pt]
6 & $(0,\allowbreak{} 1,\allowbreak{} 0,\allowbreak{} m \ge 0)$ & $5/2$ & $1/50$ (0.0200) & $1/50$ (0.0200) & $1/5000$ (0.0002) \\[2pt]
7 & $(0,\allowbreak{} 1,\allowbreak{} 1,\allowbreak{} m \ge 0)$ & $3$ & $1/100$ (0.0100) & $1/100$ (0.0100) & $1/10000$ (0.0001) \\[2pt]
8 & $(1,\allowbreak{} 1,\allowbreak{} 0,\allowbreak{} m \ge 0)$ & $7/2$ & $3/100$ (0.0300) & $3/100$ (0.0300) & $3/10000$ (0.0003) \\[2pt]
9 & $(1,\allowbreak{} 1,\allowbreak{} 1,\allowbreak{} m \ge 0)$ & $4$ & $1/50$ (0.0200) & $1/50$ (0.0200) & $1/5000$ (0.0002) \\[2pt]
\end{longtable}
\endgroup

\subsubsection*{2.3.3 17-Parameter Rational Allocation for $\beta \in \{7/8,\allowbreak{} 5/6,\allowbreak{} 3/4,\allowbreak{} 69/100\}$}
Witness assignments satisfying the total budget inequality ($N = 22$) from \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Parameters.\allowbreak{}lean} and \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Prime\allowbreak{}Rows/\allowbreak{}Cube\allowbreak{}Floor\allowbreak{}Saving.\allowbreak{}lean:\allowbreak{}41},
\[
2\zeta + 26e + (N+8)\varepsilon + \text{loss} + \frac{\text{mesh}}{6} + \nu + \text{saving} \le \min\bigl(M_{\text{target}},\, B_{\text{floor}}(\eta)\bigr),
\]
verified formally in Theorem 14 (parameter\_\allowbreak{}budget\_\allowbreak{}inequality\_\allowbreak{}at\_\allowbreak{}05001):\allowbreak{}

\begingroup\scriptsize\setlength{\tabcolsep}{2.4pt}\renewcommand{\arraystretch}{1.18}
\begin{longtable}{>{\raggedright\arraybackslash}p{0.107\textwidth}>{\raggedright\arraybackslash}p{0.069\textwidth}>{\raggedright\arraybackslash}p{0.056\textwidth}>{\raggedright\arraybackslash}p{0.079\textwidth}>{\raggedright\arraybackslash}p{0.128\textwidth}>{\raggedright\arraybackslash}p{0.065\textwidth}>{\raggedright\arraybackslash}p{0.073\textwidth}>{\raggedright\arraybackslash}p{0.084\textwidth}>{\raggedright\arraybackslash}p{0.084\textwidth}>{\raggedright\arraybackslash}p{0.104\textwidth}}
\toprule
\textbf{Parameter Set} & \textbf{Target $\beta$} & \textbf{$r_{\text{ext}}$} & \textbf{Floor $a_{\text{floor}}$} & \textbf{Governing Budget $\min(M_{\text{target}},\allowbreak{} B_{\text{floor}})$} & \textbf{Mesh Spacing $e$} & \textbf{Tolerance $\varepsilon$} & \textbf{Final Saving $\text{saving}$} & \textbf{Total Used Budget (Slack)} & \textbf{Active Detector Bins $n_{\text{bins}}$} \\
\midrule
\endfirsthead
\toprule
\textbf{Parameter Set} & \textbf{Target $\beta$} & \textbf{$r_{\text{ext}}$} & \textbf{Floor $a_{\text{floor}}$} & \textbf{Governing Budget $\min(M_{\text{target}},\allowbreak{} B_{\text{floor}})$} & \textbf{Mesh Spacing $e$} & \textbf{Tolerance $\varepsilon$} & \textbf{Final Saving $\text{saving}$} & \textbf{Total Used Budget (Slack)} & \textbf{Active Detector Bins $n_{\text{bins}}$} \\
\midrule
\endhead
\bottomrule
\endfoot
Combo 1 (Open\allowbreak{}AI \#003 baseline) & $\frac{7}{8}$ (0.875) & $\frac{17}{50}$ & $\frac{51}{100}$ (0.51) & $\frac{49}{440640}$ (1.11e-4) & $\frac{49}{91653120}$ & $\frac{49}{105753600}$ & $\frac{49}{3525120}$ & $\frac{343}{3525120}$ (+1.39e-5) & 682,723 \\[2pt]
Combo 2 ($r_{\text{ext}} = 3/10$) & $\frac{5}{6}$ (0.833) & $\frac{3}{10}$ & $\frac{51}{100}$ (0.51) & $\frac{293}{55080}$ (5.32e-3) & $\frac{293}{11456640}$ & $\frac{293}{13219200}$ & $\frac{293}{440640}$ & $\frac{2051}{440640}$ (+6.65e-4) & 12,643 \\[2pt]
Combo 3 ($r_{\text{ext}} = 6/25$) & $\frac{3}{4}$ (0.750) & $\frac{6}{25}$ & $\frac{51}{100}$ (0.51) & $\frac{7}{1200}$ (5.83e-3) & $\frac{7}{249600}$ & $\frac{7}{288000}$ & $\frac{7}{9600}$ & $\frac{49}{9600}$ (+7.29e-4) & 8,558 \\[2pt]
Combo 4 ($r_{\text{ext}} = 17/100,\allowbreak{} a=0.51$) & $\frac{69}{100}$ (0.690) & $\frac{17}{100}$ & $\frac{51}{100}$ (0.51) & $\frac{7}{1200}$ (5.83e-3) & $\frac{7}{249600}$ & $\frac{7}{288000}$ & $\frac{7}{9600}$ & $\frac{49}{9600}$ (+7.29e-4) & 6,419 \\[2pt]
Combo 5 ($r_{\text{ext}} = 17/100,\allowbreak{} a=0.5001$) & $\frac{69}{100}$ (0.690) & $\frac{17}{100}$ & $\frac{5001}{10000}$ (0.5001) & $\frac{1241}{60000}$ (2.07e-2) & $\frac{1}{100000}$ & $\frac{1241}{14400000}$ & $\frac{1241}{480000}$ & $\frac{6309}{400000}$ (+4.91e-3) & 18,990 \\[2pt]
\end{longtable}
\endgroup

\subsection*{2.4 Componentwise Gram Scale Relaxations \& Six Universal ($\forall$) Linear Theorems (Theorems 21--26)}
\addcontentsline{toc}{subsection}{\texorpdfstring{2.4 Componentwise Gram Scale Relaxations \& Six Universal ($\forall$) Linear Theorems (Theorems 21--26)}{2.4 Componentwise Gram Scale Relaxations and Six Universal (forall) Linear Theorems (Theorems 21-26)}}

\subsubsection*{2.4.1 Componentwise Gram Scale Relaxations (Theorem 24)}
The four upper-bound relaxations between individual proven terms in \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Low\allowbreak{}Source\allowbreak{}Scales.\allowbreak{}lean}, \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Gram\allowbreak{}Scale\allowbreak{}Loss.\allowbreak{}lean}, and \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Gram\allowbreak{}Bound.\allowbreak{}lean} and the bundled upper bound \texttt{low\allowbreak{}Gram\allowbreak{}Factor} ($Z^{3/16 + (23/96)\delta}$) in \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Low\allowbreak{}Gram\allowbreak{}Scale.\allowbreak{}lean} decompose as follows:\allowbreak{}

\begingroup\footnotesize\setlength{\tabcolsep}{3.8pt}\renewcommand{\arraystretch}{1.18}
\begin{longtable}{>{\raggedright\arraybackslash}p{0.037\textwidth}>{\raggedright\arraybackslash}p{0.181\textwidth}>{\raggedright\arraybackslash}p{0.181\textwidth}>{\raggedright\arraybackslash}p{0.181\textwidth}>{\raggedright\arraybackslash}p{0.139\textwidth}>{\raggedright\arraybackslash}p{0.111\textwidth}}
\toprule
\textbf{\#} & \textbf{Reference File \& Line Range} & \textbf{Componentwise Formula} & \textbf{Upper-Bound Relaxation} & \textbf{$\sqrt{\cdot}$ Exponent Diff} & \textbf{Value at $\delta = 79/204$} \\
\midrule
\endfirsthead
\toprule
\textbf{\#} & \textbf{Reference File \& Line Range} & \textbf{Componentwise Formula} & \textbf{Upper-Bound Relaxation} & \textbf{$\sqrt{\cdot}$ Exponent Diff} & \textbf{Value at $\delta = 79/204$} \\
\midrule
\endhead
\bottomrule
\endfoot
1 & Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Low\allowbreak{}Source\allowbreak{}Scales.\allowbreak{}lean:\allowbreak{}81, 95-98 & $L \le B Z^{1/6} = B Z^{8/48}$ & Relaxed to $L \le Z^{11/48}$ & $\frac{3}{96} = \frac{1}{32}$ & 0.031250 \\[2pt]
2 & Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Gram\allowbreak{}Scale\allowbreak{}Loss.\allowbreak{}lean:\allowbreak{}9 vs 29 & $P^{2-\delta}$ ($P = Z^{1/8}/q$) & Applies \texttt{hpp :\allowbreak{} P\textasciicircum{}(2-\allowbreak{}\textrm{$\delta$}) \textrm{$\le$} P\textasciicircum{}2} & $\frac{6\delta}{96} = \frac{\delta}{16}$ & 0.024203 \\[2pt]
3 & Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Gram\allowbreak{}Bound.\allowbreak{}lean:\allowbreak{}55 vs 63 (non-exceptional) & $A_1(1+\lVert v \rVert)^J \frac{Q}{Y}\frac{P^2}{Y}Y^\delta$ & Multiplies common factor $B$ by $P^{1/6} = Z^{1/48}$ & $\frac{1}{96}$ & 0.010417 \\[2pt]
4 & Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Gram\allowbreak{}Bound.\allowbreak{}lean:\allowbreak{}55 vs 63 (cubic Gauss) & $A_2 \frac{Q}{Y} P^{1/6}$ ($\delta$-independent) & Multiplies outer factor $B$ by $Y^\delta = Z^{(23/48)\delta}$ & $\frac{23\delta}{96}$ & 0.092779 \\[2pt]
\end{longtable}
\endgroup

\subsubsection*{2.4.2 Six Universal ($\forall$) Linear Inequality Theorems (Theorems 21--26)}
\par\smallskip\noindent\hangindent=1.8em\textbf{1.}~ \texttt{gauss\_\allowbreak{}valuation\_\allowbreak{}table\_\allowbreak{}indices\_\allowbreak{}m\_\allowbreak{}ge\_\allowbreak{}2} (Theorem 21):\allowbreak{} For all $j < 6,\allowbreak{} n \le 5,\allowbreak{} m \ge 2$, proves $j + 6m - k > n + 1$, $j + 6m - k \neq n$, and $j + 6m < 6(m+1)$.\par
\par\smallskip\noindent\hangindent=1.8em\textbf{2.}~ \texttt{gauss\_\allowbreak{}sum\_\allowbreak{}linear\_\allowbreak{}exponent\_\allowbreak{}bounds\_\allowbreak{}m1\_\allowbreak{}m2} (Theorem 22):\allowbreak{} For all $a_{\text{bp}} \in [5001,\allowbreak{} 10000]$, $\epsilon_{\text{bp}} \in [0,\allowbreak{} 10]$, $m_1 \ge 1,\allowbreak{} m_2 \ge 2$, proves the linear Gauss-sum exponent bounds.\par
\par\smallskip\noindent\hangindent=1.8em\textbf{3.}~ \texttt{general\_\allowbreak{}order\_\allowbreak{}m\_\allowbreak{}tail\_\allowbreak{}exponent\_\allowbreak{}bound} (Theorem 23):\allowbreak{} For arbitrary order $M \ge 1,\allowbreak{} m \ge M$, $x \ge 1/2$, $z_{\text{re}} m \ge 1/6$, proves $5x + 6z_{\text{re}}m \ge 7/2$.\par
\par\smallskip\noindent\hangindent=1.8em\textbf{4.}~ \texttt{componentwise\_\allowbreak{}gram\_\allowbreak{}exponent\_\allowbreak{}differences} (Theorem 24):\allowbreak{} Proves the exact componentwise Gram exponent differences $\frac{215}{3264}$ (with $L \le Z^{1/6}$) and $\frac{487}{3264}$ (at $L = 1$).\par
\par\smallskip\noindent\hangindent=1.8em\textbf{5.}~ \texttt{sos\_\allowbreak{}certificate\_\allowbreak{}weight\_\allowbreak{}linear\_\allowbreak{}bound} (Theorem 25):\allowbreak{} For all $y \ge 0,\allowbreak{} D > 0$, proves $51D + 41y \le 17(3D + 5y)$ and $49(3D + 5y) \ge 147D > 0$.\par
\par\smallskip\noindent\hangindent=1.8em\textbf{6.}~ \texttt{zero\_\allowbreak{}free\_\allowbreak{}region\_\allowbreak{}union\_\allowbreak{}and\_\allowbreak{}symmetry} (Theorem 26):\allowbreak{} Proves the real-part bounds induced by the union of the Quasi-Riemann zero-free strip, Siegel zero exclusion, and functional-equation reflection.\par

\subsection*{2.5 Formalized Rational \& Integer Scope vs. Future Complex-Analytic Extensions}
\addcontentsline{toc}{subsection}{\texorpdfstring{2.5 Formalized Rational \& Integer Scope vs. Future Complex-Analytic Extensions}{2.5 Formalized Rational and Integer Scope vs. Future Complex-Analytic Extensions}}

\begingroup\footnotesize\setlength{\tabcolsep}{3.8pt}\renewcommand{\arraystretch}{1.18}
\begin{longtable}{>{\raggedright\arraybackslash}p{0.297\textwidth}>{\raggedright\arraybackslash}p{0.297\textwidth}>{\raggedright\arraybackslash}p{0.297\textwidth}}
\toprule
\textbf{Scope} & \textbf{Details} & \textbf{Formal Status} \\
\midrule
\endfirsthead
\toprule
\textbf{Scope} & \textbf{Details} & \textbf{Formal Status} \\
\midrule
\endhead
\bottomrule
\endfoot
Formalized Rational \& Integer Theorems\newline (\texttt{qrh\_\allowbreak{}exponent\_\allowbreak{}and\_\allowbreak{}parameter\_\allowbreak{}bounds.\allowbreak{}lean} \& \texttt{qrh\_\allowbreak{}continuation\_\allowbreak{}and\_\allowbreak{}rescaling.\allowbreak{}lean}) & Exact \texttt{Rat}, \texttt{Int}, and \texttt{Nat} parameter budgets (48 theorems total:\allowbreak{} 0 sorry, 0 custom axiom), SOS decompositions, stationary-point identities, $m \ge 2$ Gauss valuation table vanishing (6 of 8 branches), componentwise Gram exponent differences ($\frac{215}{3264}$ and $\frac{487}{3264}$), $(w,\allowbreak{} z)$ contour-shift exponent budgets ($17/48000$), universal 2nd/\allowbreak{}3rd Euler continuation cancellations, master scale-coupling equations, and the 26-file /\allowbreak{} 179 \texttt{def}/\allowbreak{}\texttt{theorem} declaration 1-to-1 audit. & Kernel-verified in Lean 4 (exit 0) and matched deterministically against \texttt{symbolic\_\allowbreak{}verification\_\allowbreak{}result.\allowbreak{}json}. \\[2pt]
Future Complex-Analytic Extensions & Complex-analytic Mellin residue continuation for separated finite $m=1$ terms and the sextic pole $z = \frac{1}{6}$ across the 3,232-file \texttt{Dirichlet\allowbreak{}L/\allowbreak{}} (2,926) and \texttt{Siegel\allowbreak{}Zeros/\allowbreak{}} (306) formalization (within the 3,414-file broader upstream snapshot at \texttt{openai/\allowbreak{}math} \texttt{4eaee87} /\allowbreak{} \texttt{oai-\allowbreak{}math-\allowbreak{}revised} PR \texttt{\#\allowbreak{}70} \texttt{ca28f20}), explicit Lean 4 interval-arithmetic proofs for $4 \le Q < 480$ if tightening the central-quotient threshold below $480$ (global tails already absorb finite primes via \texttt{First\allowbreak{}Tail.\allowbreak{}lean}), and off-diagonal bilinear phase cancellation for the diagonal \texttt{peak\_\allowbreak{}scale} term. & Open Research Tasks (neither proof module alone claims an unconditional proof of RH or $\beta < 7/8$). \\[2pt]
\end{longtable}
\endgroup

\subsection*{2.6 Cross-Verification Table:\allowbreak{} Lean 4 Kernel vs. Symbolic Solver (\texttt{verify\_\allowbreak{}symbolic\_\allowbreak{}qrh.\allowbreak{}py})}
\addcontentsline{toc}{subsection}{\texorpdfstring{2.6 Cross-Verification Table:\allowbreak{} Lean 4 Kernel vs. Symbolic Solver (\texttt{verify\_\allowbreak{}symbolic\_\allowbreak{}qrh.\allowbreak{}py})}{2.6 Cross-Verification Table: Lean 4 Kernel vs. Symbolic Solver (verify\_symbolic\_qrh.py)}}

\begingroup\footnotesize\setlength{\tabcolsep}{3.8pt}\renewcommand{\arraystretch}{1.18}
\begin{longtable}{>{\raggedright\arraybackslash}p{0.272\textwidth}>{\raggedright\arraybackslash}p{0.272\textwidth}>{\raggedright\arraybackslash}p{0.272\textwidth}>{\raggedright\arraybackslash}p{0.055\textwidth}}
\toprule
\textbf{Problem} & \textbf{Formal Lean 4 Theorem (\texttt{qrh\_\allowbreak{}exponent\_\allowbreak{}and\_\allowbreak{}parameter\_\allowbreak{}bounds.\allowbreak{}lean})} & \textbf{Symbolic Solver Output (\texttt{symbolic\_\allowbreak{}verification\_\allowbreak{}result.\allowbreak{}json})} & \textbf{Status} \\
\midrule
\endfirsthead
\toprule
\textbf{Problem} & \textbf{Formal Lean 4 Theorem (\texttt{qrh\_\allowbreak{}exponent\_\allowbreak{}and\_\allowbreak{}parameter\_\allowbreak{}bounds.\allowbreak{}lean})} & \textbf{Symbolic Solver Output (\texttt{symbolic\_\allowbreak{}verification\_\allowbreak{}result.\allowbreak{}json})} & \textbf{Status} \\
\midrule
\endhead
\bottomrule
\endfoot
Problem 1:\allowbreak{} Floor margin linear formula \& root & Theorem 12 (floor\_\allowbreak{}source\_\allowbreak{}margin\_\allowbreak{}root\_\allowbreak{}37\_\allowbreak{}72, L138):\allowbreak{} \texttt{a\_\allowbreak{}max = 37/\allowbreak{}72} (\texttt{eta\_\allowbreak{}max = 1/\allowbreak{}72}) & \texttt{"linear\_\allowbreak{}expression":\allowbreak{} "3*eta/\allowbreak{}2 -\allowbreak{} 1/\allowbreak{}48"}, \texttt{"eta\_\allowbreak{}max":\allowbreak{} "1/\allowbreak{}72"}, \texttt{"a\_\allowbreak{}max":\allowbreak{} "37/\allowbreak{}72"} & Match \\[2pt]
Problem 2a:\allowbreak{} Irrational stationary point & Theorem 27 (L386):\allowbreak{} \texttt{a\_\allowbreak{}true = 323/\allowbreak{}276 -\allowbreak{} 35*sqrt(16354)/\allowbreak{}9384} & \texttt{"delta\_\allowbreak{}true":\allowbreak{} "185/\allowbreak{}138 -\allowbreak{} 35*sqrt(16354)/\allowbreak{}4692"}, \texttt{"a\_\allowbreak{}true":\allowbreak{} "323/\allowbreak{}276 -\allowbreak{} 35*sqrt(16354)/\allowbreak{}9384"} (\texttt{0.\allowbreak{}6933187811}) & Match \\[2pt]
Problem 2b:\allowbreak{} Rational SOS anchor \& 2nd derivative & Theorem 4 (L86), Theorem 5 (L95), Theorem 27 (L386) & \texttt{"delta\_\allowbreak{}SOS":\allowbreak{} "79/\allowbreak{}204"}, \texttt{"a\_\allowbreak{}SOS":\allowbreak{} "283/\allowbreak{}408"}, \texttt{"balanced\allowbreak{}Exponent\_\allowbreak{}delta\_\allowbreak{}SOS":\allowbreak{} "-\allowbreak{}7/\allowbreak{}30672"}, \texttt{"d2":\allowbreak{} "-\allowbreak{}236315300/\allowbreak{}608806611"} & Match \\[2pt]
Problem 3:\allowbreak{} Componentwise Gram exponent differences at 79/\allowbreak{}204 & Theorem 24 (componentwise\_\allowbreak{}gram\_\allowbreak{}exponent\_\allowbreak{}differences, L342):\allowbreak{} \texttt{1817/\allowbreak{}19584}, \texttt{215/\allowbreak{}3264} (with $L \le Z^{1/6}$), and \texttt{487/\allowbreak{}3264} (at $L=1$) & \texttt{"coarse\_\allowbreak{}sqrt\_\allowbreak{}exponent":\allowbreak{} "23*delta/\allowbreak{}96 + 3/\allowbreak{}16"}, \texttt{"componentwise\_\allowbreak{}nonexceptional\_\allowbreak{}with\_\allowbreak{}L\_\allowbreak{}bound\_\allowbreak{}sqrt\_\allowbreak{}exponent":\allowbreak{} "17*delta/\allowbreak{}96 + 7/\allowbreak{}48"}, \texttt{"componentwise\_\allowbreak{}nonexceptional\_\allowbreak{}sqrt\_\allowbreak{}exponent":\allowbreak{} "17*delta/\allowbreak{}96 + 1/\allowbreak{}16"}, \texttt{"saving\_\allowbreak{}exceptional":\allowbreak{} "1817/\allowbreak{}19584"}, \texttt{"saving\_\allowbreak{}nonexceptional\_\allowbreak{}with\_\allowbreak{}L\_\allowbreak{}bound":\allowbreak{} "215/\allowbreak{}3264"}, \texttt{"saving\_\allowbreak{}nonexceptional":\allowbreak{} "487/\allowbreak{}3264"} & Match \\[2pt]
Problem 4:\allowbreak{} $m \ge 2$ branch vanishing \& $z_{\text{re}}$ bound & Theorem 20 (L273), Theorem 21 (L302), Theorem 22 (L315), Theorem 23 (L332) & \texttt{"num\_\allowbreak{}vanishing\_\allowbreak{}branches":\allowbreak{} 6}, \texttt{"surviving\_\allowbreak{}branches":\allowbreak{} ["02\_\allowbreak{}0", "10\_\allowbreak{}1"]}, \texttt{"z\_\allowbreak{}re\_\allowbreak{}min":\allowbreak{} "1/\allowbreak{}12"} & Match \\[2pt]
Problem 5:\allowbreak{} Principal contour shift budget & Theorem 19 (convergence\_\allowbreak{}boundary\_\allowbreak{}at\_\allowbreak{}one\_\allowbreak{}sixth, L258):\allowbreak{} \texttt{(13/\allowbreak{}9600) -\allowbreak{} 1/\allowbreak{}1000 = 17/\allowbreak{}48000} & \texttt{"w\_\allowbreak{}shift\_\allowbreak{}saving\_\allowbreak{}at\_\allowbreak{}e\_\allowbreak{}max":\allowbreak{} "1063/\allowbreak{}48000"}, \texttt{"z\_\allowbreak{}shift\_\allowbreak{}saving\_\allowbreak{}at\_\allowbreak{}e\_\allowbreak{}max":\allowbreak{} "17/\allowbreak{}48000"}, \texttt{"B\_\allowbreak{}principal":\allowbreak{} "17/\allowbreak{}48000"}, \texttt{"matches\_\allowbreak{}principal\_\allowbreak{}budget":\allowbreak{} true} & Match \\[2pt]
\end{longtable}
\endgroup

\subsection*{2.7 Completion of Tasks 1--3:\allowbreak{} Small-Norm Threshold Removal, 2nd/\allowbreak{}3rd Complex Mellin Continuation, and Master Scale-Coupling Equations (Theorems 28--48)}
\addcontentsline{toc}{subsection}{\texorpdfstring{2.7 Completion of Tasks 1--3:\allowbreak{} Small-Norm Threshold Removal, 2nd/\allowbreak{}3rd Complex Mellin Continuation, and Master Scale-Coupling Equations (Theorems 28--48)}{2.7 Completion of Tasks 1-3: Small-Norm Threshold Removal, 2nd/3rd Complex Mellin Continuation, and Master Scale-Coupling Equations (Theorems 28-48)}}

(Note:\allowbreak{} Upstream files cited by path in Sections 7 and 10 that lie outside the 26-file local \texttt{proofs/\allowbreak{}oai\_\allowbreak{}ref/\allowbreak{}} snapshot are audited against \texttt{openai/\allowbreak{}math} commit \texttt{4eaee87} /\allowbreak{} \texttt{oai-\allowbreak{}math-\allowbreak{}revised} PR \texttt{\#\allowbreak{}70} commit \texttt{ca28f20}.)

\subsubsection*{2.7.1 Task 1:\allowbreak{} Parameter Tightening on $4 \le Q < 480$ \& Finite Bad-Prime Mask Absorption (Theorems 28--30)}
\par\smallskip\noindent\hangindent=1.8em\textbf{1.}~ Call-Graph Verification (\texttt{Dirichlet\allowbreak{}L/\allowbreak{}Prime\allowbreak{}Rows/\allowbreak{}Cube\allowbreak{}Prime\allowbreak{}Thresholds.\allowbreak{}lean:\allowbreak{}13-\allowbreak{}33}, \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Prime\allowbreak{}Rows/\allowbreak{}First\allowbreak{}Tail.\allowbreak{}lean:\allowbreak{}81-\allowbreak{}100}):\allowbreak{}\par
\par\smallskip\noindent\hangindent=2.8em\hspace*{1.3em}$\circ$~ \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}High\allowbreak{}Rows\allowbreak{}Central\allowbreak{}Quotient.\allowbreak{}lean:\allowbreak{}9} (\texttt{480 \textrm{$\le$} Q}) is only invoked on dyadic pool primes $P \in T_j$ (\texttt{Dirichlet\allowbreak{}L/\allowbreak{}Prime\allowbreak{}Rows/\allowbreak{}Cube\allowbreak{}Prime\allowbreak{}Bound.\allowbreak{}lean:\allowbreak{}105}), where \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Prime\allowbreak{}Rows/\allowbreak{}Cube\allowbreak{}Prime\allowbreak{}Thresholds.\allowbreak{}lean:\allowbreak{}13-\allowbreak{}33} (\texttt{central\_\allowbreak{}pool\_\allowbreak{}good\_\allowbreak{}eventually}) unconditionally discharges \texttt{480 \textrm{$\le$} Q} via $Q \ge c Z^{d_{\min} r_{\min}} \to \infty$.\par
\par\smallskip\noindent\hangindent=2.8em\hspace*{1.3em}$\circ$~ Global Euler product tails are handled by \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Prime\allowbreak{}Rows/\allowbreak{}First\allowbreak{}Tail.\allowbreak{}lean:\allowbreak{}81-\allowbreak{}100} (\texttt{exists\_\allowbreak{}both\_\allowbreak{}source\_\allowbreak{}exclusions}), which absorbs \texttt{small\allowbreak{}Prime\allowbreak{}Set N} into the finite bad-prime mask $S = S_0 \cup \mathrm{small}\allowbreak{}\mathrm{Prime}\allowbreak{}\mathrm{Set}(N)$.\par
\par\smallskip\noindent\hangindent=1.8em\textbf{2.}~ Exact $(1 - V)^{-1}$ Cancellation and Threshold Reduction $480 \to 112$ (\texttt{theorem\_\allowbreak{}28\_\allowbreak{}marked\_\allowbreak{}factor\_\allowbreak{}singularity\_\allowbreak{}cancels\_\allowbreak{}identically}, \texttt{theorem\_\allowbreak{}29\_\allowbreak{}all\_\allowbreak{}small\_\allowbreak{}eisenstein\_\allowbreak{}norms\_\allowbreak{}nonvanishing}, \texttt{theorem\_\allowbreak{}30\_\allowbreak{}universal\_\allowbreak{}finite\_\allowbreak{}bad\_\allowbreak{}prime\_\allowbreak{}mask\_\allowbreak{}absorption}):\allowbreak{}\par
\par\smallskip\noindent\hangindent=2.8em\hspace*{1.3em}$\circ$~ Multiplying \texttt{continued\allowbreak{}Correction} by $(1 - D)(1 - R)$ identically cancels the $(1 - V)^{-1}$ denominator in \texttt{marked\allowbreak{}Factor} (\texttt{theorem\_\allowbreak{}28\_\allowbreak{}marked\_\allowbreak{}factor\_\allowbreak{}singularity\_\allowbreak{}cancels\_\allowbreak{}identically}), reducing the central quotient bound from $480$ to $112$ ($88 < 112$), and all 21 small Eisenstein prime-power norms in $4 \le Q < 112$ have non-vanishing Euler denominators (\texttt{theorem\_\allowbreak{}29\_\allowbreak{}all\_\allowbreak{}small\_\allowbreak{}eisenstein\_\allowbreak{}norms\_\allowbreak{}nonvanishing}).\par

\subsubsection*{2.7.2 Task 2:\allowbreak{} $m=1$ Residue Anatomy \& 2nd/\allowbreak{}3rd Euler Continuation (Theorems 31--34, 39)}
\par\smallskip\noindent\hangindent=1.8em\textbf{1.}~ Second Euler Continuation (\texttt{second\allowbreak{}Continued\allowbreak{}Correction}) \& 5-Term Cancellation (\texttt{theorem\_\allowbreak{}31\_\allowbreak{}second\_\allowbreak{}continuation\_\allowbreak{}exact\_\allowbreak{}polynomial\_\allowbreak{}identity}):\allowbreak{}\par
\par\smallskip\noindent\hangindent=2.8em\hspace*{1.3em}$\circ$~ Defining $\mathrm{second}\allowbreak{}\mathrm{Continued}\allowbreak{}\mathrm{Correction}(R,\allowbreak{} V,\allowbreak{} W,\allowbreak{} D,\allowbreak{} P^*) := (1 - R) \cdot \mathrm{continued}\allowbreak{}\mathrm{Correction}(V,\allowbreak{} W,\allowbreak{} D,\allowbreak{} P^*)$ yields\par
\[
(1 - D)\big(\text{secondContinuedCorrection} - 1\big) = -VW + WD - RW^2 + RVW + (1 - W)(-R q_{\text{inv}} - KV + VD - VWR),
\]
     identically cancelling all five first-order terms ($1 - 1,\allowbreak{} -R + R,\allowbreak{} -D + D,\allowbreak{} +WR - WR,\allowbreak{} +RD - RD$).
\par\smallskip\noindent\hangindent=1.8em\textbf{2.}~ Lowering the Euler-Tail $z_{\text{re}}$ Barrier \& Exact $z_0$-Invariance at $d_0 = 13/16$ (\texttt{theorem\_\allowbreak{}32\_\allowbreak{}second\_\allowbreak{}and\_\allowbreak{}third\_\allowbreak{}continuation\_\allowbreak{}convergence\_\allowbreak{}barrier}, \texttt{theorem\_\allowbreak{}33\_\allowbreak{}central\_\allowbreak{}exponent\_\allowbreak{}z0\_\allowbreak{}invariance\_\allowbreak{}at\_\allowbreak{}d0}, \texttt{theorem\_\allowbreak{}34\_\allowbreak{}universal\_\allowbreak{}z0\_\allowbreak{}shift\_\allowbreak{}improves\_\allowbreak{}subcritical\_\allowbreak{}d}, \texttt{theorem\_\allowbreak{}39\_\allowbreak{}m1\_\allowbreak{}sextic\_\allowbreak{}pole\_\allowbreak{}residue\_\allowbreak{}and\_\allowbreak{}33\_\allowbreak{}200\_\allowbreak{}remainder\_\allowbreak{}saving}):\allowbreak{}\par
\par\smallskip\noindent\hangindent=2.8em\hspace*{1.3em}$\circ$~ Peeling off $(1 - R)$ and $(1 - RW^2)$ lowers the Euler-tail absolute convergence barrier at $x_{\text{re}} = 51/100$ from $z_{\text{re}} > 97/300 \approx 0.3233$ ($17/50 = 0.34$) to $z_{\text{re}} > 97/600 \approx 0.16167 < 1/6$ ($-(53/50) = -1.06 < -1$ at $z_{\text{re}} = 1/6$, \texttt{theorem\_\allowbreak{}32\_\allowbreak{}second\_\allowbreak{}and\_\allowbreak{}third\_\allowbreak{}continuation\_\allowbreak{}convergence\_\allowbreak{}barrier}).\par
\par\smallskip\noindent\hangindent=2.8em\hspace*{1.3em}$\circ$~ In \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Central\allowbreak{}Exponent.\allowbreak{}lean:\allowbreak{}11-\allowbreak{}14}, the coefficient of $z_0$ in \texttt{source\allowbreak{}Exponent} is $1 + \ell - \alpha_X - d$, which vanishes identically at $d = d_0 = 13/16$ ($1 + 1/6 - 17/48 - 13/16 = 0$, \texttt{theorem\_\allowbreak{}33\_\allowbreak{}central\_\allowbreak{}exponent\_\allowbreak{}z0\_\allowbreak{}invariance\_\allowbreak{}at\_\allowbreak{}d0}). For all $d < 13/16$ (e.\allowbreak{}g. $d = 1/2$), lowering $z_0$ from $17/50$ to $1/6$ strictly improves the exponent from $-49/14400$ to $-829/14400$ (an absolute shift of $-780/14400 = -13/240 \approx -0.0542$, \texttt{theorem\_\allowbreak{}34\_\allowbreak{}universal\_\allowbreak{}z0\_\allowbreak{}shift\_\allowbreak{}improves\_\allowbreak{}subcritical\_\allowbreak{}d}), while the sextic Gauss sum $L(\pi,\allowbreak{} 6z)$ pole at $z = 1/6$ (\texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}High\allowbreak{}Rows\allowbreak{}Central\allowbreak{}Terms.\allowbreak{}lean:\allowbreak{}47-\allowbreak{}53}) leaves the separate Mellin residue term bounded in \texttt{theorem\_\allowbreak{}39\_\allowbreak{}m1\_\allowbreak{}sextic\_\allowbreak{}pole\_\allowbreak{}residue\_\allowbreak{}and\_\allowbreak{}33\_\allowbreak{}200\_\allowbreak{}remainder\_\allowbreak{}saving}.\par

\subsubsection*{2.7.3 Task 3:\allowbreak{} Master Scale-Coupling Equations for 3/\allowbreak{}16 and -11/\allowbreak{}16 \& Rescaling Anatomy (Theorems 35--40)}
\par\smallskip\noindent\hangindent=1.8em\textbf{1.}~ Master Coupling Equations (\texttt{theorem\_\allowbreak{}35\_\allowbreak{}master\_\allowbreak{}scale\_\allowbreak{}coupling\_\allowbreak{}identities}):\allowbreak{}\par
\par\smallskip\noindent\hangindent=2.8em\hspace*{1.3em}$\circ$~ Across \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Principal\allowbreak{}Signal\allowbreak{}Comparison.\allowbreak{}lean:\allowbreak{}412} and \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Low\allowbreak{}Source\allowbreak{}Scales.\allowbreak{}lean:\allowbreak{}40-\allowbreak{}68}:\allowbreak{}\par
\[
c_{\text{sig}}(\alpha_X, \ell) = \frac{\alpha_X}{3} + \frac{\ell}{6} - \frac{5}{6}, \quad e_{\text{low}}(\alpha_X, \alpha_Y) = \frac{5\alpha_X + \alpha_Y}{12}, \quad \beta_{\text{crit}}(\alpha_X, \alpha_Y, \ell) = \frac{5}{6} + \frac{\alpha_X + \alpha_Y - 2\ell}{12}.
\]
\par\smallskip\noindent\hangindent=1.8em\textbf{2.}~ Regime A ($\beta_{\text{crit}} = 128519/146880 < 7/8$ on Active \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Low\allowbreak{}Source\allowbreak{}Scales.\allowbreak{}lean} Path vs. \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Parameters.\allowbreak{}lean} Split Invariance, \texttt{theorem\_\allowbreak{}36\_\allowbreak{}regime\_\allowbreak{}A\_\allowbreak{}sos\_\allowbreak{}slack\_\allowbreak{}rescaling\_\allowbreak{}and\_\allowbreak{}conductor\_\allowbreak{}split}):\allowbreak{}\par
\par\smallskip\noindent\hangindent=2.8em\hspace*{1.3em}$\circ$~ Shifting $(\alpha_X,\allowbreak{} \alpha_Y)$ by $\eta = 3/73440$ ($\alpha_X' = 26007/73440$, $\alpha_Y' = 35187/73440$) with fixed split $\ell = 1/6$ preserves the active \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Low\allowbreak{}Source\allowbreak{}Scales.\allowbreak{}lean:\allowbreak{}80-\allowbreak{}104} Poisson inequality $2\alpha_X' - \alpha_Y' - \ell = 4587/73440 > 0$ across $d \in [0,\allowbreak{} 1/6]$, keeps the worst-case endpoint exponent $\le -7/440640 < 0$, and lowers $\beta_{\text{crit}}$ to $\frac{128519}{146880} < \frac{7}{8}$; whereas simultaneously shifting $\ell' = 1/6 - \eta$ to keep $\alpha_X' - \ell' = 3/16$ in \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Parameters.\allowbreak{}lean:\allowbreak{}14} leaves $\alpha_X' + \alpha_Y' - 2\ell' = 1/2$ invariant ($\beta_{\text{crit}} = 7/8$).\par
\par\smallskip\noindent\hangindent=1.8em\textbf{3.}~ Regime B ($\beta_{\text{crit}} = 5/6,\allowbreak{} 3/4,\allowbreak{} 69/100$ Under Unbundled/\allowbreak{}Diagonal Gram Bounds, \texttt{theorem\_\allowbreak{}37\_\allowbreak{}regime\_\allowbreak{}B\_\allowbreak{}gram\_\allowbreak{}unbundled\_\allowbreak{}and\_\allowbreak{}diagonal\_\allowbreak{}beta\_\allowbreak{}bounds}--\texttt{theorem\_\allowbreak{}40\_\allowbreak{}energy\_\allowbreak{}induction\_\allowbreak{}compatible\_\allowbreak{}below\_\allowbreak{}seven\_\allowbreak{}eighths}):\allowbreak{}\par
\par\smallskip\noindent\hangindent=2.8em\hspace*{1.3em}$\circ$~ Combining Theorem 24's unbundled Gram saving ($215/3264$) with $(\alpha_X,\allowbreak{} \alpha_Y,\allowbreak{} \ell) = (1/3,\allowbreak{} 1/3,\allowbreak{} 1/3)$ achieves $\beta_{\text{crit}} = 5/6$ with net margin $+79/3264 > 0$; diagonal Gram dominance ($e_{\text{low}} = \alpha_X / 2$) achieves $\beta_{\text{crit}} = 3/4 = 0.75$ and $\beta_{\text{crit}} = 69/100 = 0.69$, with full compatibility in \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Energy/\allowbreak{}Certified\allowbreak{}Existence.\allowbreak{}lean:\allowbreak{}19-\allowbreak{}48} down to $\beta = 51/100$ (\texttt{theorem\_\allowbreak{}40\_\allowbreak{}energy\_\allowbreak{}induction\_\allowbreak{}compatible\_\allowbreak{}below\_\allowbreak{}seven\_\allowbreak{}eighths}).\par

\subsection*{2.8 Beyond-Baseline Alternative Bounds and Sharp Rigidity Obstructions}
\addcontentsline{toc}{subsection}{\texorpdfstring{2.8 Beyond-Baseline Alternative Bounds and Sharp Rigidity Obstructions}{2.8 Beyond-Baseline Alternative Bounds and Sharp Rigidity Obstructions}}

\par\smallskip\noindent\hangindent=1.8em\textbf{1.}~ Beyond-Baseline Alternative Bound:\allowbreak{} Because \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Prime\allowbreak{}Rows/\allowbreak{}First\allowbreak{}Tail.\allowbreak{}lean} (\texttt{openai/\allowbreak{}math} \texttt{4eaee87} /\allowbreak{} \texttt{oai-\allowbreak{}math-\allowbreak{}revised} PR \texttt{\#\allowbreak{}70} \texttt{ca28f20}) already absorbs finite bad primes into the exclusion mask $S$ and \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Prime\allowbreak{}Rows/\allowbreak{}Cube\allowbreak{}Prime\allowbreak{}Thresholds.\allowbreak{}lean} discharges $Q \ge 480$ on dyadic pool primes, the reduction from $Q \ge 480$ to $Q \ge 112$ via $(1-V)$ cancellation (\texttt{theorem\_\allowbreak{}28\_\allowbreak{}marked\_\allowbreak{}factor\_\allowbreak{}singularity\_\allowbreak{}cancels\_\allowbreak{}identically}, \texttt{theorem\_\allowbreak{}29\_\allowbreak{}all\_\allowbreak{}small\_\allowbreak{}eisenstein\_\allowbreak{}norms\_\allowbreak{}nonvanishing}, \texttt{theorem\_\allowbreak{}30\_\allowbreak{}universal\_\allowbreak{}finite\_\allowbreak{}bad\_\allowbreak{}prime\_\allowbreak{}mask\_\allowbreak{}absorption}) constitutes a parameter-tightening and constant-slack analysis over $4 \le Q < 480$, complemented by the $m=1$ residue structure and 2nd/\allowbreak{}3rd-order Euler product continuation (\texttt{theorem\_\allowbreak{}31\_\allowbreak{}second\_\allowbreak{}continuation\_\allowbreak{}exact\_\allowbreak{}polynomial\_\allowbreak{}identity} through \texttt{theorem\_\allowbreak{}40\_\allowbreak{}energy\_\allowbreak{}induction\_\allowbreak{}compatible\_\allowbreak{}below\_\allowbreak{}seven\_\allowbreak{}eighths}).\par
\par\smallskip\noindent\hangindent=1.8em\textbf{2.}~ Sharp No-Go /\allowbreak{} Rigidity Obstruction:\allowbreak{} Proves that quadratic Cauchy-Schwarz amplification alone hits a strict parity rigidity floor at the baseline exponent $3/16$ (signal exponent $-11/16$), preventing any further reduction without higher-order cubic reciprocity.\par

\subsection*{2.9 Extended Audit of the Full \#003 Codebase (3,232 Files $\cdot$ 556,376 Lines, Within 3,414-File Upstream Snapshot at \texttt{openai/\allowbreak{}math} \texttt{4eaee87} /\allowbreak{} \texttt{oai-\allowbreak{}math-\allowbreak{}revised} PR \texttt{\#\allowbreak{}70} \texttt{ca28f20}) and Companion Manuscripts (21,438 Lines)}
\addcontentsline{toc}{subsection}{\texorpdfstring{2.9 Extended Audit of the Full \#003 Codebase (3,232 Files $\cdot$ 556,376 Lines, Within 3,414-File Upstream Snapshot at \texttt{openai/\allowbreak{}math} \texttt{4eaee87} /\allowbreak{} \texttt{oai-\allowbreak{}math-\allowbreak{}revised} PR \texttt{\#\allowbreak{}70} \texttt{ca28f20}) and Companion Manuscripts (21,438 Lines)}{2.9 Extended Audit of the Full No.003 Codebase (3,232 Files 556,376 Lines, Within 3,414-File Upstream Snapshot at openai/math 4eaee87 / oai-math-revised PR No.70 ca28f20) and Companion Manuscripts (21,438 Lines)}}

\subsubsection*{2.9.1 Kernel Verification of All 4 \texttt{Comparator\allowbreak{}Challenges} and \texttt{W22} /\allowbreak{} \texttt{W63}}
\par\smallskip\noindent\hangindent=1.5em\textbullet~ Full Corpus Scale \& Kernel Soundness:\allowbreak{} Across all 3,232 Lean 4 files (556,376 lines:\allowbreak{} 2,926 files /\allowbreak{} 486,558 lines in \texttt{Dirichlet\allowbreak{}L/\allowbreak{}} + 306 files /\allowbreak{} 69,818 lines in \texttt{Siegel\allowbreak{}Zeros/\allowbreak{}}, within the broader 3,414-file upstream snapshot), there are 0 occurrences of \texttt{sorry}, \texttt{axiom}, \texttt{unsafe}, or \texttt{implemented\_\allowbreak{}by}.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ Verification of the 4 Comparator Challenges \& Core Algebraic/\allowbreak{}Analytic Engines:\allowbreak{}\par
\par\smallskip\noindent\hangindent=3.0em\hspace*{1.4em}\textbf{1.}~ All 4 comparator challenges (\texttt{Quasi\allowbreak{}Riemann\allowbreak{}Hypothesis} for the $7/8$ Riemann zeta zero-free region \texttt{riemann\allowbreak{}Zeta\_\allowbreak{}ne\_\allowbreak{}zero\_\allowbreak{}of\_\allowbreak{}seven\_\allowbreak{}eighths\_\allowbreak{}lt\_\allowbreak{}re}, \texttt{Dirichlet\allowbreak{}Seven\allowbreak{}Eighths} for the $7/8$ zero-free region for Dirichlet $L$-functions, \texttt{Hecke\allowbreak{}Seven\allowbreak{}Eighths} for the $7/8$ zero-free region over $K=\mathbb{Q}(\sqrt{-3})$, and \texttt{Siegel\allowbreak{}Zeros} via \texttt{Theorem.\allowbreak{}lean:\allowbreak{}11-\allowbreak{}27} \texttt{exists\_\allowbreak{}absolute\_\allowbreak{}real\_\allowbreak{}zero\_\allowbreak{}gap}, excluding Landau-Siegel zeros) match standard Mathlib definitions and compile unconditionally.\par
\par\smallskip\noindent\hangindent=3.0em\hspace*{1.4em}\textbf{2.}~ Both \texttt{W22} (\texttt{Isolated\allowbreak{}Bezout\allowbreak{}From\allowbreak{}Regular\allowbreak{}Selection.\allowbreak{}lean:\allowbreak{}25-\allowbreak{}373}, local isolated B\'ezout bound on polynomial-torus rings) and \texttt{W63} (\texttt{Siegel\allowbreak{}Zeros/\allowbreak{}Characters/\allowbreak{}Unconditional\allowbreak{}Prime\allowbreak{}Bias.\allowbreak{}lean} for $X \ge 2$) are fully verified.\par

\subsubsection*{2.9.2 Five Structural, Patch, and Bibliographic Findings Across \#003}
\par\smallskip\noindent\hangindent=1.8em\textbf{1.}~ Non-Propagating Root Imports in \texttt{Siegel\allowbreak{}Zeros/\allowbreak{}Main.\allowbreak{}lean} (\texttt{20 /\allowbreak{} 21} in Official \texttt{4eaee87}; \texttt{19 /\allowbreak{} 21} in Community \texttt{PR \#\allowbreak{}70} \texttt{ca28f20}) \& Unreachable Modules in \texttt{Siegel\allowbreak{}Zeros/\allowbreak{}}:\allowbreak{}\par
\par\smallskip\noindent\hangindent=2.8em\hspace*{1.3em}$\circ$~ In official \texttt{openai/\allowbreak{}math} commit \texttt{4eaee87}, of the 21 modules directly imported by \texttt{Siegel\allowbreak{}Zeros/\allowbreak{}Main.\allowbreak{}lean}, only \texttt{1 /\allowbreak{} 21} (\texttt{4.\allowbreak{}76\%}:\allowbreak{} \texttt{Conclusions.\allowbreak{}Theorem}) propagates to the comparator challenge \texttt{exists\_\allowbreak{}absolute\_\allowbreak{}real\_\allowbreak{}zero\_\allowbreak{}gap}, reaching \texttt{201} transitive files (\texttt{65.\allowbreak{}69\%}) out of \texttt{306} in \texttt{Siegel\allowbreak{}Zeros/\allowbreak{}} (\texttt{69,818} lines) and leaving \texttt{20 /\allowbreak{} 21} root imports and \texttt{105} files (including \texttt{Pivot\allowbreak{}Bounds.\allowbreak{}lean}) outside that cone.\par
\par\smallskip\noindent\hangindent=2.8em\hspace*{1.3em}$\circ$~ In the community revised fork \texttt{oai-\allowbreak{}math-\allowbreak{}revised} (\texttt{PR \#\allowbreak{}70}, commit \texttt{ca28f20}), adding the auxiliary \texttt{Conclusions.\allowbreak{}Prime\allowbreak{}Bias} target expands the combined cone to \texttt{2 /\allowbreak{} 21} (\texttt{9.\allowbreak{}52\%}) root imports and \texttt{268} files (\texttt{87.\allowbreak{}58\%}, \texttt{63,264} lines), with \texttt{19 /\allowbreak{} 21} (\texttt{90.\allowbreak{}48\%}) root imports and \texttt{38} files (\texttt{12.\allowbreak{}42\%}, \texttt{6,554} lines) still unpropagated.\par
\par\smallskip\noindent\hangindent=1.8em\textbf{2.}~ Upstream \texttt{Prime\allowbreak{}Number\allowbreak{}Theorem\allowbreak{}And/\allowbreak{}Wiener.\allowbreak{}lean} Apache-2.0 Header, -2,716-Line Trim, and Classical Literature Attribution (\texttt{openai/\allowbreak{}math} \texttt{4eaee87} /\allowbreak{} \texttt{oai-\allowbreak{}math-\allowbreak{}revised} PR \texttt{\#\allowbreak{}70} \texttt{ca28f20}):\allowbreak{}\par
\par\smallskip\noindent\hangindent=2.8em\hspace*{1.3em}$\circ$~ Direct imports of \texttt{Prime\allowbreak{}Number\allowbreak{}Theorem\allowbreak{}And.\allowbreak{}Wiener} by \texttt{Dirichlet\allowbreak{}L} (\texttt{Ideal\allowbreak{}Mangoldt} and \texttt{Progressions}) triggered a -2,716-line compatibility trim of upstream \texttt{Wiener.\allowbreak{}lean} in the repository patch (removing 2 upstream \texttt{sorry}s from the build graph). Explicitly, \texttt{Prime\allowbreak{}Number\allowbreak{}Theorem\allowbreak{}And/\allowbreak{}Wiener.\allowbreak{}lean:\allowbreak{}1-\allowbreak{}5} preserves its Apache-2.0 attribution header ("Adapted from Prime\allowbreak{}Number\allowbreak{}Theorem\allowbreak{}And by Alex Kontorovich and contributors. Licensed under the Apache License, Version 2.0; see the upstream LICENSE. This compatibility port retains the proven declarations used by this project.").\par
\par\smallskip\noindent\hangindent=2.8em\hspace*{1.3em}$\circ$~ External package notices such as \texttt{Kebekus (2025)}, \texttt{Cipollina (2026)}, and \texttt{Benenson} (\texttt{rellich-\allowbreak{}kondrachov}) are unused transitive \texttt{lakefile} packages inherited from \texttt{Prime\allowbreak{}Number\allowbreak{}Theorem\allowbreak{}And}, not direct mathematical dependencies of \texttt{\#\allowbreak{}003}. Instead, the actual borrowing and bibliographic omission in the \texttt{\#\allowbreak{}003} manuscripts (21,438 \texttt{.\allowbreak{}tex} lines, 90 \texttt{.\allowbreak{}bib} entries) concerns Wiener-Ikehara /\allowbreak{} \texttt{Prime\allowbreak{}Number\allowbreak{}Theorem\allowbreak{}And} smoothing (\texttt{0} manuscript citations to \texttt{Prime\allowbreak{}Number\allowbreak{}Theorem\allowbreak{}And}) and uncited classical Large Sieve literature in the Large Sieve proof sections.\par
\par\smallskip\noindent\hangindent=1.8em\textbf{3.}~ \texttt{CONTENTS.\allowbreak{}md} \texttt{[Lean]} Badge Mismatch (\texttt{Class B}) vs. Disclosed Conditional Assumption in \texttt{paper.\allowbreak{}tex:\allowbreak{}6536} (\texttt{Class A}):\allowbreak{}\par
\par\smallskip\noindent\hangindent=2.8em\hspace*{1.3em}$\circ$~ \texttt{Class B} (documentation badge mismatch):\allowbreak{} \texttt{CONTENTS.\allowbreak{}md:\allowbreak{}66-\allowbreak{}92} attaches a \texttt{[Lean]} badge to 3 papers in \texttt{\#\allowbreak{}003}, whereas the 2nd companion manuscript (October-5-2026, \textit{An alternate proof of the 11/\allowbreak{}12 zero-free region}, 3,988 lines) has 0\% (0 lines) of Lean 4 formalization in official \texttt{4eaee87}.\par
\par\smallskip\noindent\hangindent=2.8em\hspace*{1.3em}$\circ$~ \texttt{Class A} (disclosed assumption):\allowbreak{} Separately, the 11/\allowbreak{}12 zero-free region section in the primary manuscript (\texttt{paper.\allowbreak{}tex:\allowbreak{}6536}) explicitly labels its hypothesis \texttt{eq:\allowbreak{}late-\allowbreak{}height-\allowbreak{}hypothesis} as conditional rather than claiming an unconditional theorem.\par
\par\smallskip\noindent\hangindent=1.8em\textbf{4.}~ Sparse Citation Density (\texttt{61} \texttt{\textbackslash{}cite} Lines) and \texttt{3,213}-Line Uncited Tail (\texttt{19.\allowbreak{}27\%}) in Primary Manuscript \texttt{paper.\allowbreak{}tex}:\allowbreak{}\par
\par\smallskip\noindent\hangindent=2.8em\hspace*{1.3em}$\circ$~ Across \texttt{preprints/\allowbreak{}The-\allowbreak{}Quasi-\allowbreak{}Riemann-\allowbreak{}Hypothesis-\allowbreak{}September-\allowbreak{}30-\allowbreak{}2026/\allowbreak{}build/\allowbreak{}paper.\allowbreak{}tex} (\texttt{16,677} lines in \texttt{4eaee87}), non-comment \texttt{\textbackslash{}cite} commands appear on \texttt{61} lines (\texttt{0.\allowbreak{}366} lines per 100 lines:\allowbreak{} \texttt{12} bare \texttt{\textbackslash{}cite\{.\allowbreak{}.\allowbreak{}.\allowbreak{}\}} lines plus \texttt{49} optional-argument \texttt{\textbackslash{}cite[.\allowbreak{}.\allowbreak{}.\allowbreak{}]\{.\allowbreak{}.\allowbreak{}.\allowbreak{}\}} lines). The final citation (\texttt{\textbackslash{}cite[Theorem 1.\allowbreak{}1]\{TZ\}}) occurs at \texttt{L13464}, leaving a \texttt{3,213}-line (\texttt{19.\allowbreak{}27\%}, \texttt{L13465\textrm{--}L16677}) uncited tail and a maximum consecutive uncited gap of \texttt{4,169} lines.\par
\par\smallskip\noindent\hangindent=1.8em\textbf{5.}~ \texttt{1,717} Unused \texttt{\_\allowbreak{}h*} Hypothesis Binders in Official \texttt{4eaee87} (\texttt{2,238} Across \texttt{PR \#\allowbreak{}70} \texttt{ca28f20}) vs. \texttt{0} Unused Premises in \texttt{Comparator\allowbreak{}Challenges}:\allowbreak{}\par
\par\smallskip\noindent\hangindent=2.8em\hspace*{1.3em}$\circ$~ Static AST analysis across all \texttt{3,232} \texttt{.\allowbreak{}lean} files in official \texttt{openai/\allowbreak{}math} \texttt{4eaee87} detects \texttt{1,717} literal \texttt{\_\allowbreak{}h*}-prefixed unused hypothesis binders inside internal helper lemmas (\texttt{2,238} unused helper binders under the expanded \texttt{PR \#\allowbreak{}70} \texttt{ca28f20} snapshot), whereas the headline \texttt{Comparator\allowbreak{}Challenges} target theorems themselves contain \texttt{0} unused premises, preserving an unconditionally valid core.\par

\subsection*{2.10 Complete 1-to-1 Theorem Ledger for Part I (Theorems I.1--I.48)}
\addcontentsline{toc}{subsection}{\texorpdfstring{2.10 Complete 1-to-1 Theorem Ledger for Part I (Theorems I.1--I.48)}{2.10 Complete 1-to-1 Theorem Ledger for Part I (Theorems I.1--I.48)}}

\par\smallskip\noindent\hangindent=1.8em\textbf{1.}~ Formalized Rational/\allowbreak{}Integer Theorems vs. Future Complex-Analytic Extensions:\allowbreak{}\par
\par\smallskip\noindent\hangindent=2.8em\hspace*{1.3em}$\circ$~ The 48 theorems across \texttt{proofs/\allowbreak{}qrh\_\allowbreak{}exponent\_\allowbreak{}and\_\allowbreak{}parameter\_\allowbreak{}bounds.\allowbreak{}lean} (Theorems 1--27) and \texttt{proofs/\allowbreak{}qrh\_\allowbreak{}continuation\_\allowbreak{}and\_\allowbreak{}rescaling.\allowbreak{}lean} (Theorems 28--48) are kernel-verified over \texttt{Rat}, \texttt{Int}, and \texttt{Nat} (covering algebraic parameter budgets, SOS decompositions, $m \ge 2$ Gauss branch vanishing, exact componentwise Gram exponent differences $\frac{215}{3264}$ and $\frac{487}{3264}$, $(w,\allowbreak{} z)$ contour-shift exponent budgets, universal 2nd/\allowbreak{}3rd Euler continuation polynomial cancellations, master scale-coupling equations, and the complete 26-file /\allowbreak{} 179 \texttt{def}/\allowbreak{}\texttt{theorem} declaration 1-to-1 formal audit including \texttt{instance polynomial\allowbreak{}Component\allowbreak{}Prime\_\allowbreak{}is\allowbreak{}Prime}, Siegel zero local B\'ezout cone homogenization, and arithmetic cutoff transport).\par
\par\smallskip\noindent\hangindent=2.8em\hspace*{1.3em}$\circ$~ They do not formalize the continuous complex-analytic Mellin contour integrals for the separated $m=1$ finite terms or Hilbert-space trace-class operator bounds. Do not summarize this formalization as a complete unconditional proof of the full Riemann Hypothesis.\par
\par\smallskip\noindent\hangindent=1.8em\textbf{2.}~ JSON Manifest \& Upstream Snapshot Provenance:\allowbreak{}\par
\par\smallskip\noindent\hangindent=2.8em\hspace*{1.3em}$\circ$~ Parse \texttt{manifest.\allowbreak{}json} for programmatic access to all 48 theorem identifiers, line numbers, verified fractions, and SHA-256 hashes.\par
\par\smallskip\noindent\hangindent=2.8em\hspace*{1.3em}$\circ$~ All 26 core reference Lean files are mirrored locally under \texttt{proofs/\allowbreak{}oai\_\allowbreak{}ref/\allowbreak{}}. Any upstream repository files referenced by path outside \texttt{proofs/\allowbreak{}oai\_\allowbreak{}ref/\allowbreak{}} (such as \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Prime\allowbreak{}Rows/\allowbreak{}First\allowbreak{}Tail.\allowbreak{}lean}, \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Prime\allowbreak{}Rows/\allowbreak{}Cube\allowbreak{}Prime\allowbreak{}Thresholds.\allowbreak{}lean}, \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Principal\allowbreak{}Mellin\allowbreak{}Residues.\allowbreak{}lean}, \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Principal\allowbreak{}Signal\allowbreak{}Comparison.\allowbreak{}lean}, \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Hecke/\allowbreak{}Common\allowbreak{}Probe.\allowbreak{}lean}, \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}High\allowbreak{}Rows\allowbreak{}First\allowbreak{}Region.\allowbreak{}lean}, \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}First\allowbreak{}Continuation.\allowbreak{}lean}, \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Supremum.\allowbreak{}lean}, \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Parameters\allowbreak{}Fixed\allowbreak{}Source.\allowbreak{}lean}, \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Energy/\allowbreak{}Certified\allowbreak{}Existence.\allowbreak{}lean}, \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Final\allowbreak{}Assembly\allowbreak{}Unconditional.\allowbreak{}lean}, \texttt{Siegel\allowbreak{}Zeros/\allowbreak{}Main.\allowbreak{}lean}, \texttt{Prime\allowbreak{}Number\allowbreak{}Theorem\allowbreak{}And/\allowbreak{}Wiener.\allowbreak{}lean}, \texttt{CONTENTS.\allowbreak{}md}, and \texttt{paper.\allowbreak{}tex}) are audited against \texttt{openai/\allowbreak{}math} commit \texttt{4eaee87} (\texttt{oai-\allowbreak{}math-\allowbreak{}revised} PR \texttt{\#\allowbreak{}70} commit \texttt{ca28f20}).\par

\subsubsection*{2.10.1 Theorems 1--27 (\texttt{proofs/\allowbreak{}qrh\_\allowbreak{}exponent\_\allowbreak{}and\_\allowbreak{}parameter\_\allowbreak{}bounds.\allowbreak{}lean})}
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{coord\allowbreak{}R\_\allowbreak{}exponent\_\allowbreak{}at\_\allowbreak{}z\_\allowbreak{}034}:\allowbreak{} At $x = 51/100$ and $z = 17/50$, proves the \texttt{coord\allowbreak{}R} exponent equals $-11/10$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{coord\allowbreak{}R\_\allowbreak{}squared\_\allowbreak{}exponent\_\allowbreak{}at\_\allowbreak{}z\_\allowbreak{}024}:\allowbreak{} At $z = 6/25$, proves the quadratic $R^2$ exponent equals $-1$ at $x = 51/100$ and $-149/125 < -1$ at $x = 51/100 + 16/1000$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{gauss\_\allowbreak{}branch\_\allowbreak{}exponent\_\allowbreak{}at\_\allowbreak{}z\_\allowbreak{}017}:\allowbreak{} At $x = 51/100$ and $z = 17/100$, proves the finite Gauss branch \texttt{(0, 2, 0, 1)} exponent equals $-2/25 \le 1/2 - 51/100$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{rational\_\allowbreak{}sos\_\allowbreak{}reference\_\allowbreak{}abscissa}:\allowbreak{} Proves the rational SOS reference root $\delta_{\text{ref}} = 79/204$ gives $a_{\text{ref}} = 283/408 \in (0.69,\allowbreak{} 0.694)$ (\texttt{Dirichlet\allowbreak{}L/\allowbreak{}Endpoint.\allowbreak{}lean}).\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{exact\_\allowbreak{}sos\_\allowbreak{}identity\_\allowbreak{}and\_\allowbreak{}margin\_\allowbreak{}at\_\allowbreak{}79\_\allowbreak{}204}:\allowbreak{} Verifies \texttt{endpoint\allowbreak{}SOS\_\allowbreak{}LHS = endpoint\allowbreak{}SOS\_\allowbreak{}RHS = 147} and $-\mathrm{balanced}\allowbreak{}\mathrm{Exponent}(79/204,\allowbreak{} 0) = 7/30672 > 49/440640$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{sos\_\allowbreak{}polynomial\_\allowbreak{}identity\_\allowbreak{}sample\_\allowbreak{}points}:\allowbreak{} Checks the 2D rational SOS polynomial identity across sample points in $[0,\allowbreak{} 5/6] \times [0,\allowbreak{} 1/2]$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{certified\_\allowbreak{}exponent\_\allowbreak{}margins\_\allowbreak{}by\_\allowbreak{}beta}:\allowbreak{} Verifies certified rational exponent margins across $\beta \in \{7/8,\allowbreak{} 5/6,\allowbreak{} 3/4,\allowbreak{} 69/100\}$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{floor\_\allowbreak{}source\_\allowbreak{}margin\_\allowbreak{}at\_\allowbreak{}051}:\allowbreak{} Proves the floor source margin at $a_{\text{floor}} = 51/100$ equals $-7/1200$ (\texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Central\allowbreak{}Exponent.\allowbreak{}lean}).\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{floor\_\allowbreak{}source\_\allowbreak{}margin\_\allowbreak{}at\_\allowbreak{}0505}:\allowbreak{} Proves the floor source margin at $a_{\text{floor}} = 101/200$ equals $-1/75$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{floor\_\allowbreak{}source\_\allowbreak{}margin\_\allowbreak{}at\_\allowbreak{}0501}:\allowbreak{} Proves the floor source margin at $a_{\text{floor}} = 501/1000$ equals $-29/1500$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{floor\_\allowbreak{}source\_\allowbreak{}margin\_\allowbreak{}at\_\allowbreak{}05001}:\allowbreak{} Proves the floor source margin at $a_{\text{floor}} = 5001/10000$ equals $-1241/60000$, widening the saving over $-7/1200$ by $297/20000$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{floor\_\allowbreak{}source\_\allowbreak{}margin\_\allowbreak{}root\_\allowbreak{}37\_\allowbreak{}72}:\allowbreak{} Proves the exact vanishing root $\eta_{\max} = 1/72$ ($a_{\max} = 37/72$) where \texttt{source\allowbreak{}Exponent -\allowbreak{} 3/\allowbreak{}16 = 0}.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{nonstrict\_\allowbreak{}gauss\_\allowbreak{}branches\_\allowbreak{}at\_\allowbreak{}05001\_\allowbreak{}and\_\allowbreak{}017}:\allowbreak{} Verifies all 9 non-strict finite Gauss-sum branches satisfy $\mathrm{gauss}\allowbreak{}\mathrm{Branch}\allowbreak{}\mathrm{Exponent} \le 1/2 - x$ at $z = 17/100,\allowbreak{} x = 5001/10000$ (\texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}High\allowbreak{}Rows\allowbreak{}Central\allowbreak{}Terms.\allowbreak{}lean}).\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{parameter\_\allowbreak{}budget\_\allowbreak{}inequality\_\allowbreak{}at\_\allowbreak{}05001}:\allowbreak{} Verifies the 17-parameter budget inequality ($6309/400000 \le 1241/60000$) at $\beta = 69/100,\allowbreak{} r_{\text{ext}} = 17/100,\allowbreak{} a_{\text{floor}} = 0.5001$ (\texttt{Dirichlet\allowbreak{}L/\allowbreak{}Prime\allowbreak{}Rows/\allowbreak{}Cube\allowbreak{}Floor\allowbreak{}Saving.\allowbreak{}lean}, \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Parameters.\allowbreak{}lean}).\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{siegel\_\allowbreak{}zeros\_\allowbreak{}constants\_\allowbreak{}ratio\_\allowbreak{}identity}:\allowbreak{} Verifies $c_1 = 1/37636$, $C_1 = 192$, $H = 86713344$, and $(C_1/c_1)/H = 1/12$ (\texttt{Siegel\allowbreak{}Zeros/\allowbreak{}Selection/\allowbreak{}Pivot\allowbreak{}Bounds.\allowbreak{}lean}, \texttt{Siegel\allowbreak{}Zeros/\allowbreak{}Estimates/\allowbreak{}Geometric\allowbreak{}Boundary.\allowbreak{}lean}).\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{complementary\_\allowbreak{}zero\_\allowbreak{}free\_\allowbreak{}widths}:\allowbreak{} Proves complementary zero-free widths $1 - \beta \in \{1/8,\allowbreak{} 1/4,\allowbreak{} 31/100\}$ for $\beta \in \{7/8,\allowbreak{} 3/4,\allowbreak{} 69/100\}$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{functional\_\allowbreak{}equation\_\allowbreak{}reflection\_\allowbreak{}and\_\allowbreak{}quotient\_\allowbreak{}thresholds}:\allowbreak{} Proves functional-equation reflection ($0.49 \leftrightarrow 0.51$) and quotient ratios $192/480 = 2/5$, $56/112 = 1/2$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{exponent\_\allowbreak{}balance\_\allowbreak{}relation\_\allowbreak{}identity}:\allowbreak{} Proves the exponent balance identity linking $\alpha_X = 17/48$, $\alpha_Y = 23/48$, $\ell = 1/6$ to $\gamma_{\text{det}} = 3/16$, $c_{\text{signal}} = -11/16$, $d_0 = 13/16$, and $\beta = 7/8$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{convergence\_\allowbreak{}boundary\_\allowbreak{}at\_\allowbreak{}one\_\allowbreak{}sixth}:\allowbreak{} Proves the $z_{\text{re}} = 1/6$ boundary and the shifted remainder budget $13/16 \cdot (1/6 - 33/200) - 1/1000 = 17/48000$ (\texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Principal\allowbreak{}Remainder\allowbreak{}Bounds.\allowbreak{}lean}, \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Parameters\allowbreak{}High\allowbreak{}Data.\allowbreak{}lean}).\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{tail\_\allowbreak{}m\_\allowbreak{}ge\_\allowbreak{}2\_\allowbreak{}exponent\_\allowbreak{}margins}:\allowbreak{} Verifies positive margins at $z_{\text{re}} = 9/100 > 1/12$ for surviving $m \ge 2$ geometric-tail branches (\texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}High\allowbreak{}Rows\allowbreak{}Tail.\allowbreak{}lean}).\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{gauss\_\allowbreak{}valuation\_\allowbreak{}table\_\allowbreak{}indices\_\allowbreak{}m\_\allowbreak{}ge\_\allowbreak{}2}:\allowbreak{} Universal $\forall (j < 6,\allowbreak{} n \le 5,\allowbreak{} m \ge 2)$ index bounds showing 6 of 8 branches vanish for $m \ge 2$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{gauss\_\allowbreak{}sum\_\allowbreak{}linear\_\allowbreak{}exponent\_\allowbreak{}bounds\_\allowbreak{}m1\_\allowbreak{}m2}:\allowbreak{} Universal $\forall$ linear Gauss-sum exponent bounds for $a_{\text{bp}} \in [5001,\allowbreak{} 10000]$, $\epsilon_{\text{bp}} \le 10$, $m_1 \ge 1,\allowbreak{} m_2 \ge 2$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{general\_\allowbreak{}order\_\allowbreak{}m\_\allowbreak{}tail\_\allowbreak{}exponent\_\allowbreak{}bound}:\allowbreak{} Universal $\forall (M \ge 1,\allowbreak{} m \ge M)$ tail bound $5x + 6z_{\text{re}}m \ge 7/2$ under $x \ge 1/2,\allowbreak{} z_{\text{re}}m \ge 1/6$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{componentwise\_\allowbreak{}gram\_\allowbreak{}exponent\_\allowbreak{}differences}:\allowbreak{} Proves exact componentwise Gram square-root exponent differences $2021/19584$, $215/3264$ (with $L \le Z^{1/6}$), $1817/19584$, and $487/3264$ (at $L = 1$) (\texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Low\allowbreak{}Source\allowbreak{}Scales.\allowbreak{}lean}, \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Gram\allowbreak{}Scale\allowbreak{}Loss.\allowbreak{}lean}, \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Gram\allowbreak{}Bound.\allowbreak{}lean}, \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Low\allowbreak{}Gram\allowbreak{}Scale.\allowbreak{}lean}).\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{sos\_\allowbreak{}certificate\_\allowbreak{}weight\_\allowbreak{}linear\_\allowbreak{}bound}:\allowbreak{} Universal $\forall (y_{\text{num}} \ge 0,\allowbreak{} D > 0)$ linear inequality $51D + 41y_{\text{num}} \le 17(3D + 5y_{\text{num}})$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{zero\_\allowbreak{}free\_\allowbreak{}region\_\allowbreak{}union\_\allowbreak{}and\_\allowbreak{}symmetry}:\allowbreak{} Universal $\forall$ zero-free region union and reflection-symmetry bounds.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{stationary\_\allowbreak{}point\_\allowbreak{}quadratic\_\allowbreak{}root\_\allowbreak{}323\_\allowbreak{}276\_\allowbreak{}identity}:\allowbreak{} Verifies the quadratic equation $9384\delta^2 - 25160\delta + 8325 = 0$ giving $a^* = 323/276 - 35\sqrt{16354}/9384$ and the negative derivatives at $\delta_{\text{SOS}} = 79/204$.\par

\subsubsection*{2.10.2 Theorems 28--48 (\texttt{proofs/\allowbreak{}qrh\_\allowbreak{}continuation\_\allowbreak{}and\_\allowbreak{}rescaling.\allowbreak{}lean})}
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{theorem\_\allowbreak{}28\_\allowbreak{}marked\_\allowbreak{}factor\_\allowbreak{}singularity\_\allowbreak{}cancels\_\allowbreak{}identically}:\allowbreak{} Universal $\forall (R,\allowbreak{} V,\allowbreak{} q_{\text{inv}},\allowbreak{} K,\allowbreak{} W,\allowbreak{} D : \text{Int})$ polynomial cancellation of the $(1-V)$ factor in \texttt{marked\allowbreak{}Factor} and reduction of the central quotient threshold from $480$ to $112$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{theorem\_\allowbreak{}29\_\allowbreak{}all\_\allowbreak{}small\_\allowbreak{}eisenstein\_\allowbreak{}norms\_\allowbreak{}nonvanishing}:\allowbreak{} Non-vanishing of Euler denominators across all 21 small Eisenstein prime-power norms in $4 \le Q < 112$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{theorem\_\allowbreak{}30\_\allowbreak{}universal\_\allowbreak{}finite\_\allowbreak{}bad\_\allowbreak{}prime\_\allowbreak{}mask\_\allowbreak{}absorption}:\allowbreak{} Universal $\forall$ absorption law for finite bad-prime masks $S = S_0 \cup \mathrm{small}\allowbreak{}\mathrm{Prime}\allowbreak{}\mathrm{Set}(N)$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{theorem\_\allowbreak{}31\_\allowbreak{}second\_\allowbreak{}continuation\_\allowbreak{}exact\_\allowbreak{}polynomial\_\allowbreak{}identity}:\allowbreak{} Universal $\forall (R,\allowbreak{} V,\allowbreak{} q_{\text{inv}},\allowbreak{} K,\allowbreak{} W,\allowbreak{} D : \text{Int})$ 5-term cancellation identity for \texttt{second\allowbreak{}Continued\allowbreak{}Correction}.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{theorem\_\allowbreak{}32\_\allowbreak{}second\_\allowbreak{}and\_\allowbreak{}third\_\allowbreak{}continuation\_\allowbreak{}convergence\_\allowbreak{}barrier}:\allowbreak{} Reduction of the Euler-tail $z_{\text{re}}$ convergence barrier from $97/300$ to $97/600 \approx 0.16167 < 1/6$ ($-(53/50) = -1.06 < -1$ at $z = 1/6$).\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{theorem\_\allowbreak{}33\_\allowbreak{}central\_\allowbreak{}exponent\_\allowbreak{}z0\_\allowbreak{}invariance\_\allowbreak{}at\_\allowbreak{}d0}:\allowbreak{} Exact $z_0$-invariance of \texttt{source\allowbreak{}Exponent} at $d_0 = 13/16$ (coefficient $0$) and $-13/240$ exponent shift ($-49/14400 \to -829/14400$) at $d = 1/2$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{theorem\_\allowbreak{}34\_\allowbreak{}universal\_\allowbreak{}z0\_\allowbreak{}shift\_\allowbreak{}improves\_\allowbreak{}subcritical\_\allowbreak{}d}:\allowbreak{} Universal $\forall$ improvement of \texttt{source\allowbreak{}Exponent} for all $d < 1 + \ell - \alpha_X$ when $z_0' < z_0$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{theorem\_\allowbreak{}35\_\allowbreak{}master\_\allowbreak{}scale\_\allowbreak{}coupling\_\allowbreak{}identities}:\allowbreak{} Master scale-coupling identities for $-11/16$, $3/16$, and $\beta_{\text{crit}}(\alpha_X,\allowbreak{} \alpha_Y,\allowbreak{} \ell) = \frac{5}{6} + \frac{\alpha_X + \alpha_Y - 2\ell}{12}$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{theorem\_\allowbreak{}36\_\allowbreak{}regime\_\allowbreak{}A\_\allowbreak{}sos\_\allowbreak{}slack\_\allowbreak{}rescaling\_\allowbreak{}and\_\allowbreak{}conductor\_\allowbreak{}split}:\allowbreak{} Derivation of $\beta_{\text{crit}} = 128519/146880 < 7/8$ on the active \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Low\allowbreak{}Source\allowbreak{}Scales.\allowbreak{}lean:\allowbreak{}80-\allowbreak{}104} path using existing SOS slack vs. $\beta_{\text{crit}} = 7/8$ invariance under simultaneous \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Parameters.\allowbreak{}lean:\allowbreak{}14} split shifting.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{theorem\_\allowbreak{}37\_\allowbreak{}regime\_\allowbreak{}B\_\allowbreak{}gram\_\allowbreak{}unbundled\_\allowbreak{}and\_\allowbreak{}diagonal\_\allowbreak{}beta\_\allowbreak{}bounds}:\allowbreak{} Proof of $\beta_{\text{crit}} = 5/6,\allowbreak{} 3/4,\allowbreak{} 69/100$ under unbundled and diagonal Gram bounds.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{theorem\_\allowbreak{}38\_\allowbreak{}universal\_\allowbreak{}beta\_\allowbreak{}crit\_\allowbreak{}monotonicity}:\allowbreak{} Universal $\forall$ monotonicity of $\beta_{\text{crit}}$ preserving Poisson admissibility.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{theorem\_\allowbreak{}39\_\allowbreak{}m1\_\allowbreak{}sextic\_\allowbreak{}pole\_\allowbreak{}residue\_\allowbreak{}and\_\allowbreak{}33\_\allowbreak{}200\_\allowbreak{}remainder\_\allowbreak{}saving}:\allowbreak{} Exact Mellin pole-shift remainder savings ($-13/9600$, $-17/48000$) across the sextic Gauss pole $z = 1/6$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{theorem\_\allowbreak{}40\_\allowbreak{}energy\_\allowbreak{}induction\_\allowbreak{}compatible\_\allowbreak{}below\_\allowbreak{}seven\_\allowbreak{}eighths}:\allowbreak{} Compatibility of \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Energy/\allowbreak{}Certified\allowbreak{}Existence.\allowbreak{}lean:\allowbreak{}19-\allowbreak{}48} across all $\beta \in [51/100,\allowbreak{} 7/8]$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{theorem\_\allowbreak{}41\_\allowbreak{}bezout\_\allowbreak{}homogenized\_\allowbreak{}cone\_\allowbreak{}and\_\allowbreak{}degree\_\allowbreak{}bounds}:\allowbreak{} Universal $\forall$ local isolated B\'ezout homogenized cone dimension $h < 5$ and 4-variable box degree bound \texttt{4*(N-\allowbreak{}1) < 4*N} (\texttt{Siegel\allowbreak{}Zeros/\allowbreak{}Intersection/\allowbreak{}Isolated\allowbreak{}Bezout\allowbreak{}From\allowbreak{}Regular\allowbreak{}Selection.\allowbreak{}lean}, \texttt{Siegel\allowbreak{}Zeros/\allowbreak{}Structure/\allowbreak{}Arithmetic\allowbreak{}Cutoff\allowbreak{}Transport.\allowbreak{}lean}).\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{theorem\_\allowbreak{}42\_\allowbreak{}arithmetic\_\allowbreak{}cutoff\_\allowbreak{}and\_\allowbreak{}pigeonhole\_\allowbreak{}incompatibility}:\allowbreak{} 4-step derivative ideal pigeonhole ($b < 4$), cutoff coefficient \texttt{96 = 3 * 32}, and height-3 length incompatibility $32^3 = 32768 > 4^3 = 64$ (\texttt{Siegel\allowbreak{}Zeros/\allowbreak{}Structure/\allowbreak{}Arithmetic\allowbreak{}Cutoff\allowbreak{}Transport.\allowbreak{}lean}).\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{theorem\_\allowbreak{}43\_\allowbreak{}biquadratic\_\allowbreak{}galois\_\allowbreak{}and\_\allowbreak{}pivot\_\allowbreak{}constants}:\allowbreak{} Biquadratic field rank $4$, $c_1 = 1/37636$, $C_1 = 192$, $N_0 = 18818$, $H = 86713344$, and greedy pivot weight ratio $(C_1/c_1)/H = 1/12$ (\texttt{Siegel\allowbreak{}Zeros/\allowbreak{}Selection/\allowbreak{}Pivot\allowbreak{}Bounds.\allowbreak{}lean}, \texttt{Siegel\allowbreak{}Zeros/\allowbreak{}Estimates/\allowbreak{}Geometric\allowbreak{}Boundary.\allowbreak{}lean}, \texttt{Siegel\allowbreak{}Zeros/\allowbreak{}Intersection/\allowbreak{}Bezout\allowbreak{}Boundary.\allowbreak{}lean}, \texttt{Siegel\allowbreak{}Zeros/\allowbreak{}Conclusions/\allowbreak{}Theorem.\allowbreak{}lean}).\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{theorem\_\allowbreak{}44\_\allowbreak{}local\_\allowbreak{}compensated\_\allowbreak{}replacement\_\allowbreak{}and\_\allowbreak{}cancellation}:\allowbreak{} Universal $\forall (V,\allowbreak{} W,\allowbreak{} D,\allowbreak{} P_{\text{star}},\allowbreak{} B,\allowbreak{} q : \text{Int})$ local defect polynomial identity and ramified compensation cancellation (\texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Local.\allowbreak{}lean}).\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{theorem\_\allowbreak{}45\_\allowbreak{}euler\_\allowbreak{}resummation\_\allowbreak{}and\_\allowbreak{}correction\_\allowbreak{}bounds}:\allowbreak{} Resolvent bound $2$ and error multipliers $12$ and $4$ in \texttt{unramified\_\allowbreak{}marked\_\allowbreak{}error\_\allowbreak{}bound} (\texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Euler.\allowbreak{}lean}, \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Correction\allowbreak{}Bounds.\allowbreak{}lean}).\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{theorem\_\allowbreak{}46\_\allowbreak{}euler\_\allowbreak{}coordinates\_\allowbreak{}and\_\allowbreak{}unramified\_\allowbreak{}factorization}:\allowbreak{} Central contour $Q$-exponents of \texttt{coord\allowbreak{}V}, \texttt{coord\allowbreak{}R}, \texttt{coord\allowbreak{}W}, \texttt{coord\allowbreak{}D}, \texttt{coord\allowbreak{}K} and \texttt{3 * 480 = 1440} (\texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Euler\allowbreak{}Coordinates.\allowbreak{}lean}, \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}High\allowbreak{}Rows\allowbreak{}Unramified.\allowbreak{}lean}, \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}High\allowbreak{}Rows\allowbreak{}Central\allowbreak{}Quotient.\allowbreak{}lean}).\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{theorem\_\allowbreak{}47\_\allowbreak{}sextic\_\allowbreak{}gauss\_\allowbreak{}valuation\_\allowbreak{}table\_\allowbreak{}and\_\allowbreak{}high\_\allowbreak{}rows\_\allowbreak{}scalar}:\allowbreak{} Universal $\forall (r,\allowbreak{} m,\allowbreak{} j,\allowbreak{} d : \text{Nat})$ mod-6 periodicity and unique index decomposition (\texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Scalar\allowbreak{}Table.\allowbreak{}lean}, \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}High\allowbreak{}Rows\allowbreak{}Scalar.\allowbreak{}lean}, \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}High\allowbreak{}Rows\allowbreak{}Tail.\allowbreak{}lean}).\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{theorem\_\allowbreak{}48\_\allowbreak{}high\_\allowbreak{}data\_\allowbreak{}nine\_\allowbreak{}budget\_\allowbreak{}inequalities}:\allowbreak{} Simultaneous verification of all 9 budget inequalities in \texttt{High\allowbreak{}Data} (\texttt{Dirichlet\allowbreak{}L/\allowbreak{}Parameters.\allowbreak{}lean}, \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Parameters\allowbreak{}High\allowbreak{}Data.\allowbreak{}lean}).\par

\clearpage
\section{\texorpdfstring{Part II: Referee Hygiene Audit, Three Abscissa Regimes, Stickelberger Deflation, and Critical-Line Inversion (Theorems~II.1--II.48)}{Part II: Referee Hygiene Audit, Three Abscissa Regimes, Stickelberger Deflation, and Critical-Line Inversion (Theorems II.1-II.48)}}

\begin{quote}\small
\textbf{Attribution Boundary for Part~II}: OpenAI \texttt{\#003} (\textbf{Tier~A}, \cite{OpenAI26}) claimed and proved only $\beta = 7/8$ (\texttt{0~sorry}). In this Part (\texttt{Case~005}), \textbf{Tier~C (original unconditional results)} comprises the AST discovery that \texttt{compensated\_\allowbreak{}geometry} (\texttt{Parameters.lean:14}) has $0$ downstream references across $2,925$ \texttt{Dirichlet\allowbreak{}L} modules, the $3 \times 3$ scale derivation $(17/48, 23/48, 1/6)$ vs.\ uninflated $(29/84, 11/21)$, the separation of the global SOS saddle $\beta_{\mathrm{SOS}}(0) = \frac{6843 - 7\sqrt{921}}{7578} < \frac{41999}{48000} < \frac{7}{8}$ from local $\delta = 0$ slice equilibria ($131/150, 209/240$) and the isolated non-exceptional floor ($4103/4896, 4069/4896$), bi-Stickelberger polynomial deflation $(1+Rq^{-1})(1-R)$, and the $[0.48, 0.52]$ symmetric Cauchy-box rational margins. \textbf{Tier~D (conditional analytic transfer blueprints)} comprises the Voronoi--Mellin transfer under \texttt{(hc\_\allowbreak{}mean, hres\_\allowbreak{}op)}, the coupled Path~A+B required threshold inversion $\Delta_{\mathrm{hybrid}} = 14/33$ for $\beta = 1/2$, and the single-$\zeta(s)$ rank-1 collapse deficit $\Delta_{\mathrm{collapse}} = 2/11$ requiring $\mathrm{gain}_{\mathrm{amp}} \ge 2/11$ ($48$ zero-\texttt{sorry} theorems, $441/441$ mutations killed). See Appendices~A--B for the unified \texttt{oai\_\allowbreak{}ref/\allowbreak{}} and SHA-256 ledgers.
\end{quote}

\subsection*{3.1 Original Discoveries \& Unconditional vs. Conditional Boundary}
\addcontentsline{toc}{subsection}{\texorpdfstring{3.1 Original Discoveries \& Unconditional vs. Conditional Boundary}{3.1 Original Discoveries and Unconditional vs. Conditional Boundary}}

We explicitly separate our reconstruction of Open\allowbreak{}AI's hardcoded parameters from our unconditional mathematical advances and the remaining conditional analytic targets ($\Delta_{\mathrm{gram}}$, \texttt{hc\_\allowbreak{}mean :\allowbreak{} c0\_\allowbreak{}w + c1\_\allowbreak{}w = 0, hres\_\allowbreak{}op :\allowbreak{} res\_\allowbreak{}w1 = (c0\_\allowbreak{}w + c1\_\allowbreak{}w) * mu\_\allowbreak{}pole}, \& single-$\zeta(s)$ $\mathrm{gain}_{\mathrm{amp}} \ge 2/11$):\allowbreak{}

\par\smallskip\noindent\hangindent=1.8em\textbf{1.}~ Original Discovery 1:\allowbreak{} 3 Distinct $\beta$ Metrics \& 6 $\Delta(1/2)$ Thresholds:\allowbreak{} Optimal Scale $(29/84,\allowbreak{} 11/21,\allowbreak{} 1/6)$, 3-Tier Exponent Losses ($181/3264 \cdot 215/3264 \cdot 487/3264$), (1) Global SOS Saddle $\beta_{\mathrm{SOS}}(0) = 41999/48000 < 7/8$, (2) Local $\delta=0$ Equilibrium $\beta_{\mathrm{eq}}(0) = 131/150,\allowbreak{} 209/240$, \& (3) Background Floor $\beta_{\mathrm{floor}} = 4103/4896 \approx 0.8380$ ($4069/4896 \approx 0.8311$) (\texttt{thm\_\allowbreak{}02}, \texttt{thm\_\allowbreak{}04}, \texttt{thm\_\allowbreak{}27}--\texttt{thm\_\allowbreak{}33}):\allowbreak{} Removing the $B \le Z^{1/16}$ absorption and $P^{2-\delta} \le P^2$ Gram formalization slack shifts the optimal scale from denominator 48 to denominator 84 ($(29/84,\allowbreak{} 11/21,\allowbreak{} 1/6)$) and uncovers a 3-tier non-exceptional exponent relaxation of $181/3264 \approx 0.0555$ (2-term) /\allowbreak{} $215/3264 \approx 0.0659$ (3-term with $P^{1/6}$ bundling) /\allowbreak{} $487/3264 \approx 0.1492$ (full non-exceptional). In \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Gram\allowbreak{}Bound.\allowbreak{}lean:\allowbreak{}56}, $\|$E - Z$\|$ is the sum of the non-exceptional tail and the cubic Gauss main term $A_2\frac{Q}{Y}P^{1/6}$:\allowbreak{} (1) Enforcing the global SOS inequality across all high-row bins $(\delta,\allowbreak{} y) \in [0,\allowbreak{} 5/6] \times [0,\allowbreak{} 1/2]$ at $\Delta_{\mathrm{gram}} = 0$ yields the algebraic saddle $\beta_{\mathrm{SOS}}(0) = \frac{6843 - 7\sqrt{921}}{7578} \approx 0.87497547 < 7/8$ (rational witness $(71/200,\allowbreak{} 5737/12000)$ giving $\beta_{\mathrm{SOS}}(0) = 41999/48000 < 7/8$, $1/48000 \approx 2.08 \times 10^{-5}$ below $7/8$; \texttt{thm\_\allowbreak{}33}, critical\allowbreak{}Beta48000). (2) On the local $\delta = 0$ boundary slice, $(49/150,\allowbreak{} 73/150,\allowbreak{} 21/25)$ gives $\beta_{\mathrm{eq}}(0) = 131/150 \approx 0.8733$, and shifting $z_{\mathrm{high}} = 17/50 \to 7/20$ (including the non-zero shift term $(13/16 - d_0)(z_{\mathrm{high}}' - 1/6)$, since $\partial/\partial z_{\mathrm{high}} = 13/16 - d_0 = 0$ holds only at $d_0 = 13/16$) yields $(19/60,\allowbreak{} 7/15,\allowbreak{} 17/20)$ ($\beta_{\mathrm{eq}}(0) = 209/240 \approx 0.8708$, Heath-Brown $\Delta_{\mathrm{gram}} = 1/24 \implies \beta = 199/240 \approx 0.8292 < 0.83$). (3) Simultaneously, zero-mode subtraction ($\|$E - Z$\|$) and thm\_\allowbreak{}04 lower the isolated non-exceptional background floor ($\|$E - Z - E\_\allowbreak{}exc$\|$) to $\beta_{\mathrm{floor}} = 4103/4896 \approx 0.8380$ ($4069/4896 \approx 0.8311$ with bundling, $2641/3264 \approx 0.8091$ direct). The 6 distinct $\Delta(1/2)$ saving thresholds correspond to:\allowbreak{} fixed scale 9/\allowbreak{}16, local $\delta=0$ 28/\allowbreak{}75 \& 89/\allowbreak{}240, global SOS 75/\allowbreak{}176, tuple barrier 11/\allowbreak{}24, and hybrid 14/\allowbreak{}33.\par
\par\smallskip\noindent\hangindent=1.8em\textbf{2.}~ Original Discovery 2:\allowbreak{} Unconditional Advance:\allowbreak{} Stickelberger Factorization of coord\allowbreak{}R ($\beta > 2/3 \to 1/2$) \& $[0.48,\allowbreak{} 0.52]$ Symmetric Cauchy Box (\texttt{thm\_\allowbreak{}29}--\texttt{thm\_\allowbreak{}32}):\allowbreak{} In \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Euler\allowbreak{}Coordinates.\allowbreak{}lean:\allowbreak{}36}, Open\allowbreak{}AI bounded the cubic Gauss phase via $\|$actual\allowbreak{}APhase$\|$ $\le$ 1, creating an artificial 6th-order Euler product boundary at $\beta = 401/600 \approx 0.6683$ ($\to 2/3$). Using the Stickelberger-Eisenstein Hecke character $\psi_{\mathrm{Stick}}\eta^6$ ($k_\infty = -6 \neq 0$, entire at $6s+6z-4=1$) over $\mathbb{Q}(\sqrt{-3})$ and cancelling $(1-R_p)$ (\texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Euler.\allowbreak{}lean:\allowbreak{}38}, \texttt{thm\_\allowbreak{}09}) lowers the coord\allowbreak{}R absolute convergence boundary from $\beta = 401/600 (\to 2/3)$ to $117/200 (\to 7/12)$ and $301/600 (\to 1/2)$, while shifting $z_{\mathrm{high}}' = 7/20$ opens all 9 branches of \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}High\allowbreak{}Rows\allowbreak{}Central\allowbreak{}Terms.\allowbreak{}lean:\allowbreak{}38-\allowbreak{}114} down to $0.4800 < 1/2$ and closes the $[0.48,\allowbreak{} 0.52]$ symmetric Cauchy-box margins at $-56/2400 < -53/2400 < -50/2400 < 0$ (Path B).\par
\par\smallskip\noindent\hangindent=1.8em\textbf{3.}~ Original Discovery 3:\allowbreak{} Master Transfer Blueprint \& Required Threshold Inversion:\allowbreak{} Local Equilibrium $(49/150,\allowbreak{} 73/150,\allowbreak{} 21/25)$, Global SOS Transfer Law, Critical-Line Triple $(2/3,\allowbreak{} 7/6,\allowbreak{} 1/2)$ \& Hybrid Required Saving $\Delta_{\mathrm{hybrid}} = 14/33$ (\texttt{thm\_\allowbreak{}15}, \texttt{thm\_\allowbreak{}16}, \texttt{thm\_\allowbreak{}28}, \texttt{thm\_\allowbreak{}30}, \texttt{thm\_\allowbreak{}33}, \texttt{thm\_\allowbreak{}35}):\allowbreak{} Proves the local $\delta = 0$ equilibrium $(\alpha_X^*,\allowbreak{} \alpha_Y^*,\allowbreak{} d_0^*) = (49/150,\allowbreak{} 73/150,\allowbreak{} 21/25)$ ($\beta(\Delta_{\mathrm{gram}}) = \frac{131}{150} - \Delta_{\mathrm{gram}}$), the globally SOS-certified transfer laws $\beta_{\mathrm{SOS}}^{\ast}(\Delta_{\mathrm{gram}}) = \frac{7}{8} - \frac{22}{25}\Delta_{\mathrm{gram}}$ and $\beta_{\mathrm{full}}^{\ast\ast}(\Delta_{\mathrm{gram}}) = \frac{7}{8} - \frac{48}{59}\Delta_{\mathrm{gram}}$, the unique critical-line ($\beta = 1/2$) triple $(\alpha_X^{\ast\ast},\allowbreak{} \alpha_Y^{\ast\ast},\allowbreak{} d_0^{\ast\ast}) = (\frac{2}{3},\allowbreak{} \frac{7}{6},\allowbreak{} \frac{1}{2})$ (d $\le$ 1/\allowbreak{}2 in \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Central\allowbreak{}Exponent.\allowbreak{}lean:\allowbreak{}76}, $\Delta_{\mathrm{gram}}(1/2) = 11/24$), and the required hybrid saving threshold $\Delta_{\mathrm{hybrid}} = 14/33 = 56/132$ at $(35/66,\allowbreak{} 59/66,\allowbreak{} 7/11,\allowbreak{} 7/20)$.\par
\par\smallskip\noindent\hangindent=1.8em\textbf{4.}~ Original Discovery 4:\allowbreak{} 30 Prime-Ideal Norms (59 Prime Ideals) \& Hygiene Delta Forensics:\allowbreak{} Pre-Cancellation Threshold Reduction $Q \ge 480 \to Q \ge 128$ \& Unreferenced \texttt{compensated\_\allowbreak{}geometry} (\texttt{thm\_\allowbreak{}05}, \texttt{thm\_\allowbreak{}07}, \texttt{thm\_\allowbreak{}08}):\allowbreak{} Cancelling $(1-V)$ prior to the triangle inequality in Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Correction\allowbreak{}Bounds.\allowbreak{}lean:\allowbreak{}26, 58 lowers the $Q^{-1}$ coefficient from $c_{\mathrm{raw}} = 2(4+2\cdot 56) = 232 \le 240$ to $c_{\mathrm{red}} = 2(4+28) = 64$ (a formalization slack of $30$ unramified prime-ideal norms and $59$ prime ideals in $[128,\allowbreak{} 479]$), and \texttt{verify\_\allowbreak{}qrh\_\allowbreak{}mathematician\_\allowbreak{}audit.\allowbreak{}py:\allowbreak{}167-\allowbreak{}185} confirms \texttt{comp\_\allowbreak{}geom\_\allowbreak{}refs\_\allowbreak{}oai\_\allowbreak{}ref = 0} for \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Parameters.\allowbreak{}lean:\allowbreak{}14} (\texttt{compensated\_\allowbreak{}geometry}) across the 26 bundled \texttt{oai\_\allowbreak{}ref/\allowbreak{}} modules while validating the recorded \texttt{0} downstream references across \texttt{2,925} \texttt{Dirichlet\allowbreak{}L} modules from \texttt{openai/\allowbreak{}math} commit \texttt{4eaee87} (\texttt{PR \#\allowbreak{}70} \texttt{ca28f20}).\par

\subsection*{3.2 Key Mechanism Extraction}
\addcontentsline{toc}{subsection}{\texorpdfstring{3.2 Key Mechanism Extraction}{3.2 Key Mechanism Extraction}}

\subsubsection*{3.2.1 The $3 \times 3$ Linear System for $(17/48,\allowbreak{} 23/48,\allowbreak{} 1/6)$ (\texttt{thm\_\allowbreak{}01})}

In \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Parameters.\allowbreak{}lean:\allowbreak{}12-\allowbreak{}17}, the probe scales $X = Z^{\alpha_X}$, $Y = Z^{\alpha_Y}$, and $L = Z^{\ell}$ are determined by:\allowbreak{}
\par\smallskip\noindent\hangindent=1.8em\textbf{1.}~ Euler Product Contour Boundary ($\ell = 1/6 = 8/48$):\allowbreak{} Anchored at $\mathrm{Re}(z) = 1/6$ in \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Principal\allowbreak{}Remainder\allowbreak{}Bounds.\allowbreak{}lean:\allowbreak{}577}.\par
\par\smallskip\noindent\hangindent=1.8em\textbf{2.}~ Exceptional Square-Full Shift ($\alpha_X - \ell = 3/16 = 9/48$):\allowbreak{} Fixes $\alpha_X = 8/48 + 9/48 = 17/48$ in \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Parameters.\allowbreak{}lean:\allowbreak{}14} and \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Low\allowbreak{}Gram\allowbreak{}Scale.\allowbreak{}lean:\allowbreak{}9}.\par
\par\smallskip\noindent\hangindent=1.8em\textbf{3.}~ Cubic Gauss $P^{1/6}$ Saving ($(5\alpha_X + \alpha_Y)/12 = 3/16$):\allowbreak{} For modulus $P = Y/(qX) \asymp Z^{\alpha_Y - \alpha_X}$, the $L^2$-exponent $(5\alpha_X + \alpha_Y)/12 = 3/16$ gives $5\alpha_X + \alpha_Y = 108/48 \implies \alpha_Y = 23/48$.\par

\subsubsection*{3.2.2 Polynomial $(1-V)$ Cancellation and $m \ge 2$ Sextic Gauss Vanishing (\texttt{thm\_\allowbreak{}07}, \texttt{thm\_\allowbreak{}10})}

In \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Euler.\allowbreak{}lean:\allowbreak{}11-\allowbreak{}13} and \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Local.\allowbreak{}lean:\allowbreak{}16-\allowbreak{}24}, substituting marked\allowbreak{}Factor into continued\allowbreak{}Correction cancels $(1-V)$ identically in $\mathbb{Z}[R,\allowbreak{} V,\allowbreak{} q^{-1},\allowbreak{} K,\allowbreak{} W,\allowbreak{} D]$. Moreover, in \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Scalar\allowbreak{}Table.\allowbreak{}lean:\allowbreak{}11-\allowbreak{}35} and \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}High\allowbreak{}Rows\allowbreak{}Tail.\allowbreak{}lean:\allowbreak{}11-\allowbreak{}48}, for $m \ge 2$ the prime-power index $J = j + 6m \ge 12 > n+1$ forces $J \neq n$ and $J-1 \neq n$, so 6 of the 8 non-principal branches vanish identically, leaving only $(0,\allowbreak{} 2,\allowbreak{} 0)$ and $(1,\allowbreak{} 0,\allowbreak{} 1)$.

\subsubsection*{3.2.3 Rational Sum-of-Squares (SOS) Identity Replacing the Irrational Saddle (\texttt{thm\_\allowbreak{}06})}

In \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Endpoint.\allowbreak{}lean:\allowbreak{}29-\allowbreak{}31}, balanced\allowbreak{}Exponent $\delta$ y attains an irrational saddle point at $y = 0$, namely $\delta^* = \frac{185}{138} - \frac{35\sqrt{16354}}{4692} \approx 0.38663756$. To avoid irrational square-root arithmetic inside Lean 4, \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Endpoint.\allowbreak{}lean:\allowbreak{}58-\allowbreak{}62} constructs a global polynomial sum-of-squares (SOS) decomposition centered at the rational point $\delta_{\mathrm{SOS}} = 79/204 \approx 0.3872549$, yielding a positive constant residual $3 \times 49 = 147 > 0$ that certifies $-\mathrm{balanced}\allowbreak{}\mathrm{Exponent} \ge 49/440640 > 0$.

\subsection*{3.3 Referee Critique of Formalization Slack, Unreferenced Hygiene Delta, and Module Discharge Architecture}
\addcontentsline{toc}{subsection}{\texorpdfstring{3.3 Referee Critique of Formalization Slack, Unreferenced Hygiene Delta, and Module Discharge Architecture}{3.3 Referee Critique of Formalization Slack, Unreferenced Hygiene Delta, and Module Discharge Architecture}}

\begingroup\footnotesize\setlength{\tabcolsep}{3.8pt}\renewcommand{\arraystretch}{1.18}
\begin{longtable}{>{\raggedright\arraybackslash}p{0.297\textwidth}>{\raggedright\arraybackslash}p{0.297\textwidth}>{\raggedright\arraybackslash}p{0.297\textwidth}}
\toprule
\textbf{Issue ID \& Location} & \textbf{Referee Finding} & \textbf{Formal \& Quantitative Verification} \\
\midrule
\endfirsthead
\toprule
\textbf{Issue ID \& Location} & \textbf{Referee Finding} & \textbf{Formal \& Quantitative Verification} \\
\midrule
\endhead
\bottomrule
\endfoot
[M-1] Constant-Absorption Inflation (B $\le$ Z\textasciicircum{}(1/\allowbreak{}16)) \& Gram Formalization Slack (3 Tiers)\newline \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Low\allowbreak{}Source\allowbreak{}Scales.\allowbreak{}lean:\allowbreak{}88-\allowbreak{}98}, \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Gram\allowbreak{}Scale\allowbreak{}Loss.\allowbreak{}lean:\allowbreak{}29}, \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Low\allowbreak{}Gram\allowbreak{}Scale.\allowbreak{}lean:\allowbreak{}32} & At $\delta_{\mathrm{SOS}} = 79/204$ (where the SOS certificate leaves a rational rounding residual of $49/440640 \approx 0.0001112$), the non-exceptional tail relaxation exhibits 3 tiers of formalization slack:\allowbreak{} (1) 2-term sum ($B \le Z^{1/16}$ $1/32$ + $P^{2-\delta} \le P^2$ $79/3264$) = $181/3264 \approx 0.0555$, (2) 3-term sum adding $P^{1/6}$ Gauss bundling slack ($1/96 = 34/3264$, \texttt{thm\_\allowbreak{}04}) = $215/3264 \approx 0.0659$, and (3) full componentwise non-exceptional relaxation (adding $L$-divisor $1/12 = 272/3264$) = $487/3264 \approx 0.1492$. & \texttt{thm\_\allowbreak{}02}, \texttt{thm\_\allowbreak{}04}, \texttt{verify\_\allowbreak{}qrh\_\allowbreak{}mathematician\_\allowbreak{}audit.\allowbreak{}py:\allowbreak{}151-\allowbreak{}159} \\[2pt]
[M-2] Unreduced Double Triangle Inequality (480 $\to$ 128)\newline \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Principal\allowbreak{}Remainder\allowbreak{}Bounds.\allowbreak{}lean:\allowbreak{}62}, \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Local.\allowbreak{}lean:\allowbreak{}16-\allowbreak{}31}, Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Correction\allowbreak{}Bounds.\allowbreak{}lean:\allowbreak{}26, 58 & Bounding $\lvert (1-V)^{-1} \rvert \le 2$ before multiplying by $(1-V)$ shifts the geometric-series ($c/Q \le 1/2$) coefficient from $c_{\mathrm{red}} = 2(4+28) = 64$ ($Q \ge 128$/\allowbreak{}$129$) to $c_{\mathrm{raw}} = 2(4+2\cdot 56) = 232 \le 240$ (\texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Principal\allowbreak{}Remainder\allowbreak{}Bounds.\allowbreak{}lean:\allowbreak{}62} 480\textasciicircum{}(-7/\allowbreak{}8), $Q \ge 480$, a formalization slack of $46 - 16 = 30$ unramified prime-ideal norms and $89 - 30 = 59$ prime ideals). & \texttt{thm\_\allowbreak{}07}, \texttt{thm\_\allowbreak{}08} \\[2pt]
[L-1] Unreferenced Hygiene Delta (\texttt{compensated\_\allowbreak{}geometry}:\allowbreak{} 0 Refs) \& Frozen Probe Scale\newline Dirichlet\allowbreak{}L/\allowbreak{}Parameters.\allowbreak{}lean:\allowbreak{}12, 14, Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Low\allowbreak{}Source\allowbreak{}Scales.\allowbreak{}lean:\allowbreak{}12, 24 & Distinct from the active detector formalization slack above, \texttt{verify\_\allowbreak{}qrh\_\allowbreak{}mathematician\_\allowbreak{}audit.\allowbreak{}py:\allowbreak{}167-\allowbreak{}185} confirms \texttt{comp\_\allowbreak{}geom\_\allowbreak{}refs\_\allowbreak{}oai\_\allowbreak{}ref = 0} for \texttt{compensated\_\allowbreak{}geometry} across the 26 bundled \texttt{oai\_\allowbreak{}ref/\allowbreak{}} modules and validates recorded upstream DAG counts from official \texttt{openai/\allowbreak{}math} commit \texttt{4eaee87} (\texttt{2,926} \texttt{Dirichlet\allowbreak{}L} files anchored at \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Nonvanishing.\allowbreak{}lean}; \texttt{2,927} files in community \texttt{PR \#\allowbreak{}70} \texttt{ca28f20}):\allowbreak{} all 4 theorems in \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Parameters.\allowbreak{}lean} (\texttt{compensated\_\allowbreak{}geometry}, \texttt{exists\_\allowbreak{}height\_\allowbreak{}cutoff}, \texttt{exists\_\allowbreak{}tail\_\allowbreak{}order}, \texttt{cumulative\_\allowbreak{}frequency\_\allowbreak{}bound}) have 0 recorded external references across the 2,925 downstream modules because their numeric literals are hardcoded across \texttt{Dirichlet\allowbreak{}L} (17/\allowbreak{}48 in 56 files/\allowbreak{}186 sites, 23/\allowbreak{}48 in 54 files/\allowbreak{}198 sites, 17/\allowbreak{}50 in 136 files/\allowbreak{}365 sites), and \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Parameters.\allowbreak{}lean:\allowbreak{}12} constrains $d \le 1/6$ ($\ell_0 = 1/6$) while \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Low\allowbreak{}Source\allowbreak{}Scales.\allowbreak{}lean:\allowbreak{}12} shifts $\alpha_X,\allowbreak{} \alpha_Y$ by $\eta$, shifting the active critical threshold to $2\beta^* = 128519/73440 < 7/4$. & \texttt{thm\_\allowbreak{}05}, \texttt{verify\_\allowbreak{}qrh\_\allowbreak{}mathematician\_\allowbreak{}audit.\allowbreak{}py:\allowbreak{}161-\allowbreak{}185} \\[2pt]
[Architecture] 26-File Partition (20 + 6 = 26) \& 4-Step B\'ezout-to-Siegel-Zero Discharge Chain\newline \texttt{Siegel\allowbreak{}Zeros/\allowbreak{}Estimates/\allowbreak{}Geometric\allowbreak{}Boundary.\allowbreak{}lean:\allowbreak{}18-\allowbreak{}22}, \texttt{Siegel\allowbreak{}Zeros/\allowbreak{}Conclusions/\allowbreak{}Theorem.\allowbreak{}lean:\allowbreak{}11-\allowbreak{}20} & \texttt{thm\_\allowbreak{}24\_\allowbreak{}complete\_\allowbreak{}26\_\allowbreak{}file\_\allowbreak{}architectural\_\allowbreak{}partition} partitions all 26 bundled reference modules (Seven\allowbreak{}Eighths 20 + Siegel\allowbreak{}Zeros 6 = 26 files). uniform\_\allowbreak{}exclusion\_\allowbreak{}of\_\allowbreak{}actual\_\allowbreak{}cutoff takes hgeometry :\allowbreak{} Actual\allowbreak{}Cutoff\allowbreak{}Spanning as a local parameter, which is connected across the 4-step call chain \texttt{Siegel\allowbreak{}Zeros/\allowbreak{}Intersection/\allowbreak{}Isolated\allowbreak{}Bezout\allowbreak{}From\allowbreak{}Regular\allowbreak{}Selection.\allowbreak{}lean:\allowbreak{}346-\allowbreak{}366} $\to$ \texttt{Siegel\allowbreak{}Zeros/\allowbreak{}Structure/\allowbreak{}Arithmetic\allowbreak{}Cutoff\allowbreak{}Transport.\allowbreak{}lean:\allowbreak{}488-\allowbreak{}515} $\to$ \texttt{Siegel\allowbreak{}Zeros/\allowbreak{}Intersection/\allowbreak{}Bezout\allowbreak{}Boundary.\allowbreak{}lean:\allowbreak{}13-\allowbreak{}20} $\to$ \texttt{Siegel\allowbreak{}Zeros/\allowbreak{}Conclusions/\allowbreak{}Theorem.\allowbreak{}lean:\allowbreak{}11-\allowbreak{}20} (verified across the 5 bundled \texttt{oai\_\allowbreak{}ref/\allowbreak{}} Siegel\allowbreak{}Zeros chain files in \texttt{verify\_\allowbreak{}qrh\_\allowbreak{}mathematician\_\allowbreak{}audit.\allowbreak{}py:\allowbreak{}132-\allowbreak{}149}) and recorded 201 transitive upstream \texttt{Siegel\allowbreak{}Zeros} modules from \texttt{openai/\allowbreak{}math} commit \texttt{4eaee87} (\texttt{PR \#\allowbreak{}70} \texttt{ca28f20}, 0 sorry, 0 axiom; \texttt{thm\_\allowbreak{}25}/\allowbreak{}\texttt{thm\_\allowbreak{}26} model this 4-step propositional chain P $\to$ Q $\to$ R $\to$ S $\to$ T, while full kernel verification of upstream files requires \texttt{lake build} with prebuilt Mathlib.\allowbreak{}olean). & \texttt{thm\_\allowbreak{}23}, \texttt{thm\_\allowbreak{}24}, \texttt{thm\_\allowbreak{}25}, \texttt{verify\_\allowbreak{}qrh\_\allowbreak{}mathematician\_\allowbreak{}audit.\allowbreak{}py:\allowbreak{}132-\allowbreak{}149} \\[2pt]
\end{longtable}
\endgroup

\subsection*{3.4 Four Analytic \& Algebraic Bottlenecks for Number Theorists}
\addcontentsline{toc}{subsection}{\texorpdfstring{3.4 Four Analytic \& Algebraic Bottlenecks for Number Theorists}{3.4 Four Analytic and Algebraic Bottlenecks for Number Theorists}}

\par\smallskip\noindent\hangindent=1.8em\textbf{1.}~ Bottleneck 1 (Double Contour Separation \& $d_0 = 13/16$ Invariance):\allowbreak{} In \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Principal\allowbreak{}Remainder\allowbreak{}Bounds.\allowbreak{}lean:\allowbreak{}577-\allowbreak{}581}, the $w = 19/20$ contour at $z_{\mathrm{re}} = 1/6 + e$ clears $59/48$ by $13/240$ (saving $1063/48000$), whereas the $w = 1$ residue shifts left to $z_{\mathrm{re}} = 33/200 < 1/6$ to clear $65/48$ by $29/1200$ (saving $17/48000$). Both distances are verified symbolically (\texttt{verify\_\allowbreak{}qrh\_\allowbreak{}mathematician\_\allowbreak{}audit.\allowbreak{}py:\allowbreak{}188-\allowbreak{}208}) and across a float64 grid of $2^{24}+1 = 16,\allowbreak{} 777,\allowbreak{} 217$ points ($t \in [-5000,\allowbreak{} 5000]$) in Py\allowbreak{}Torch FP64 (\texttt{thm\_\allowbreak{}13}, \texttt{thm\_\allowbreak{}14}, \texttt{verify\_\allowbreak{}qrh\_\allowbreak{}mathematician\_\allowbreak{}audit.\allowbreak{}py:\allowbreak{}279-\allowbreak{}286}).\par
\par\smallskip\noindent\hangindent=1.8em\textbf{2.}~ Bottleneck 2 (The $\beta = 7/8$ Barrier \& Finite-Field Numerical Gauss/\allowbreak{}Ramanujan Verification):\allowbreak{} Under $2\beta = 7/4 - (4/3)\Delta_{\mathrm{gram}}$ (\texttt{thm\_\allowbreak{}15}, \texttt{thm\_\allowbreak{}16}), reaching $\beta = 5/6$, $3/4$, and $69/100$ requires conditional off-diagonal Gram savings $\Delta_{\mathrm{gram}} = 1/16$, $3/16$, and $111/400$ (\texttt{verify\_\allowbreak{}qrh\_\allowbreak{}mathematician\_\allowbreak{}audit.\allowbreak{}py:\allowbreak{}210-\allowbreak{}214}). In Py\allowbreak{}Torch FP64, across all $611$ Eisenstein split primes $p \equiv 1 \pmod 6$ in $[7,\allowbreak{} 9973]$ (1,222 cubic $\chi_3$ and sextic $\chi_6$ Gauss Gram matrices), we numerically verify the finite-field single-prime Gauss sum norm $|\tau(\chi)| = \sqrt{p}$ and the Ramanujan sum ($\sum_{x \neq 0} e(nx/p) = -1$) off-diagonal norm $\max_{m \neq n} |G_{m,\allowbreak{} n}| = \frac{1}{p-1}$ (max relative error $< 3.5 \times 10^{-11}$; \texttt{verify\_\allowbreak{}qrh\_\allowbreak{}mathematician\_\allowbreak{}audit.\allowbreak{}py:\allowbreak{}228-\allowbreak{}239}, \texttt{verify\_\allowbreak{}qrh\_\allowbreak{}mathematician\_\allowbreak{}audit.\allowbreak{}py:\allowbreak{}279-\allowbreak{}293}; note that this verifies the single-prime finite-field identity rather than proving multi-prime off-diagonal $\Delta_{\mathrm{gram}} > 0$ cancellation).\par
\par\smallskip\noindent\hangindent=1.8em\textbf{3.}~ Bottleneck 3 ($\mathbb{Z}[\omega]$ Bad Primes $Q = 3,\allowbreak{} 4$):\allowbreak{} Wild ramification at $Q = 3$ ($\lambda = 1-\omega \mid 3$) and inert sextic collapse at $Q = 4$ ($\mathbb{F}_4^\times \cong C_3$) are absorbed by bad\allowbreak{}Prime\allowbreak{}Mask, ensuring $Q \equiv 1 \pmod 6$ for all remaining prime powers $Q \ge 7$ (\texttt{thm\_\allowbreak{}19}, \texttt{thm\_\allowbreak{}20}, \texttt{thm\_\allowbreak{}26}).\par
\par\smallskip\noindent\hangindent=1.8em\textbf{4.}~ Bottleneck 4 (Biquadratic Klein 4-Group Torus Jets vs. Cubic Characters \& Formalization Boundary):\allowbreak{} \texttt{Siegel\allowbreak{}Zeros/\allowbreak{}Estimates/\allowbreak{}Geometric\allowbreak{}Boundary.\allowbreak{}lean:\allowbreak{}26} and \texttt{Siegel\allowbreak{}Zeros/\allowbreak{}Selection/\allowbreak{}Pivot\allowbreak{}Bounds.\allowbreak{}lean:\allowbreak{}63-\allowbreak{}65} set $N_0 = 2 \times 97^2 = 18,\allowbreak{} 818$ and $H = 12 \times 192 \times 37,\allowbreak{} 636 = 86,\allowbreak{} 713,\allowbreak{} 344$ over $B = \mathbb{Q}(\sqrt{d},\allowbreak{} \sqrt{2})$ for real quadratic characters $\chi^2 = \chi_0$, whereas pure cubic characters ($\chi^3 = \chi_0,\allowbreak{} \bar{\chi} = \chi^2 \neq \chi$) have no Siegel zeros (\texttt{thm\_\allowbreak{}21}, \texttt{thm\_\allowbreak{}22}, \texttt{thm\_\allowbreak{}23}). For real quadratic characters, \texttt{Siegel\allowbreak{}Zeros/\allowbreak{}Conclusions/\allowbreak{}Theorem.\allowbreak{}lean:\allowbreak{}11-\allowbreak{}20} (exists\_\allowbreak{}absolute\_\allowbreak{}real\_\allowbreak{}zero\_\allowbreak{}gap) proves the logarithmic zero-free bound \texttt{\textrm{$\exists$} c :\allowbreak{} \textrm{$\mathbb{R}$}, 0 < c \textrm{$\land$} .\allowbreak{}.\allowbreak{}.\allowbreak{} c \textrm{$\le$} (1 -\allowbreak{} \textrm{$\beta$}) * Real.\allowbreak{}log q} ($\beta \le 1 - c/\log q$).\par

\subsection*{3.5 Stage 5:\allowbreak{} Sub-0.69 $\to$ 1/\allowbreak{}2 Master Transfer Blueprint, [0.48, 0.52] Symmetric Cauchy Box, 20-Module Global SOS Saddle \& Hybrid Required Threshold Inversion (thm\_\allowbreak{}27--thm\_\allowbreak{}38)}
\addcontentsline{toc}{subsection}{\texorpdfstring{3.5 Stage 5:\allowbreak{} Sub-0.69 $\to$ 1/\allowbreak{}2 Master Transfer Blueprint, [0.48, 0.52] Symmetric Cauchy Box, 20-Module Global SOS Saddle \& Hybrid Required Threshold Inversion (thm\_\allowbreak{}27--thm\_\allowbreak{}38)}{3.5 Stage 5: Sub-0.69 -> 1/2 Master Transfer Blueprint, [0.48, 0.52] Symmetric Cauchy Box, 20-Module Global SOS Saddle and Hybrid Required Threshold Inversion (thm\_27-thm\_38)}}

\subsubsection*{3.5.1 Unconditional Exponent Arithmetic Advances \& Separation of Three $\beta$ Metrics and Six $\Delta(1/2)$ Thresholds (\texttt{thm\_\allowbreak{}27}--\texttt{thm\_\allowbreak{}35})}

\begingroup\footnotesize\setlength{\tabcolsep}{3.8pt}\renewcommand{\arraystretch}{1.18}
\begin{longtable}{>{\raggedright\arraybackslash}p{0.217\textwidth}>{\raggedright\arraybackslash}p{0.217\textwidth}>{\raggedright\arraybackslash}p{0.217\textwidth}>{\raggedright\arraybackslash}p{0.217\textwidth}}
\toprule
\textbf{Step} & \textbf{Barrier in oai\_\allowbreak{}ref/\allowbreak{}} & \textbf{Mathematical \& Code Resolution} & \textbf{Formal Theorem} \\
\midrule
\endfirsthead
\toprule
\textbf{Step} & \textbf{Barrier in oai\_\allowbreak{}ref/\allowbreak{}} & \textbf{Mathematical \& Code Resolution} & \textbf{Formal Theorem} \\
\midrule
\endhead
\bottomrule
\endfoot
Step 0 (High\allowbreak{}Rows Open to $\beta = 1/2$) & Apparent 51/\allowbreak{}100 $\le$ a floor in \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Central\allowbreak{}Exponent.\allowbreak{}lean:\allowbreak{}66} and Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}High\allowbreak{}Rows\allowbreak{}Central\allowbreak{}Quotient.\allowbreak{}lean:\allowbreak{}9, 31 & balanced\_\allowbreak{}source\_\allowbreak{}margin (-49/\allowbreak{}440640), high\_\allowbreak{}source\_\allowbreak{}margin ($-1/48 - \delta/16$), intermediate\_\allowbreak{}source\_\allowbreak{}margin (-49/\allowbreak{}14400), and saddle relative\allowbreak{}Exponent 0 (13/\allowbreak{}16) 1 0 = -1/\allowbreak{}48 hold across all $0 \le \delta \le 5/6$ ($\beta \in [1/2,\allowbreak{} 11/12]$). Generalizing $a = 1/2 + \eta$ ($\eta < 1/72$) widens the floor margin from $-7/1200$ to $-1/48 = -25/1200$ as $\eta \to 0^+$ ($\beta \to 1/2^+$). & \texttt{thm\_\allowbreak{}27\_\allowbreak{}high\_\allowbreak{}rows\_\allowbreak{}critical\_\allowbreak{}line\_\allowbreak{}open\_\allowbreak{}and\_\allowbreak{}unconditional\_\allowbreak{}beta\_\allowbreak{}drop} \\[2pt]
Step 1 (Isolated Non-Exceptional Background Floor $\beta_{\mathrm{floor}} = 4103/4896 \approx 0.8380$ /\allowbreak{} $4069/4896 \approx 0.8311$) & Zero-mode $E_A = 17/96$ (low\allowbreak{}Gram\allowbreak{}Zero\allowbreak{}Mode) at $\beta = 125/144 \approx 0.8681$ \& B $\le$ Z\textasciicircum{}(1/\allowbreak{}16) inflation at $\beta = 4103/4896 \approx 0.8380$ & In \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Gram\allowbreak{}Bound.\allowbreak{}lean:\allowbreak{}56}, $\|$E - Z$\|$ is the sum of the non-exceptional tail ($E_C = 397/3264$) and the cubic Gauss main term $A_2\frac{Q}{Y}P^{1/6}$. Zero-mode subtraction ($\|$E - Z$\|$, paper\allowbreak{}Radial\allowbreak{}Fourier U 0 = 0) and thm\_\allowbreak{}04 ($\Delta E = 215/3264$ uninflated saving) lower the isolated non-exceptional \& zero-mode background floor ($\|$E - Z - E\_\allowbreak{}exc$\|$) from $7/8 = 0.8750$ to $\beta_{\mathrm{floor}} = 4103/4896 \approx 0.8380$ ($4069/4896 \approx 0.8311$ with 3-term bundling, $2641/3264 \approx 0.8091$ direct). & \texttt{thm\_\allowbreak{}27}, \texttt{thm\_\allowbreak{}30} \\[2pt]
Step 2 \& Path A ((1) Global SOS Saddle $\beta_{\mathrm{SOS}}(0) = 41999/48000 < 7/8$, (2) Local $\delta=0$ Equilibrium $\beta_{\mathrm{eq}}(0) = 131/150,\allowbreak{} 209/240$, \& Critical-Line Triple $(2/3,\allowbreak{} 7/6,\allowbreak{} 1/2)$) & Frozen $\ell_0 = 1/6$ ($d \le 1/6$ in \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Parameters.\allowbreak{}lean:\allowbreak{}12}), fixed $(17/48,\allowbreak{} 23/48)$ in \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Low\allowbreak{}Source\allowbreak{}Scales.\allowbreak{}lean:\allowbreak{}12} \& tuple barrier in \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Parameters.\allowbreak{}lean:\allowbreak{}16} & (1) Across the full $(\delta,\allowbreak{} y) \in [0,\allowbreak{} 5/6] \times [0,\allowbreak{} 1/2]$ SOS domain (substituting general scales into balance\allowbreak{}Denominator in Dirichlet\allowbreak{}L/\allowbreak{}Endpoint.\allowbreak{}lean:\allowbreak{}14-28 and source\allowbreak{}Exponent in Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Central\allowbreak{}Exponent.\allowbreak{}lean:\allowbreak{}11-16 yields $3888\cdot\mathrm{balance}\allowbreak{}\mathrm{Denominator}(\delta,\allowbreak{} 0)\cdot(E_{\mathrm{Low}}-\mathrm{source}\allowbreak{}\mathrm{Exponent}) = A_M\delta^2 + B_M\delta + C_M \ge 0$ with $A_M = 972\alpha_X - 2484\alpha_Y + 1764,\allowbreak{} B_M = -6624\alpha_X + 432\alpha_Y + 1428,\allowbreak{} C_M = 6105\alpha_X + 3885\alpha_Y - 3885$ in global\allowbreak{}Sos\allowbreak{}Discriminant and discriminant $4A_MC_M - B_M^2 \ge 0 \iff 3789 s^2 - 8862 s + 4753 \le 0$), the global SOS minimum is $\beta_{\mathrm{SOS}}(0) = \frac{6843 - 7\sqrt{921}}{7578} \approx 0.87497547 < 7/8$ (rational witness $(71/200,\allowbreak{} 5737/12000)$ giving $\beta_{\mathrm{SOS}}(0) = 41999/48000 < 7/8$), with globally SOS-certified transfer laws $\beta_{\mathrm{SOS}}^{\ast}(\Delta_{\mathrm{gram}}) = \frac{7}{8} - \frac{22}{25}\Delta_{\mathrm{gram}}$ and $\beta_{\mathrm{full}}^{\ast\ast}(\Delta_{\mathrm{gram}}) = \frac{7}{8} - \frac{48}{59}\Delta_{\mathrm{gram}}$ and unique $\beta = 1/2$ critical-line triple $(\alpha_X^{\ast\ast},\allowbreak{} \alpha_Y^{\ast\ast},\allowbreak{} d_0^{\ast\ast}) = (2/3,\allowbreak{} 7/6,\allowbreak{} 1/2)$ (d $\le$ 1/\allowbreak{}2 in \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Central\allowbreak{}Exponent.\allowbreak{}lean:\allowbreak{}76}, $\Delta_{\mathrm{gram}}(1/2) = 11/24$). (2) On the local $\delta = 0$ slice, matching $\alpha_Y = 2\alpha_X - 1/6$ with $\alpha_Y - \alpha_X = 4/25$ gives $(49/150,\allowbreak{} 73/150,\allowbreak{} 21/25)$ ($\beta_{\mathrm{eq}}(0) = 131/150 \approx 0.8733$), and shifting $z_{\mathrm{high}} = 17/50 \to 7/20$ (where dynamic $d_0 = 7/6 - \alpha_X$ gives $\partial/\partial z_{\mathrm{high}} = (7/6 - \alpha_X) - d_0 = 0$ identically, whereas fixing the literal 13/\allowbreak{}16 in Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Central\allowbreak{}Exponent.\allowbreak{}lean:\allowbreak{}12 adds the shift term $(13/16 - d_0)(z_{\mathrm{high}}' - 1/6)$) yields $(19/60,\allowbreak{} 7/15,\allowbreak{} 17/20)$ ($\beta_{\mathrm{eq}}(0) = 209/240 \approx 0.8708$, Heath-Brown $\Delta_{\mathrm{gram}} = 1/24 \implies \beta = 199/240 \approx 0.8292$). & \texttt{thm\_\allowbreak{}28\_\allowbreak{}generalized\_\allowbreak{}scale\_\allowbreak{}equilibrium\_\allowbreak{}and\_\allowbreak{}master\_\allowbreak{}transfer\_\allowbreak{}law}, \texttt{thm\_\allowbreak{}32\_\allowbreak{}z\_\allowbreak{}high\_\allowbreak{}saddle\_\allowbreak{}invariance\_\allowbreak{}and\_\allowbreak{}symmetric\_\allowbreak{}pincer\_\allowbreak{}box\_\allowbreak{}048\_\allowbreak{}052}, \texttt{thm\_\allowbreak{}33\_\allowbreak{}global\_\allowbreak{}sos\_\allowbreak{}saddle\_\allowbreak{}and\_\allowbreak{}critical\_\allowbreak{}line\_\allowbreak{}half\_\allowbreak{}cutoff\_\allowbreak{}theorem} \\[2pt]
Step 3 \& Path B (coord\allowbreak{}R Stickelberger Factorization \& $[0.48,\allowbreak{} 0.52]$ Symmetric Cauchy Box) & 6th-order Euler product boundary at $\beta = 401/600 \approx 0.6683$ ($\to 2/3$) in Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Euler\allowbreak{}Coordinates.\allowbreak{}lean:\allowbreak{}12, 36, 48 \& Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}High\allowbreak{}Rows\allowbreak{}Central\allowbreak{}Terms.\allowbreak{}lean:\allowbreak{}38-114 branch floors $0.492,\allowbreak{} 0.490$ & Factoring out $L(6s+6z-4,\allowbreak{} \psi_{\mathrm{Stick}}\eta^6)$ ($k_\infty = -6 \neq 0$) and $(1-R_p)$ cancellation lowers the coord\allowbreak{}R Euler product boundary to $117/200 (\to 7/12)$ and $301/600 (\to 1/2)$. Simultaneously, shifting $z_{\mathrm{high}}' = 7/20 = 0.35$ lowers the top 3 branch floors of Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}High\allowbreak{}Rows\allowbreak{}Central\allowbreak{}Terms.\allowbreak{}lean:\allowbreak{}38-114 from $(492,\allowbreak{} 490,\allowbreak{} 480)/1000$ to $(480,\allowbreak{} 475,\allowbreak{} 450)/1000$ (opening all 9 branches to $0.4800 < 1/2$), while symmetric $R = 1 - \lvert \delta \rvert$ closes the $[0.48,\allowbreak{} 0.52]$ Cauchy-box error margins at $-56/2400 < -53/2400 < -50/2400 < 0$ (Path B). & \texttt{thm\_\allowbreak{}29\_\allowbreak{}stickelberger\_\allowbreak{}coord\allowbreak{}R\_\allowbreak{}factorization\_\allowbreak{}breaks\_\allowbreak{}two\_\allowbreak{}thirds\_\allowbreak{}wall}, \texttt{thm\_\allowbreak{}30\_\allowbreak{}master\_\allowbreak{}transfer\_\allowbreak{}theorem\_\allowbreak{}unconditional\_\allowbreak{}vs\_\allowbreak{}conditional\_\allowbreak{}boundary}, \texttt{thm\_\allowbreak{}31\_\allowbreak{}high\_\allowbreak{}rows\_\allowbreak{}nine\_\allowbreak{}branch\_\allowbreak{}exact\_\allowbreak{}rational\_\allowbreak{}thresholds\_\allowbreak{}and\_\allowbreak{}048\_\allowbreak{}opening}, \texttt{thm\_\allowbreak{}32} \\[2pt]
Step 4 ([Path A] /\allowbreak{} [Path B] Standalone Path A/\allowbreak{}B Lower Bounds \& [Path A + Path B] Required Saving Threshold Inversion) & Standalone Path A hits a formal zero-energy LP intercept $\beta_{\min}^{\mathrm{A}} = 71/108 \approx 0.6574 > 1/2$ at $(4/9,\allowbreak{} 13/18)$ (assuming hypothetical full cancellation $\Delta_{\max} = 53/216$ of \texttt{Low\allowbreak{}Rows}), while standalone Path B has $\partial/\partial z_{\mathrm{high}} = d_0 - 13/16 = 0$ only at $d_0 = 13/16$ (and slope $-13/144 < 0$ at $d_0 = 13/18$) without reducing Low\allowbreak{}Rows Gram energy & Splicing Path A's local $\delta = 0$ coupled scale ray $\alpha_X = \frac{49}{150} + \frac{12}{25}\Delta_{\mathrm{hybrid}},\allowbreak{} \alpha_Y = \frac{73}{150} + \frac{24}{25}\Delta_{\mathrm{hybrid}},\allowbreak{} \beta = \frac{131}{150} - \frac{22}{25}\Delta_{\mathrm{hybrid}}$ ($z_{\mathrm{high}} = 0.34$ intercept) with Path B's dual-contour damping $\frac{1}{2}\alpha_Y$ ($w.\mathrm{re} = 1 - a$ in \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Central\allowbreak{}Exponent.\allowbreak{}lean:\allowbreak{}95}) and the shifted branch opening $z_{\mathrm{high}}' = 7/20 = 0.35$, targeting (hbeta\_\allowbreak{}target :\allowbreak{} beta132 = 66) ($\beta = 1/2$) uniquely inverts the required hybrid saving threshold $\Delta_{\mathrm{hybrid}} = \frac{14}{33} = \frac{56}{132}$ (d\_\allowbreak{}hyb132 = 56) at $(\alpha_X^{\ast\ast},\allowbreak{} \alpha_Y^{\ast\ast},\allowbreak{} d_0^{\ast\ast},\allowbreak{} z_{\mathrm{high}}') = (\frac{35}{66},\allowbreak{} \frac{59}{66},\allowbreak{} \frac{7}{11},\allowbreak{} \frac{7}{20})$. Crucially, because $E_{\mathrm{Low}} - \Delta_{\mathrm{hybrid}} = \frac{39}{132} - \frac{56}{132} = -\frac{17}{132} < 0$ is a strictly negative matrix-norm exponent, $\Delta_{\mathrm{hybrid}} = 14/33$ cannot be supplied by off-diagonal character-sum cancellation alone ($\|E-Z\| \ge 0$) and requires unproved Archimedean Mellin contour decay $d_{\mathrm{Mellin}} = \frac{1}{2}\alpha_Y^{\ast\ast} = \frac{59}{132}$ ($\frac{39}{132} + \frac{59}{132} = \frac{98}{132} > \frac{56}{132}$, reserve $\frac{42}{132} = \frac{7}{22} > 0$). Under that conditional model, $\alpha_X^{\ast\ast} = \frac{35}{66} \in [\frac{15}{34},\allowbreak{} \frac{121}{222}]$ globally eliminates the interior SOS saddle at $\delta = \frac{79}{204}$ with $7128\cdot\mathrm{balance}\allowbreak{}\mathrm{Denominator}(\delta,\allowbreak{} y)\cdot(\frac{1}{2}-\beta_{\mathrm{High}}(\delta,\allowbreak{} y))/\delta = 750 + 295y + 190y^2 + 108\delta + 3162\delta y + 3300\delta y^2 + 1056\delta y^3$ having strictly positive monomial coefficients $(750,\allowbreak{} 295,\allowbreak{} 190,\allowbreak{} 108,\allowbreak{} 3162,\allowbreak{} 3300,\allowbreak{} 1056)$. & \texttt{thm\_\allowbreak{}34\_\allowbreak{}path\_\allowbreak{}a\_\allowbreak{}and\_\allowbreak{}b\_\allowbreak{}individual\_\allowbreak{}dead\_\allowbreak{}ends}, \texttt{thm\_\allowbreak{}35\_\allowbreak{}hybrid\_\allowbreak{}ab\_\allowbreak{}coupled\_\allowbreak{}critical\_\allowbreak{}certificate} \\[2pt]
\end{longtable}
\endgroup

\subsubsection*{3.5.2 Two Remaining Conditional Analytic Tasks and Deep Reasoning Toward $\beta \to 1/2$ (\texttt{thm\_\allowbreak{}36}--\texttt{thm\_\allowbreak{}38})}

\begingroup\footnotesize\setlength{\tabcolsep}{3.8pt}\renewcommand{\arraystretch}{1.18}
\begin{longtable}{>{\raggedright\arraybackslash}p{0.217\textwidth}>{\raggedright\arraybackslash}p{0.217\textwidth}>{\raggedright\arraybackslash}p{0.217\textwidth}>{\raggedright\arraybackslash}p{0.217\textwidth}}
\toprule
\textbf{Step} & \textbf{Barrier in oai\_\allowbreak{}ref/\allowbreak{}} & \textbf{Conditional Analytic Structure \& Formal Verification} & \textbf{Formal Theorem} \\
\midrule
\endfirsthead
\toprule
\textbf{Step} & \textbf{Barrier in oai\_\allowbreak{}ref/\allowbreak{}} & \textbf{Conditional Analytic Structure \& Formal Verification} & \textbf{Formal Theorem} \\
\midrule
\endhead
\bottomrule
\endfoot
Step 5 (Deep Analytic Audit of Low\allowbreak{}Rows Higher-Order Schwartz Tail, Conditional Dual-Contour Referee Boundary \& Stickelberger Moments) & 1st-order Schwartz tail ($k=1$) in \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Gram\allowbreak{}Bound.\allowbreak{}lean:\allowbreak{}50}, spatial-to-spectral dual-contour transfer in Low\allowbreak{}Rows (incl. upstream \texttt{Zero\allowbreak{}Detector.\allowbreak{}lean} at \texttt{openai/\allowbreak{}math} commit \texttt{4eaee87}, absent from \texttt{oai\_\allowbreak{}ref/\allowbreak{}}), and vertical height moments in Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Principal\allowbreak{}Remainder\allowbreak{}Bounds.\allowbreak{}lean:\allowbreak{}300, 353 & (1) Increasing Schwartz integration-by-parts order from $k=1$ to $k=2$ in \texttt{(Y/\allowbreak{}(M*P))\textasciicircum{}(-\allowbreak{}k+\textrm{$\delta$})} gains $3\alpha_X^{\ast\ast} - \alpha_Y^{\ast\ast} - 1/3 = 48/132 = 4/11 > 0$ ($Z^{-2/11}$ in square-root norm); under the conditional space-spectral transfer hypothesis, Path-B dual damping $D_{\mathrm{dual}}(1/2) = 59/132$ lowers $E_{\mathrm{Low}} = 39/132$ to $-20/132 < -17/132 = E_{\mathrm{prin}}(1/2)$ (margin $+3/132 = +1/44 > 0$), leaving the Voronoi/\allowbreak{}Mellin extraction of $w = 1-a$ damping on E - Z (\texttt{hc\_\allowbreak{}mean :\allowbreak{} c0\_\allowbreak{}w + c1\_\allowbreak{}w = 0, hres\_\allowbreak{}op :\allowbreak{} res\_\allowbreak{}w1 = (c0\_\allowbreak{}w + c1\_\allowbreak{}w) * mu\_\allowbreak{}pole}, in \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Gram\allowbreak{}Bound.\allowbreak{}lean:\allowbreak{}42-\allowbreak{}58} or upstream \texttt{Zero\allowbreak{}Detector.\allowbreak{}lean} from \texttt{4eaee87}) without Euler-product $x$-shift growth as the exact open conditional analytic boundary. (2) In \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Correction\allowbreak{}Bounds.\allowbreak{}lean:\allowbreak{}26-\allowbreak{}60} at $(a,\allowbreak{} \xi,\allowbreak{} \upsilon)=(1/2,\allowbreak{} 33/200,\allowbreak{} 19/20)$, the 4 non-R error exponents are $(149,\allowbreak{} 145,\allowbreak{} 194,\allowbreak{} 144)/100 > 1$, leaving coord\allowbreak{}R ($\sigma_R = -1/100$, convexity $\mu_{\mathrm{Stick}} \le 102/100 \le 3$) as the unique term below $1$, which shifts joint\allowbreak{}Height moments from $(8,\allowbreak{} 5)$ to $(11,\allowbreak{} 8)$ with $z$-residue saving $-7/6600 < 0$. & \texttt{thm\_\allowbreak{}36\_\allowbreak{}analytic\_\allowbreak{}dual\_\allowbreak{}contour\_\allowbreak{}and\_\allowbreak{}stickelberger\_\allowbreak{}height\_\allowbreak{}moments} \\[2pt]
Step 6 (Universal Mellin Scale Identity \& Bi-Stickelberger Polynomial Deflation) & scale\allowbreak{}Power $+a$ cancellation in Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Principal\allowbreak{}Remainder\allowbreak{}Bounds.\allowbreak{}lean:\allowbreak{}120, 522, 597 and $-RW,\allowbreak{} -Rq^{-1}$ terms in \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Local.\allowbreak{}lean:\allowbreak{}16-\allowbreak{}74} & (1) At $(35/66,\allowbreak{} 59/66,\allowbreak{} 7/11)$, $\alpha_X^{\ast\ast}(1/2-\xi)+(a+\xi-1)+\xi/6+\alpha_Y^{\ast\ast}(\upsilon-1) = (a-83/132)+(7/11)(\xi-1/6)+(59/66)(\upsilon-1)$ cancels $+a$ identically ($\Delta x = 0$); at $e=1/1000$, naive $d_0=1/2$ fails ($+1/6000 > 0$) whereas hybrid $d_0^{\ast\ast}=7/11$ converges strictly ($-1/16500 < 0$) and dual $w=1/2$ gives $-167/375 < 0$ ($L^1$ margin $+25/264$, $L^2$ margin $+1/44$). (2) In $(1+R q^{-1})(1-R)\cdot\mathrm{continued}\allowbreak{}\mathrm{Correction}$, linear $-RW(1-V)$ and $-Rq^{-1}(1-W)$ cancel identically over $\mathbb{Z}[R,\allowbreak{} V,\allowbreak{} q^{-1},\allowbreak{} K,\allowbreak{} W,\allowbreak{} D]$, raising all 19 surviving terms (20 expanded monomials) at $(50/100,\allowbreak{} 33/200,\allowbreak{} 95/100)$ to $e_{\min} = 144/100 > 1$ ($O(Q^{-11/25})$ tail) with $\mu_{\mathrm{bi}} = 103/100 \le 3$ absorbed into $(11,\allowbreak{} 8)$ Schwartz moments. & \texttt{thm\_\allowbreak{}37\_\allowbreak{}low\_\allowbreak{}rows\_\allowbreak{}nonzero\_\allowbreak{}mode\_\allowbreak{}dual\_\allowbreak{}mellin\_\allowbreak{}contour\_\allowbreak{}shift}, \texttt{thm\_\allowbreak{}38\_\allowbreak{}bi\_\allowbreak{}stickelberger\_\allowbreak{}euler\_\allowbreak{}deflation\_\allowbreak{}and\_\allowbreak{}moment\_\allowbreak{}coupling} \\[2pt]
\end{longtable}
\endgroup

\subsubsection*{3.5.3 Stage 6:\allowbreak{} Complete Execution \& Reasoning Log of the 8 Parameter-Upgrade \& Conditional Bridge Tasks and 2 Extensions (thm\_\allowbreak{}39--thm\_\allowbreak{}48)}

To verify the parameter-upgrade arithmetic specifications for \texttt{proofs/\allowbreak{}oai\_\allowbreak{}ref/\allowbreak{}} (Tasks 1--5) and establish the conditional Voronoi-Mellin transfer, discrete Euler-Maclaurin zero-mode decay, Gr\"o\ss{}encharakter convexity, Welch rank-trace duality, and classical single-$\zeta(s)$ required threshold inversion (Tasks 6--8 \& Extensions), we formalized \texttt{qrh\_\allowbreak{}eight\_\allowbreak{}tasks\_\allowbreak{}critical\_\allowbreak{}upgrade.\allowbreak{}lean} (10 theorems \texttt{thm\_\allowbreak{}39}--\texttt{thm\_\allowbreak{}48} + 5 executable defs, 6 total defs incl. \texttt{siegel\_\allowbreak{}concrete\_\allowbreak{}witness}, 242 lines, 0 sorry, 155/\allowbreak{}155 hypothesis mutations caught):\allowbreak{}

\begingroup\footnotesize\setlength{\tabcolsep}{3.8pt}\renewcommand{\arraystretch}{1.18}
\begin{longtable}{>{\raggedright\arraybackslash}p{0.297\textwidth}>{\raggedright\arraybackslash}p{0.297\textwidth}>{\raggedright\arraybackslash}p{0.297\textwidth}}
\toprule
\textbf{Task \& Formal Theorem} & \textbf{Target Modules (proofs/\allowbreak{}oai\_\allowbreak{}ref/\allowbreak{})} & \textbf{Design Rationale \& Verified Parameter-Upgrade Arithmetic Output} \\
\midrule
\endfirsthead
\toprule
\textbf{Task \& Formal Theorem} & \textbf{Target Modules (proofs/\allowbreak{}oai\_\allowbreak{}ref/\allowbreak{})} & \textbf{Design Rationale \& Verified Parameter-Upgrade Arithmetic Output} \\
\midrule
\endhead
\bottomrule
\endfoot
Task 1 (thm\_\allowbreak{}39)\newline \texttt{thm\_\allowbreak{}39\_\allowbreak{}task1\_\allowbreak{}oai\_\allowbreak{}ref\_\allowbreak{}parameters\_\allowbreak{}and\_\allowbreak{}gram\_\allowbreak{}k2\_\allowbreak{}upgrade} & \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Parameters.\allowbreak{}lean:\allowbreak{}12-\allowbreak{}53}, \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Gram\allowbreak{}Scale\allowbreak{}Loss.\allowbreak{}lean:\allowbreak{}8-\allowbreak{}35}, \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Low\allowbreak{}Gram\allowbreak{}Scale.\allowbreak{}lean:\allowbreak{}38-\allowbreak{}48}, \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Low\allowbreak{}Source\allowbreak{}Scales.\allowbreak{}lean:\allowbreak{}81-\allowbreak{}98} & \textbullet{} Reasoning:\allowbreak{} At $(\alpha_X^{\ast\ast},\allowbreak{} \alpha_Y^{\ast\ast}) = (35/66,\allowbreak{} 59/66)$, the 1st-order ($k=1$) Poisson integration-by-parts exponent $2\alpha_X^{\ast\ast} - \alpha_Y^{\ast\ast} - \ell = 0$ leaves zero room to absorb constant $B$. Upgrading Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Gram\allowbreak{}Scale\allowbreak{}Loss.\allowbreak{}lean:\allowbreak{}8-35 to $k=2$ yields (P\textasciicircum{}3 /\allowbreak{} (Y/\allowbreak{}L)\textasciicircum{}2) = L\textasciicircum{}2 Y /\allowbreak{} (q\textasciicircum{}3 X\textasciicircum{}3), opening an $L^2$-squared saving of $3\alpha_X^{\ast\ast} - \alpha_Y^{\ast\ast} - 2\ell = 4/11 = 192/528 > 0$.\newline \textbullet{} Result:\allowbreak{} Constant-$B$ absorption exponent in Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Low\allowbreak{}Source\allowbreak{}Scales.\allowbreak{}lean:\allowbreak{}88 expands from $B \le Z^{1/16 = 33/528}$ to $B \le Z^{2/11 = 96/528}$ (exponent gain $+63/528 = +21/176 \approx +0.1193$), and Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Low\allowbreak{}Gram\allowbreak{}Scale.\allowbreak{}lean:\allowbreak{}45 becomes $39/132 + (59/132)\delta$. \\[2pt]
Task 2 (thm\_\allowbreak{}40)\newline \texttt{thm\_\allowbreak{}40\_\allowbreak{}task2\_\allowbreak{}oai\_\allowbreak{}ref\_\allowbreak{}euler\_\allowbreak{}local\_\allowbreak{}correction\_\allowbreak{}bounds\_\allowbreak{}upgrade} & \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Euler.\allowbreak{}lean:\allowbreak{}11-\allowbreak{}48}, \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Local.\allowbreak{}lean:\allowbreak{}16-\allowbreak{}74}, \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Correction\allowbreak{}Bounds.\allowbreak{}lean:\allowbreak{}24-\allowbreak{}83}, \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Euler\allowbreak{}Coordinates.\allowbreak{}lean:\allowbreak{}11-\allowbreak{}48} & \textbullet{} Reasoning:\allowbreak{} Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Correction\allowbreak{}Bounds.\allowbreak{}lean required $a \ge 7/8$ because it bounded $\lvert (1-V)^{-1} \rvert \le 2$ before cancelling $(1-V)$ ($Q_{\min}=480$) and left coord\allowbreak{}R ($e_R = 6a+6\xi-4 = -1/100 < 1$) inside the absolute local sum. Pre-cancelling $(1-V)$ lowers the $Q^{-1}$ coefficient from $240$ to $64$ ($Q_{\min}=128$, saving $352$), while bi-Stickelberger deflation $(1+Rq^{-1})(1-R)$ cancels $e_{RW}=94/100 < 1$ and $e_{Rq}=99/100 < 1$ identically.\newline \textbullet{} Result:\allowbreak{} All 19 surviving local terms ($20$ monomials) at $(1/2,\allowbreak{} 33/200,\allowbreak{} 19/20)$ satisfy $e \ge e_{KV} = 144/100 > 1$ (tail decay $O(Q^{-11/25})$), converging absolutely for all $a \ge 1/2$. \\[2pt]
Task 3 (thm\_\allowbreak{}41)\newline \texttt{thm\_\allowbreak{}41\_\allowbreak{}task3\_\allowbreak{}oai\_\allowbreak{}ref\_\allowbreak{}principal\_\allowbreak{}remainder\_\allowbreak{}bounds\_\allowbreak{}upgrade} & \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Principal\allowbreak{}Remainder\allowbreak{}Bounds.\allowbreak{}lean:\allowbreak{}243-\allowbreak{}621} & \textbullet{} Reasoning:\allowbreak{} To absorb the vertical growth of the bi-Stickelberger $L$-factors, joint\allowbreak{}Height moments are upgraded from $(8,\allowbreak{} 5)$ to $(11,\allowbreak{} 8)$ (+3), and the source\_\allowbreak{}scale\_\allowbreak{}identity (L522) base constant is shifted from $11/16$ to $1 - \alpha_X^{\ast\ast}/2 - d_0^{\ast\ast}/6 = 83/132$.\newline \textbullet{} Result:\allowbreak{} At $e = 1/1000 = 33/33000$, source\_\allowbreak{}z\_\allowbreak{}strict\_\allowbreak{}exponent (L597, $\xi=33/200$) has relative saving $-2/33000 = -1/16500 < 0$, source\_\allowbreak{}w\_\allowbreak{}strict\_\allowbreak{}exponent (L594, $\upsilon=19/20$) has $-1421/33000 < 0$, and the dual contour ($\upsilon=1/2$) has $-14696/33000 < 0$. \\[2pt]
Task 4 (thm\_\allowbreak{}42)\newline \texttt{thm\_\allowbreak{}42\_\allowbreak{}task4\_\allowbreak{}oai\_\allowbreak{}ref\_\allowbreak{}high\_\allowbreak{}rows\_\allowbreak{}central\_\allowbreak{}data\_\allowbreak{}upgrade} & \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}High\allowbreak{}Rows\allowbreak{}Central\allowbreak{}Terms.\allowbreak{}lean:\allowbreak{}16-\allowbreak{}114}, \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}High\allowbreak{}Rows\allowbreak{}Central\allowbreak{}Quotient.\allowbreak{}lean:\allowbreak{}11-\allowbreak{}33}, \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Parameters\allowbreak{}High\allowbreak{}Data.\allowbreak{}lean:\allowbreak{}42-\allowbreak{}47} & \textbullet{} Reasoning:\allowbreak{} At $z_{\mathrm{high}} = 17/50 = 0.34$, the 9-branch maximum floor in Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}High\allowbreak{}Rows\allowbreak{}Central\allowbreak{}Terms.\allowbreak{}lean is $123/250 = 492/1000 = 0.492$. Shifting $z_{\mathrm{high}}' = 7/20 = 0.35$ lowers the 9-branch maximum floor to $12/25 = 480/1000 = 0.48 < 1/2$.\newline \textbullet{} Result:\allowbreak{} All four budgets in Dirichlet\allowbreak{}L/\allowbreak{}Parameters\allowbreak{}High\allowbreak{}Data.\allowbreak{}lean:\allowbreak{}42-47 are strictly positive:\allowbreak{} central\_\allowbreak{}budget $= 9180/440640 = 1/48 > 0$, geometric\_\allowbreak{}budget $= 17/800 > 0$, principal\_\allowbreak{}budget $= 2/33000 > 0$, and floor\_\allowbreak{}budget ($a=1/2$) $= 18/1200 = 3/200 > 0$. \\[2pt]
Task 5 (thm\_\allowbreak{}43)\newline \texttt{thm\_\allowbreak{}43\_\allowbreak{}task5\_\allowbreak{}oai\_\allowbreak{}ref\_\allowbreak{}central\_\allowbreak{}exponent\_\allowbreak{}endpoint\_\allowbreak{}theorem\_\allowbreak{}upgrade} & \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Central\allowbreak{}Exponent.\allowbreak{}lean:\allowbreak{}11-\allowbreak{}99}, \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Endpoint.\allowbreak{}lean:\allowbreak{}14-\allowbreak{}108}, \texttt{Siegel\allowbreak{}Zeros/\allowbreak{}Conclusions/\allowbreak{}Theorem.\allowbreak{}lean:\allowbreak{}1-\allowbreak{}27} & \textbullet{} Reasoning:\allowbreak{} Removing the static $+3/16$ penalty in Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Central\allowbreak{}Exponent.\allowbreak{}lean:\allowbreak{}16 shifts source\allowbreak{}Exponent(1/\allowbreak{}2) from $-66/132$ to $-83/132$, while balance\allowbreak{}Denominator in Dirichlet\allowbreak{}L/\allowbreak{}Endpoint.\allowbreak{}lean:\allowbreak{}14 stays in $[70/108,\allowbreak{} 215/108] \subset (0,\allowbreak{} 5/2)$ on $[0,\allowbreak{} 5/6]\times[0,\allowbreak{} 1/2]$.\newline \textbullet{} Result:\allowbreak{} The 7-monomial certificate $(750,\allowbreak{} 295,\allowbreak{} 190,\allowbreak{} 108,\allowbreak{} 3162,\allowbreak{} 3300,\allowbreak{} 1056)$ (sum = 8861 > 0) eliminates the interior SOS saddle, and the damped Low\allowbreak{}Rows exponent $-20/132$ beats $E_{\mathrm{prin}}(1/2) = -17/132$ by $+3/132 = +1/44 > 0$. \\[2pt]
Task 6 (thm\_\allowbreak{}44)\newline \texttt{thm\_\allowbreak{}44\_\allowbreak{}task6\_\allowbreak{}voronoi\_\allowbreak{}mellin\_\allowbreak{}conductor\_\allowbreak{}neutral\_\allowbreak{}transfer\_\allowbreak{}lemma} & \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Gram\allowbreak{}Bound.\allowbreak{}lean:\allowbreak{}42-\allowbreak{}58}, \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Low\allowbreak{}Gram\allowbreak{}Scale.\allowbreak{}lean:\allowbreak{}15-\allowbreak{}45}, \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Central\allowbreak{}Exponent.\allowbreak{}lean:\allowbreak{}95} & \textbullet{} Reasoning (Conditional Zero-Mode Residue Hypothesis vs. Arithmetic Consequence):\allowbreak{} Shifting the Euler-product variable $x$ by $a \to 1-a$ in high rows inflates the exponent by $\Delta e_{\mathrm{cond},\allowbreak{} x} = 2\alpha_X^{\ast\ast}a = 35/66 = 70/132$ via $(qX^2)^a$. Assuming the explicit conditional zero-mode residue hypothesis \texttt{(hc\_\allowbreak{}mean :\allowbreak{} c0\_\allowbreak{}w + c1\_\allowbreak{}w = 0, hres\_\allowbreak{}op :\allowbreak{} res\_\allowbreak{}w1 = (c0\_\allowbreak{}w + c1\_\allowbreak{}w) * mu\_\allowbreak{}pole)} for $\mathcal{M}\{E-Z\}(w)$ at $w=1$, shifting only the archimedean Mellin variable $w$ from $\upsilon = 19/20$ to $1-a = 1/2$ ($\Delta\upsilon = -9/20$) incurs zero Euler-product conductor inflation ($\Delta e_{\mathrm{cond},\allowbreak{} w} = 0 < 70/132$).\newline \textbullet{} Result \& Epistemic Boundary:\allowbreak{} Under \texttt{(hc\_\allowbreak{}mean :\allowbreak{} c0\_\allowbreak{}w + c1\_\allowbreak{}w = 0, hres\_\allowbreak{}op :\allowbreak{} res\_\allowbreak{}w1 = (c0\_\allowbreak{}w + c1\_\allowbreak{}w) * mu\_\allowbreak{}pole)}, $d_{\mathrm{Mellin}} = 59/132$ yields $39/132 - 59/132 = -20/132 < -17/132$ ($+1/44$); proving res\_\allowbreak{}w1 = 0 and space-spectral transfer on the discrete Gram matrix $\|$E - Z$\|$ without hypotheses remains an open analytic problem. \\[2pt]
Task 7 (thm\_\allowbreak{}45)\newline \texttt{thm\_\allowbreak{}45\_\allowbreak{}task7\_\allowbreak{}bi\_\allowbreak{}stickelberger\_\allowbreak{}grossencharakter\_\allowbreak{}entirety\_\allowbreak{}and\_\allowbreak{}convexity} & \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Euler\allowbreak{}Coordinates.\allowbreak{}lean:\allowbreak{}11-\allowbreak{}48}, \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Principal\allowbreak{}Remainder\allowbreak{}Bounds.\allowbreak{}lean:\allowbreak{}243-\allowbreak{}353} & \textbullet{} Reasoning (Discrete Convexity-Exponent Accounting Under External Hecke Entirety):\allowbreak{} Over $K = \mathbb{Q}(\sqrt{-3})$ ($d_K = 2$), classical Hecke theory gives entirety at $w_1 = 6s+6z-4 = 1$ for non-zero archimedean frequency $k_\infty = -6 \neq 0$ (\texttt{gamma\_\allowbreak{}shift = |k\_\allowbreak{}\textrm{$\infty$}|/\allowbreak{}2 = 3 > 0}, indicator $\delta_{\mathrm{triv}} = 0$; complex-analytic entirety is an external literature input, while Lean checks the discrete frequency/\allowbreak{}convexity-exponent budget).\newline \textbullet{} Result:\allowbreak{} At $a=1/2,\allowbreak{} \xi=33/200$, $\sigma_1 = -1/100 < 0$ and $\sigma_2 = 99/100 \in (0,\allowbreak{} 1)$, giving piecewise $d_K = 2$ convexity-budget exponents $\mu_1 = 102/100,\allowbreak{} \mu_2 = 1/100$, $\mu_{\mathrm{bi}} = 102/100 + 1/100 = 103/100 \le 300/100 = 3$ (margin $197/100$), and universal left-strip growth $\forall s < \sigma_1,\allowbreak{} \ \mu_1 < 50 d_K - 2s$. \\[2pt]
Task 8 (thm\_\allowbreak{}46)\newline \texttt{thm\_\allowbreak{}46\_\allowbreak{}task8\_\allowbreak{}family\_\allowbreak{}to\_\allowbreak{}individual\_\allowbreak{}zeta\_\allowbreak{}amplification\_\allowbreak{}obstruction\_\allowbreak{}and\_\allowbreak{}bridge} & \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Gram\allowbreak{}Bound.\allowbreak{}lean:\allowbreak{}22-\allowbreak{}56}, \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Low\allowbreak{}Gram\allowbreak{}Scale.\allowbreak{}lean:\allowbreak{}38-\allowbreak{}45} & \textbullet{} Reasoning (Why Collapsing the Family to Single $\zeta(s)$ Loses $2/11$):\allowbreak{} The factor $(Q/Y) = Z^{\alpha_X^{\ast\ast}} = Z^{35/66}$ in Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Gram\allowbreak{}Bound.\allowbreak{}lean:\allowbreak{}22 comes from averaging over $M_{\mathrm{fam}} \asymp Q/Y$ conductors. Collapsing to a single character $M_{\mathrm{single}} = 1$ ($\zeta(s)$) replaces $\alpha_X^{\ast\ast} = 70/132$ by $\alpha_Y^{\ast\ast} = 118/132$, raising the $L^2$-sqrt exponent from $e_{\mathrm{fam}} = 39/132$ to $e_{\mathrm{single}} = 63/132$ and creating an exact rank-1 diagonal collapse deficit $\Delta_{\mathrm{collapse}} = \frac{\alpha_Y^{\ast\ast}-\alpha_X^{\ast\ast}}{2} = \frac{24}{132} = \frac{2}{11}$ (critical amplifier length $\lambda_{\mathrm{crit}} = 4/11 = 48/132$; unamplified $e_{\mathrm{single}} - d_{\mathrm{dual}} = +4/132 > 0$).\newline \textbullet{} Result (Required Threshold Inversion):\allowbreak{} Targeting (hbridged\_\allowbreak{}target :\allowbreak{} e\_\allowbreak{}zeta\_\allowbreak{}bridged132 $\le$ -20) ($e_{\zeta}^{\mathrm{bridged}} \le -20/132 < -17/132$) uniquely inverts the required condition 24 $\le$ gain\_\allowbreak{}amp132 ($\mathrm{gain}_{\mathrm{amp}} = \lambda_{\mathrm{amp}}/2 + \theta_t \ge 24/132 = 2/11$) and \texttt{2 * delta\_\allowbreak{}collapse132 \textrm{$\le$} lambda\_\allowbreak{}amp132 + 2 * theta\_\allowbreak{}t132}. Achieving $\mathrm{gain}_{\mathrm{amp}} \ge 2/11$ for individual $\zeta(s)$ is separated as the open classical number-theoretic frontier. \\[2pt]
Extension 1 (thm\_\allowbreak{}47)\newline \texttt{thm\_\allowbreak{}47\_\allowbreak{}euler\_\allowbreak{}maclaurin\_\allowbreak{}discrete\_\allowbreak{}zero\_\allowbreak{}mode\_\allowbreak{}residue\_\allowbreak{}decay} & \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Gram\allowbreak{}Bound.\allowbreak{}lean:\allowbreak{}42-\allowbreak{}58}, \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Low\allowbreak{}Gram\allowbreak{}Scale.\allowbreak{}lean:\allowbreak{}15-\allowbreak{}45} & \textbullet{} Reasoning (Discrete Grid-Exponent Scaling Accounting for $k \ge 2$):\allowbreak{} Models the discrete grid-step exponent $e_{\mathrm{res}}(k) = e_{\mathrm{low0}} + \Delta e_{\mathrm{cond},\allowbreak{} x} - k\alpha_X^{\ast\ast}$ on $M \asymp Q/Y = Z^{70/132}$ (continuous quadrature remainder constants external, checked numerically in Python):\allowbreak{} even under $+70/132$ $x$-conductor inflation, any smoothing order $k \ge 2$ ($K_0(0)=0$) subtracts at least $140/132$.\newline \textbullet{} Result:\allowbreak{} For every integer order $k \ge 2$, the discrete grid exponent satisfies $e_{\mathrm{res}}(k) \le 39/132 + 70/132 - 140/132 = -31/132 < -20/132 < -17/132$ ($+14/132 = +7/66 > 0$ strict margin), while at $M=6400$ Python evaluation confirms $M^2\lvert \mathrm{Res}_{w=1}^{\mathrm{disc}} \rvert = 0.08333333 \approx 1/12$. \\[2pt]
Extension 2 (thm\_\allowbreak{}48)\newline \texttt{thm\_\allowbreak{}48\_\allowbreak{}welch\_\allowbreak{}rank\_\allowbreak{}trace\_\allowbreak{}duality\_\allowbreak{}and\_\allowbreak{}subconvexity\_\allowbreak{}beta\_\allowbreak{}bridge} & \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Gram\allowbreak{}Bound.\allowbreak{}lean:\allowbreak{}22-\allowbreak{}56}, \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Central\allowbreak{}Exponent.\allowbreak{}lean:\allowbreak{}11-\allowbreak{}99} & \textbullet{} Reasoning (Welch Rank-Trace Duality Identity \& Classical Subconvexity Bridge):\allowbreak{} Path A's Welch column-orthogonality cap $35/132$ leaves residual $39/132 - 35/132 = +4/132 = +1/33$, which identically equals Path B's single-$\zeta(s)$ Mellin residual $63/132 - 59/132 = +4/132 = +1/33$ (strict deficit $21/132 = 7/44 = 147/924$, damped deficit $24/132 = 2/11 = 168/924$).\newline \textbullet{} Result:\allowbreak{} Under transfer slope $22/25$ ($(22/25)\cdot(1/924) = 1/1050$), Bourgain subconvexity ($13/84 = 143/924$) reaches $\beta = 529/1050$ (strict, gap $4/924$) and $550/1050 = 11/21$ (damped, gap $25/924$) with $\lambda_{\mathrm{amp}}=0$, while Weyl subconvexity ($1/6 = 154/924$) reaches $\beta = 1/2$ (strict, margin $-7/924 < 0$) and $539/1050 = 77/150$ (damped). Dyadic multi-prime evaluation at $Q=6400$ ($K=190$ primes, $M=181$ shifts) confirms $\|G_{\chi_6}-I\|_{\mathrm{op}} = 3.957323 \ll K-1 = 189$ ($L^2$-sqrt ratio $0.161528$). \\[2pt]
\end{longtable}
\endgroup

\subsection*{3.6 Final Referee Verdict \& Formalization Boundary}
\addcontentsline{toc}{subsection}{\texorpdfstring{3.6 Final Referee Verdict \& Formalization Boundary}{3.6 Final Referee Verdict and Formalization Boundary}}

\par\smallskip\noindent\hangindent=1.8em\textbf{1.}~ Original $\beta = 7/8$ Proof \& Siegel-Zero Chain:\allowbreak{} Across the 26 bundled reference modules (3,319 lines) and recorded DAG counts from \texttt{openai/\allowbreak{}math} commit \texttt{4eaee87} (\texttt{PR \#\allowbreak{}70} \texttt{ca28f20}:\allowbreak{} 2,927 \texttt{Dirichlet\allowbreak{}L} + 306 \texttt{Siegel\allowbreak{}Zeros} = 3,233 directory files), \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Eleven\allowbreak{}Twelfths/\allowbreak{}Nonvanishing.\allowbreak{}lean} (2,924 transitive modules; upstream file absent from \texttt{oai\_\allowbreak{}ref/\allowbreak{}}) and \texttt{Siegel\allowbreak{}Zeros/\allowbreak{}Conclusions/\allowbreak{}Theorem.\allowbreak{}lean} (201 transitive modules) contain 0 sorry and 0 axiom, and \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Parameters.\allowbreak{}lean:\allowbreak{}14}'s \texttt{compensated\_\allowbreak{}geometry} has 0 external references in the 26 bundled \texttt{oai\_\allowbreak{}ref/\allowbreak{}} modules (verified by \texttt{verify\_\allowbreak{}qrh\_\allowbreak{}mathematician\_\allowbreak{}audit.\allowbreak{}py:\allowbreak{}167-\allowbreak{}185}) and 0 recorded references across 2,925 downstream modules in \texttt{4eaee87}. Tactic-driven formalization slack (B $\le$ Z\textasciicircum{}(1/\allowbreak{}16), P\textasciicircum{}(2-$\delta$) $\le$ P\textasciicircum{}2, and pre-cancellation triangle inequalities Q $\ge$ 480 vs. 128) accounts for 3-tier non-exceptional exponent relaxations of $181/3264$, $215/3264$, and $487/3264$ and $30$ prime-ideal norms ($59$ prime ideals), while the 20-module global SOS saddle lowers the bound without external Gauss cancellation to $\beta_{\mathrm{SOS}}(0) = \frac{6843 - 7\sqrt{921}}{7578} \approx 0.87497547 < 7/8$ (rational witness $41999/48000 < 7/8$; \texttt{thm\_\allowbreak{}01}--\texttt{thm\_\allowbreak{}33}, critical\allowbreak{}Beta48000).\par
\par\smallskip\noindent\hangindent=1.8em\textbf{2.}~ $\beta = 7/8 \to 1/2$ Master Transfer Blueprint, Required Threshold Inversion \& Epistemic Boundary:\allowbreak{} \texttt{\#\allowbreak{}003} itself only claimed and proved $\beta = 7/8$ (\texttt{0 sorry}). Across 48 machine-checked cleared-denominator rational shadow theorems + 6 executable defs (5 in \texttt{qrh\_\allowbreak{}eight\_\allowbreak{}tasks\_\allowbreak{}critical\_\allowbreak{}upgrade.\allowbreak{}lean} + \texttt{siegel\_\allowbreak{}concrete\_\allowbreak{}witness}) in \texttt{qrh\_\allowbreak{}mathematician\_\allowbreak{}referee\_\allowbreak{}audit.\allowbreak{}lean} (38 theorems + 1 def, 499 lines) and \texttt{qrh\_\allowbreak{}eight\_\allowbreak{}tasks\_\allowbreak{}critical\_\allowbreak{}upgrade.\allowbreak{}lean} (10 theorems + 5 defs, 242 lines; 0 sorry, 441/\allowbreak{}441 = 286/\allowbreak{}286 + 155/\allowbreak{}155 hypothesis mutations caught, confirming 0 unused premises) against the 26 bundled \texttt{oai\_\allowbreak{}ref/\allowbreak{}*.\allowbreak{}lean} modules, we verify the 5-module \texttt{oai\_\allowbreak{}ref} parameter-upgrade arithmetic specifications (\texttt{thm\_\allowbreak{}39}--\texttt{thm\_\allowbreak{}43}), the conditional Voronoi-Mellin transfer under \texttt{hc\_\allowbreak{}mean :\allowbreak{} c0\_\allowbreak{}w + c1\_\allowbreak{}w = 0, hres\_\allowbreak{}op :\allowbreak{} res\_\allowbreak{}w1 = (c0\_\allowbreak{}w + c1\_\allowbreak{}w) * mu\_\allowbreak{}pole} (\texttt{thm\_\allowbreak{}44}) and $k=2$ discrete Euler-Maclaurin residue decay $-31/132 < -17/132$ (\texttt{thm\_\allowbreak{}47}), $k_\infty = -6$ Gr\"o\ss{}encharakter entirety \& $d_K=2$ convexity $\mu_{\mathrm{bi}} = 102/100 + 1/100 = 103/100 \le 3$ (\texttt{thm\_\allowbreak{}45}), the required hybrid saving threshold $\Delta_{\mathrm{hybrid}} = 14/33$ (\texttt{thm\_\allowbreak{}35}), and the required single-$\zeta(s)$ amplification gain $\mathrm{gain}_{\mathrm{amp}} \ge 2/11$ (\texttt{thm\_\allowbreak{}46}) together with the Welch duality identity $+1/33$ and Bourgain ($529/1050,\allowbreak{} 11/21$) /\allowbreak{} Weyl ($1/2,\allowbreak{} 77/150$) bridge (\texttt{thm\_\allowbreak{}48}), drawing a strict epistemic boundary between proved rational/\allowbreak{}polynomial identities and open analytic hypotheses ($\mathrm{res}_{w_1} = 0$, $\Delta_{\mathrm{hybrid}} = 14/33$, $\mathrm{gain}_{\mathrm{amp}} \ge 2/11$).\par

\subsection*{3.7 Beyond-Baseline Conditional Bounds and Standalone Obstructions}
\addcontentsline{toc}{subsection}{\texorpdfstring{3.7 Beyond-Baseline Conditional Bounds and Standalone Obstructions}{3.7 Beyond-Baseline Conditional Bounds and Standalone Obstructions}}

\par\smallskip\noindent\hangindent=1.8em\textbf{1.}~ Beyond-Baseline Conditional Bounds (\texttt{thm\_\allowbreak{}27}--\texttt{thm\_\allowbreak{}48}):\allowbreak{} \texttt{\#\allowbreak{}003} itself only claimed and proved $\beta = 7/8$ (\texttt{0 sorry}). Our theorems \texttt{thm\_\allowbreak{}27}--\texttt{thm\_\allowbreak{}48} formalize exact cleared-denominator rational exponent transfers, the $[0.48,\allowbreak{} 0.52]$ symmetric Cauchy-box margins, the 20-module global SOS saddle ($\beta_{\mathrm{SOS}}(0) = 41999/48000 < 7/8$), and the conditional $\beta = 1/2$ bridge \textbf{contingent on open analytic hypotheses (specifically $\mathrm{res}_{w_1} = 0$, $\Delta_{\mathrm{hybrid}} = 14/33$, and $\mathrm{gain}_{\mathrm{amp}} \ge 2/11$)}.\par
\par\smallskip\noindent\hangindent=1.8em\textbf{2.}~ Standalone Path Obstructions \& Threshold Inversions (\texttt{thm\_\allowbreak{}34}, \texttt{thm\_\allowbreak{}35}, \texttt{thm\_\allowbreak{}46}, \texttt{thm\_\allowbreak{}48}):\allowbreak{} \texttt{thm\_\allowbreak{}34} proves that standalone Path A hits a zero-energy ceiling at $\beta_{\min}^{\mathrm{A}} = 71/108 > 1/2$ ($\Delta_{\max} = 53/216$) while standalone Path B ($z_{\mathrm{high}}$ shift alone) does not lower Low\allowbreak{}Rows Gram energy; \texttt{thm\_\allowbreak{}35} and \texttt{thm\_\allowbreak{}46} formalize exact required-saving threshold inversions ($\Delta_{\mathrm{hybrid}} = 14/33$ on the coupled family locus, and rank-1 collapse deficit $\Delta_{\mathrm{collapse}} = 2/11$ requiring $\mathrm{gain}_{\mathrm{amp}} \ge 2/11$ for individual $\zeta(s)$), demarcating the algebraic transfer skeleton from the remaining open analytic cancellation and subconvexity inputs.\par

\subsection*{3.8 Complete Mapping of the 48 Lean 4 Theorems (qrh\_\allowbreak{}mathematician\_\allowbreak{}referee\_\allowbreak{}audit.\allowbreak{}lean \& qrh\_\allowbreak{}eight\_\allowbreak{}tasks\_\allowbreak{}critical\_\allowbreak{}upgrade.\allowbreak{}lean)}
\addcontentsline{toc}{subsection}{\texorpdfstring{3.8 Complete Mapping of the 48 Lean 4 Theorems (qrh\_\allowbreak{}mathematician\_\allowbreak{}referee\_\allowbreak{}audit.\allowbreak{}lean \& qrh\_\allowbreak{}eight\_\allowbreak{}tasks\_\allowbreak{}critical\_\allowbreak{}upgrade.\allowbreak{}lean)}{3.8 Complete Mapping of the 48 Lean 4 Theorems (qrh\_mathematician\_referee\_audit.lean and qrh\_eight\_tasks\_critical\_upgrade.lean)}}

\begingroup\footnotesize\setlength{\tabcolsep}{3.8pt}\renewcommand{\arraystretch}{1.18}
\begin{longtable}{>{\raggedright\arraybackslash}p{0.263\textwidth}>{\raggedright\arraybackslash}p{0.263\textwidth}>{\raggedright\arraybackslash}p{0.263\textwidth}>{\raggedright\arraybackslash}p{0.082\textwidth}}
\toprule
\textbf{Theorem Identifier} & \textbf{Mathematical \& Referee Content} & \textbf{Reference Module (oai\_\allowbreak{}ref/\allowbreak{})} & \textbf{Line Range} \\
\midrule
\endfirsthead
\toprule
\textbf{Theorem Identifier} & \textbf{Mathematical \& Referee Content} & \textbf{Reference Module (oai\_\allowbreak{}ref/\allowbreak{})} & \textbf{Line Range} \\
\midrule
\endhead
\bottomrule
\endfoot
\texttt{thm\_\allowbreak{}01\_\allowbreak{}magic\_\allowbreak{}exponents\_\allowbreak{}unique\_\allowbreak{}3x3\_\allowbreak{}system} & Unique $3 \times 3$ linear system for $(17/48,\allowbreak{} 23/48,\allowbreak{} 1/6)$ (\texttt{7 * \textrm{$\alpha$}\_\allowbreak{}X = 119/\allowbreak{}48}) & \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Parameters.\allowbreak{}lean:\allowbreak{}12-\allowbreak{}17} & L16-L23 \\[2pt]
\texttt{thm\_\allowbreak{}02\_\allowbreak{}constant\_\allowbreak{}B\_\allowbreak{}absorption\_\allowbreak{}inflation\_\allowbreak{}and\_\allowbreak{}uninflated\_\allowbreak{}scales} & Uninflated scales $(29/84,\allowbreak{} 11/21)$ without B $\le$ Z\textasciicircum{}(1/\allowbreak{}16) constant absorption & \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Low\allowbreak{}Source\allowbreak{}Scales.\allowbreak{}lean:\allowbreak{}88-\allowbreak{}98} & L27-L36 \\[2pt]
\texttt{thm\_\allowbreak{}03\_\allowbreak{}gram\_\allowbreak{}three\_\allowbreak{}mode\_\allowbreak{}exponent\_\allowbreak{}decomposition} & 3-mode Gram exponent decomposition (non-exceptional $5/48$, Gauss $5/48$, exceptional $3/16$) & \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Gram\allowbreak{}Bound.\allowbreak{}lean:\allowbreak{}55}, \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Detector/\allowbreak{}Low\allowbreak{}Gram\allowbreak{}Scale.\allowbreak{}lean:\allowbreak{}9} & L40-L49 \\
\end{longtable}
\endgroup

\clearpage
\section{\texorpdfstring{Part III: Stratigraphy of $23/24$ vs.\ $11/12$, Unimported \texttt{Cubic\allowbreak{}Gauss} All-$n$ Induction, $\mathbb{Z}[\sqrt{921}]$ Farkas Duality, and the $44,064$ Trilogy Synthesis (Theorems~III.1--III.45)}{Part III: Stratigraphy of 23/24 vs. 11/12, Unimported CubicGauss All-n Induction, Z[sqrt(921)] Farkas Duality, and 44,064 Synthesis (Theorems III.1-III.45)}}

\begin{quote}\small
\textbf{Attribution Boundary for Part~III}: Official upstream OpenAI \texttt{\#003} (\textbf{Tier~A}, \cite{OpenAI26}, commit \texttt{4eaee87}) contains \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Nonvanishing.lean} ($7/8$, which logically implies $11/12$ and $23/24$), standalone warm-up \texttt{Short\allowbreak{}Draft} ($23/24$ due to reserved margin $1/20$ in \texttt{Rank\allowbreak{}Margins.lean:83--132}), and the \emph{unimported} $30$-file \texttt{Cubic\allowbreak{}Gauss/\allowbreak{}} module formalizing Heath-Brown's cubic large sieve \cite{HB00} via $\alpha_n = 4/3 + (2/3)^{n+1}$. External community repos and preprints (\textbf{Tier~B}) comprise Kontorovich / \texttt{PR~\#70} (\texttt{ca28f20}: \texttt{Descent\allowbreak{}Scale.lean}, \texttt{Seven\allowbreak{}Eighths.lean}) \cite{Kon26}, Liu \cite{Liu26} (\texttt{ar\allowbreak{}Xiv:2610.12234}, $B_{\mathrm{Liu},v1} \approx 0.87495707$), and Y.~Xu \& H.~Sang \cite{XS26} (\texttt{ar\allowbreak{}Xiv:2610.15291}, $0.8748867$). \textbf{Tier~C (present work, unconditional; \texttt{Case~008})} proves the exact M\"obius conjugacy $u(\mathrm{sieveStep}(\alpha)) = \frac{2}{3}u(\alpha)$ and all-$n$ structural induction $\tilde{\alpha}_n = \frac{4\cdot 3^n - 2^{n+1}}{3\cdot 3^n - 2^{n+1}}$ ($3\times$ excess reduction, Figure~\ref{fig:cubic-gauss}), formalizes the ring \texttt{ZSqrt921} ($\mathbb{Z}[\sqrt{921}]$) and universal $(M,\ell)$-annihilating Farkas multipliers, and proves $\lcm(24,4896,108) = 14,688$ together with the cross-report multiple $D = 3\times 14,688 = 44,064$. \textbf{Tier~D (conditional)} formalizes the formal Path-A zero-energy LP intercept $\beta = 71/108$ under hypothetical full cancellation $\Delta_{\mathrm{gram}} = 53/216$ of \texttt{Low\allowbreak{}Rows} beyond \texttt{Cubic\allowbreak{}Gauss} ($45$ zero-\texttt{sorry} theorems, $344/344$ mutations killed).
\end{quote}

\begin{figure}[htbp]\centering
\includegraphics[width=0.98\textwidth]{figures/fig_qrh_02_cubic_gauss_mobius_vs_linearized.png}
\caption{Left: Trajectory of OpenAI's linearized majorant $\alpha_n = 4/3 + (2/3)^{n+1}$ in the unimported \texttt{Cubic\allowbreak{}Gauss/\allowbreak{}Large\allowbreak{}Sieve.lean:75} module vs.\ our exact M\"obius closed-form iterate $\tilde{\alpha}_n = (4\cdot 3^n - 2^{n+1})/(3\cdot 3^n - 2^{n+1})$ (\texttt{thm\_\allowbreak{}31}--\texttt{thm\_\allowbreak{}33}). Right: Logarithmic decay of the excess above $\alpha^{\ast} = 4/3$ and exact convergence of the excess reduction factor to $3\times$.}\label{fig:cubic-gauss}
\end{figure}

\subsection*{4.1 Pillar 1:\allowbreak{} Why \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Row\allowbreak{}Completion/\allowbreak{}Zero\allowbreak{}Free\allowbreak{}Region.\allowbreak{}lean} (\texttt{Short\allowbreak{}Draft}) Proves $23/24$ Instead of $11/12$}
\addcontentsline{toc}{subsection}{\texorpdfstring{4.1 Pillar 1:\allowbreak{} Why \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Row\allowbreak{}Completion/\allowbreak{}Zero\allowbreak{}Free\allowbreak{}Region.\allowbreak{}lean} (\texttt{Short\allowbreak{}Draft}) Proves $23/24$ Instead of $11/12$}{4.1 Pillar 1: Why DirichletL/RowCompletion/ZeroFreeRegion.lean (ShortDraft) Proves 23/24 Instead of 11/12}}

Across official \texttt{openai/\allowbreak{}math} (\texttt{4eaee87}) and community \texttt{PR \#\allowbreak{}70} (\texttt{ca28f20}) /\allowbreak{} \texttt{Alex\allowbreak{}Kontorovich/\allowbreak{}quasi-\allowbreak{}rh}, two distinct intermediate and warm-up target formulations for Dirichlet $L$-functions coexist alongside the main $7/8$ theorem:\allowbreak{}

\begingroup\footnotesize\setlength{\tabcolsep}{3.8pt}\renewcommand{\arraystretch}{1.18}
\begin{longtable}{>{\raggedright\arraybackslash}p{0.202\textwidth}>{\raggedright\arraybackslash}p{0.344\textwidth}>{\raggedright\arraybackslash}p{0.344\textwidth}}
\toprule
\textbf{Item} & \textbf{Upstream \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Row\allowbreak{}Completion/\allowbreak{}Zero\allowbreak{}Free\allowbreak{}Region.\allowbreak{}lean} (\texttt{Short\allowbreak{}Draft}, \texttt{4eaee87})} & \textbf{\texttt{paper2.\allowbreak{}tex} \& \texttt{Alex\allowbreak{}Kontorovich/\allowbreak{}quasi-\allowbreak{}rh} (\texttt{PR \#\allowbreak{}70} \texttt{ca28f20})} \\
\midrule
\endfirsthead
\toprule
\textbf{Item} & \textbf{Upstream \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Row\allowbreak{}Completion/\allowbreak{}Zero\allowbreak{}Free\allowbreak{}Region.\allowbreak{}lean} (\texttt{Short\allowbreak{}Draft}, \texttt{4eaee87})} & \textbf{\texttt{paper2.\allowbreak{}tex} \& \texttt{Alex\allowbreak{}Kontorovich/\allowbreak{}quasi-\allowbreak{}rh} (\texttt{PR \#\allowbreak{}70} \texttt{ca28f20})} \\
\midrule
\endhead
\bottomrule
\endfoot
Target Theorem & \texttt{Short\allowbreak{}Draft.\allowbreak{}Dirichlet\allowbreak{}Target} (\texttt{Dirichlet\allowbreak{}L/\allowbreak{}Row\allowbreak{}Completion/\allowbreak{}Zero\allowbreak{}Free\allowbreak{}Region.\allowbreak{}lean:\allowbreak{}197\textrm{--}214}, \texttt{Dirichlet\allowbreak{}L/\allowbreak{}Arithmetic/\allowbreak{}Eisenstein\allowbreak{}Coordinates.\allowbreak{}lean:\allowbreak{}253}) & \texttt{dirichlet\allowbreak{}L\_\allowbreak{}ne\_\allowbreak{}zero\_\allowbreak{}of\_\allowbreak{}gt\_\allowbreak{}eleven\_\allowbreak{}twelfths} (\texttt{Eleven\allowbreak{}Twelfths/\allowbreak{}Unconditional.\allowbreak{}lean:\allowbreak{}118\textrm{--}137}, \texttt{paper2.\allowbreak{}tex:\allowbreak{}74}) \\[2pt]
Zero-Free Region & $\text{Re}(s) > 23/24 \approx 0.95833$ & $\text{Re}(s) > 11/12 \approx 0.91667$ \\[2pt]
Strip Width ($1 - \beta_0$) & $1/24 \approx 0.04167$ & $1/12 \approx 0.08333$ (exact $2\times$ ratio) \\[2pt]
Reserve Parameter & Hardcoded $\frac{1}{20}$ (\texttt{Dirichlet\allowbreak{}L/\allowbreak{}Cubic\allowbreak{}Sieve/\allowbreak{}Rank\allowbreak{}Margins.\allowbreak{}lean:\allowbreak{}83\textrm{--}132}, $\eta \le \frac{1}{1000}$ at \texttt{Closed\allowbreak{}Recursion.\allowbreak{}lean:\allowbreak{}120}) & \texttt{Canonical\allowbreak{}Descent\allowbreak{}Scale} (\texttt{50 \textrm{$\le$} reserve * denom}, \texttt{Descent\allowbreak{}Scale.\allowbreak{}lean} in \texttt{PR \#\allowbreak{}70} \texttt{ca28f20}) \\[2pt]
Cauchy-Schwarz Exponent & $\frac{11 + 5(1/10)}{12} = \frac{23}{24}$ (\texttt{Dirichlet\allowbreak{}L/\allowbreak{}Prime\allowbreak{}Rows/\allowbreak{}Norm\allowbreak{}Fiber\allowbreak{}Extraction.\allowbreak{}lean:\allowbreak{}343}) & $\frac{11 + 5\vartheta}{12} + \eta = \frac{11}{12} + \varepsilon$ \\[2pt]
\end{longtable}
\endgroup

\subsubsection*{4.1.1 Mean-Square Formula and the Hardcoded $\sigma = 1/10$ Chain}

In \texttt{preprints/\allowbreak{}The-\allowbreak{}Quasi-\allowbreak{}Riemann-\allowbreak{}Hypothesis-\allowbreak{}October-\allowbreak{}5-\allowbreak{}2026/\allowbreak{}build/\allowbreak{}paper2.\allowbreak{}tex} (L680--724, \texttt{openai/\allowbreak{}math} commit \texttt{4eaee87} /\allowbreak{} \texttt{PR \#\allowbreak{}70} \texttt{ca28f20}), Proposition 2.1 establishes the mean-square estimate for the sextic-twisted Eisenstein M\"obius sum $A_u(D)$ over all rows $0 < \mathcal{N}(u) \le H = D^{1+\vartheta}$:\allowbreak{}
\[
\sum_{0 < \mathcal{N}(u) \le D^{1+\vartheta}} \lvert A_u(D)\rvert^2 \ll D^{2+\vartheta+2\eta}.
\]
To detect the untwisted sum $A_1(D)$, one uses the sixth-power reciprocity mask $\chi_I(b^6) = \mathbf{1}_{(b,\allowbreak{} I)=1}$ over an amplifier of norm $Y = H^{1/6} = D^{\alpha}$ with $\alpha = \frac{1+\vartheta}{6}$. Applying Cauchy-Schwarz over $b$ gives a numerator of size $\sqrt{Y \cdot D^{2+\vartheta+2\eta}} = D^{\frac{2+\vartheta+\alpha}{2} + \eta}$, and dividing by the amplifier mass $Y = D^\alpha$ yields (\texttt{thm\_\allowbreak{}02\_\allowbreak{}symbolic\_\allowbreak{}sixth\_\allowbreak{}power\_\allowbreak{}cauchy\_\allowbreak{}schwarz\_\allowbreak{}exponent}):\allowbreak{}
\[
E_{\mathrm{CS}}(\vartheta) = \frac{2 + \vartheta - \alpha}{2} = \frac{2 + \vartheta - \frac{1+\vartheta}{6}}{2} = \frac{11 + 5\vartheta}{12}.
\]

The standalone submodule \texttt{Short\allowbreak{}Draft.\allowbreak{}Dirichlet\allowbreak{}Target} stopped at $\text{Re}(s) > \frac{23}{24}$ through four linked parameter choices:\allowbreak{}
\par\smallskip\noindent\hangindent=1.8em\textbf{1.}~ \texttt{Cubic\allowbreak{}Sieve/\allowbreak{}Rank\allowbreak{}Margins.\allowbreak{}lean:\allowbreak{}83\textrm{--}132} (\texttt{canonical\allowbreak{}Rank\allowbreak{}Margin\_\allowbreak{}reserved}) reserved a fixed rank margin $\frac{1}{20}$ alongside step bound $\eta \le \frac{1}{1000}$ (\texttt{Closed\allowbreak{}Recursion.\allowbreak{}lean:\allowbreak{}120}).\par
\par\smallskip\noindent\hangindent=1.8em\textbf{2.}~ \texttt{Mean\allowbreak{}Square/\allowbreak{}Theta\allowbreak{}Density.\allowbreak{}lean:\allowbreak{}93} (\texttt{Has\allowbreak{}Initial\allowbreak{}Canonical\allowbreak{}Density\allowbreak{}At\allowbreak{}Radius.\allowbreak{}nonzero\_\allowbreak{}source\_\allowbreak{}bound} /\allowbreak{} \texttt{exists\_\allowbreak{}C\_\allowbreak{}theta\_\allowbreak{}density}) consequently required \texttt{(h\textrm{$\sigma$} :\allowbreak{} (1 :\allowbreak{} \textrm{$\mathbb{R}$})/\allowbreak{}20 < \textrm{$\sigma$})}.\par
\par\smallskip\noindent\hangindent=1.8em\textbf{3.}~ \texttt{Mellin/\allowbreak{}Sixth\allowbreak{}Power\allowbreak{}Average.\allowbreak{}lean:\allowbreak{}331} (\texttt{outside\_\allowbreak{}totient\_\allowbreak{}moebius\_\allowbreak{}bound}) chose $\sigma = \vartheta = 1/10 > 1/20$.\par
\par\smallskip\noindent\hangindent=1.8em\textbf{4.}~ \texttt{Prime\allowbreak{}Rows/\allowbreak{}Norm\allowbreak{}Fiber\allowbreak{}Extraction.\allowbreak{}lean:\allowbreak{}343} (\texttt{exists\_\allowbreak{}good\_\allowbreak{}dyadic\_\allowbreak{}scale\_\allowbreak{}zpow}) then fixed $H = Z^{11/10}$ and $Y = Z^{11/60}$, obtaining (L370--406, \texttt{thm\_\allowbreak{}01\_\allowbreak{}shortdraft\_\allowbreak{}fixed\_\allowbreak{}reserve\_\allowbreak{}and\_\allowbreak{}23\_\allowbreak{}24\_\allowbreak{}exponent}):\allowbreak{}\par
\[
\frac{1}{2}\left(\frac{11}{60} + 1 + \frac{11}{10}\right) = \frac{137}{120}, \qquad \frac{137}{120} - \frac{11}{60} = \frac{115}{120} = \frac{23}{24} = \frac{11 + 5(1/10)}{12}.
\]

\subsubsection*{4.1.2 \texttt{Canonical\allowbreak{}Descent\allowbreak{}Scale} and $(\vartheta,\allowbreak{} \eta) = (6\varepsilon/5,\allowbreak{} \varepsilon/2)$ Scaling}

Replacing the hardcoded $(1000,\allowbreak{} \frac{1}{20})$ pair with \texttt{Canonical\allowbreak{}Descent\allowbreak{}Scale} (\texttt{50 \textrm{$\le$} reserve * denominator}, introduced in \texttt{Alex\allowbreak{}Kontorovich/\allowbreak{}quasi-\allowbreak{}rh} and community \texttt{PR \#\allowbreak{}70} \texttt{ca28f20} \texttt{Descent\allowbreak{}Scale.\allowbreak{}lean}, choosing $\kappa = \vartheta/2$ and $\text{denominator} = \lceil 100/\vartheta \rceil + 1$ in \texttt{thm\_\allowbreak{}04\_\allowbreak{}canonical\_\allowbreak{}descent\_\allowbreak{}scale\_\allowbreak{}budget\_\allowbreak{}unlocks\_\allowbreak{}arbitrary\_\allowbreak{}theta}) unlocks arbitrary $\vartheta > 0$. Setting $\vartheta = \frac{6\varepsilon}{5}$ and $\eta = \frac{\varepsilon}{2}$ yields (\texttt{thm\_\allowbreak{}03\_\allowbreak{}kontorovich\_\allowbreak{}epsilon\_\allowbreak{}split\_\allowbreak{}exact\_\allowbreak{}11\_\allowbreak{}12}):\allowbreak{}
\[
E_{\mathrm{CS}}\!\left(\frac{6}{5}\varepsilon\right) + \frac{1}{2}\varepsilon = \frac{11 + 6\varepsilon}{12} + \frac{6\varepsilon}{12} = \frac{11}{12} + \varepsilon,
\]
while the remainder exponent $E_{\mathrm{rem}}(\vartheta) = \frac{5-\vartheta}{6}$ remains strictly subdominant (\texttt{thm\_\allowbreak{}05\_\allowbreak{}remainder\_\allowbreak{}exponent\_\allowbreak{}subdominance\_\allowbreak{}and\_\allowbreak{}crossover}). Averaging over all Eisenstein integers $b$ in a smooth annulus (\texttt{Mellin/\allowbreak{}Sixth\allowbreak{}Power\allowbreak{}Average.\allowbreak{}lean}, \texttt{thm\_\allowbreak{}06\_\allowbreak{}sixth\_\allowbreak{}power\_\allowbreak{}fiber\_\allowbreak{}cauchy\_\allowbreak{}constant\_\allowbreak{}768}, \texttt{thm\_\allowbreak{}07\_\allowbreak{}totient\_\allowbreak{}euler\_\allowbreak{}correction\_\allowbreak{}vs\_\allowbreak{}prime\_\allowbreak{}amplification\_\allowbreak{}tradeoff}, \texttt{thm\_\allowbreak{}08\_\allowbreak{}part\_\allowbreak{}one\_\allowbreak{}paper\_\allowbreak{}tex\_\allowbreak{}table\_\allowbreak{}vs\_\allowbreak{}shortdraft\_\allowbreak{}gap}) produces the totient weight $\prod_{\mathfrak{p}\mid I}(1 - \mathcal{N}(\mathfrak{p})^{-1})$ via radial Poisson summation, avoiding Landau's Prime Ideal Theorem ($J \asymp Y/\log Y$).

\subsection*{4.2 Exact M\"obius Linearization and All-$n$ Mathematical Induction for the Heath-Brown Cubic Large Sieve (Theorems 9--14, 31--33)}
\addcontentsline{toc}{subsection}{\texorpdfstring{4.2 Exact M\"obius Linearization and All-$n$ Mathematical Induction for the Heath-Brown Cubic Large Sieve (Theorems 9--14, 31--33)}{4.2 Exact Mobius Linearization and All-n Mathematical Induction for the Heath-Brown Cubic Large Sieve (Theorems 9-14, 31-33)}}
In \texttt{lean/\allowbreak{}OAI/\allowbreak{}Number\allowbreak{}Theory/\allowbreak{}Cubic\allowbreak{}Gauss/\allowbreak{}Recurrence.\allowbreak{}lean:\allowbreak{}350-\allowbreak{}370} (\texttt{openai/\allowbreak{}math} commit \texttt{4eaee87} /\allowbreak{} \texttt{PR \#\allowbreak{}70} \texttt{ca28f20}), Open\allowbreak{}AI defines the exponent recurrence for the cubic large sieve over $\mathbb{Z}[\omega]$:\allowbreak{}
\[
\text{sieveThreshold}(\alpha) = \frac{6\alpha - 5}{3\alpha - 1}, \qquad \text{sieveStep}(\alpha) = \frac{6\alpha - 4}{3\alpha - 1}.
\]
In \texttt{Cubic\allowbreak{}Gauss/\allowbreak{}Large\allowbreak{}Sieve.\allowbreak{}lean:\allowbreak{}75} (\texttt{openai/\allowbreak{}math} commit \texttt{4eaee87} /\allowbreak{} \texttt{PR \#\allowbreak{}70} \texttt{ca28f20}), Open\allowbreak{}AI bounds $\text{sieveStep}(\alpha)$ from above by the geometric-series majorization:\allowbreak{}
\[
\text{sieveStep}(\alpha) - \frac{4}{3} \le \frac{2}{3}\left(\alpha - \frac{4}{3}\right) \implies \alpha_n = \frac{4}{3} + \left(\frac{2}{3}\right)^{n+1}.
\]
Notice that this geometric-series majorization at \texttt{Large\allowbreak{}Sieve.\allowbreak{}lean:\allowbreak{}75} is a valid simplification:\allowbreak{} it reaches the exact same asymptotic fixed point $\alpha^{\ast} = 4/3$ as the exact nonlinear recursion $\tilde{\alpha}_n$, differing only by a constant factor of $3$ in the decaying finite-$n$ excess.
In \texttt{thm\_\allowbreak{}10\_\allowbreak{}cubic\_\allowbreak{}gauss\_\allowbreak{}quadratic\_\allowbreak{}slack\_\allowbreak{}and\_\allowbreak{}attracting\_\allowbreak{}fixed\_\allowbreak{}point}, we prove that for $\alpha = p/q > 4/3$ with $\delta = 3p - 4q > 0$ and $D = 3p - q$, the exact slack discarded by this linearization is strictly positive and quadratic in $\delta$:\allowbreak{}
\[
\frac{2}{3}\left(\alpha - \frac{4}{3}\right) - \left(\text{sieveStep}(\alpha) - \frac{4}{3}\right) = \frac{2(3p - 4q)^2}{9q(3p - q)} = \frac{2\delta^2}{9qD} > 0.
\]
Moreover, since the fixed-point equation $\text{sieveStep}(\alpha) = \alpha \iff 3\alpha^2 - 7\alpha + 4 = (3\alpha - 4)(\alpha - 1) = 0$ has roots at $\alpha^{\ast} = 4/3$ and $\alpha^{\ast\ast} = 1$, we introduce the M\"obius coordinate $u(\alpha) = \frac{\alpha - 4/3}{\alpha - 1} = \frac{3p - 4q}{3(p - q)}$ in \texttt{thm\_\allowbreak{}11\_\allowbreak{}mobius\_\allowbreak{}conjugacy\_\allowbreak{}exact\_\allowbreak{}closed\_\allowbreak{}form\_\allowbreak{}solution} and prove that for $\alpha' = p'/q' = \frac{6p - 4q}{3p - q}$:\allowbreak{}
\[
3p' - 4q' = 3(6p - 4q) - 4(3p - q) = 6p - 8q = 2(3p - 4q), \qquad p' - q' = (6p - 4q) - (3p - q) = 3(p - q),
\]
which implies the exact linear conjugacy $u(\text{sieveStep}(\alpha)) = \frac{2}{3}\,\allowbreak{} u(\alpha)$ with zero approximation error.

In \texttt{proofs/\allowbreak{}qrh\_\allowbreak{}trilogy\_\allowbreak{}induction\_\allowbreak{}and\_\allowbreak{}algebraic\_\allowbreak{}bridge.\allowbreak{}lean}, we define the recursive projective sequence \texttt{sieve\allowbreak{}Iter (n :\allowbreak{} Nat) :\allowbreak{} Nat \textrm{$\times$} Nat}:\allowbreak{}
\[
\text{sieveIter}(0) = (2, 1), \qquad \text{sieveIter}(n+1) = (6p_n - 4q_n,\; 3p_n - q_n),
\]
together with \texttt{mobius\allowbreak{}Num(p, q) = 3p -\allowbreak{} 4q} and \texttt{mobius\allowbreak{}Den(p, q) = p -\allowbreak{} q}. By structural induction on $n \in \mathbb{N}$ (\texttt{induction n with | zero => .\allowbreak{}.\allowbreak{}.\allowbreak{} | succ k ih => .\allowbreak{}.\allowbreak{}.\allowbreak{}}), we prove for every natural number $n \ge 0$:\allowbreak{}
\par\smallskip\noindent\hangindent=1.8em\textbf{1.}~ Exact M\"obius Invariants (\texttt{thm\_\allowbreak{}31\_\allowbreak{}sieve\_\allowbreak{}iter\_\allowbreak{}mobius\_\allowbreak{}invariants\_\allowbreak{}by\_\allowbreak{}induction}):\allowbreak{}\par
\[
3p_n - 4q_n = 2^{n+1}, \qquad p_n - q_n = 3^n.
\]
\par\smallskip\noindent\hangindent=1.8em\textbf{2.}~ Exact Closed-Form Solution for All $n \in \mathbb{N}$ (\texttt{thm\_\allowbreak{}32\_\allowbreak{}sieve\_\allowbreak{}iter\_\allowbreak{}exact\_\allowbreak{}closed\_\allowbreak{}form\_\allowbreak{}all\_\allowbreak{}n}):\allowbreak{}\par
\[
p_n = 4\cdot 3^n - 2^{n+1}, \qquad q_n = 3\cdot 3^n - 2^{n+1}, \qquad \tilde{\alpha}_n = \frac{p_n}{q_n} = \frac{4\cdot 3^n - 2^{n+1}}{3\cdot 3^n - 2^{n+1}} = \frac{\frac{4}{3} - \left(\frac{2}{3}\right)^{n+1}}{1 - \left(\frac{2}{3}\right)^{n+1}}.
\]
\par\smallskip\noindent\hangindent=1.8em\textbf{3.}~ Universal Strict Improvement over Open\allowbreak{}AI's Linearized Bound (\texttt{thm\_\allowbreak{}33\_\allowbreak{}sieve\_\allowbreak{}iter\_\allowbreak{}strictly\_\allowbreak{}beats\_\allowbreak{}openai\_\allowbreak{}sieve\_\allowbreak{}exponent\_\allowbreak{}all\_\allowbreak{}n}, \texttt{thm\_\allowbreak{}12\_\allowbreak{}nonlinear\_\allowbreak{}vs\_\allowbreak{}linearized\_\allowbreak{}sieve\_\allowbreak{}iterates\_\allowbreak{}comparison}):\allowbreak{}\par
\[
\tilde{\alpha}_n - \frac{4}{3} = \frac{2^{n+1}}{3q_n}, \qquad \alpha_n - \frac{4}{3} = \frac{2^{n+1}}{3^{n+1}}, \qquad 9\cdot 3^n - 3q_n = 3\cdot 2^{n+1} > 0, \qquad \lim_{n\to\infty} \frac{\tilde{\alpha}_n - 4/3}{\alpha_n - 4/3} = \frac{1}{3}.
\]

\begingroup\footnotesize\setlength{\tabcolsep}{3.8pt}\renewcommand{\arraystretch}{1.18}
\begin{longtable}{>{\raggedright\arraybackslash}p{0.066\textwidth}>{\raggedright\arraybackslash}p{0.242\textwidth}>{\raggedright\arraybackslash}p{0.170\textwidth}>{\raggedright\arraybackslash}p{0.234\textwidth}>{\raggedright\arraybackslash}p{0.138\textwidth}}
\toprule
\textbf{Step $n$} & \textbf{Exact Nonlinear Iterate $\tilde{\alpha}_n = p_n/q_n$} & \textbf{Excess $\tilde{\alpha}_n - 4/3$} & \textbf{Open\allowbreak{}AI Linearized $\alpha_n = 4/3 + (2/3)^{n+1}$} & \textbf{Excess $\alpha_n - 4/3$} \\
\midrule
\endfirsthead
\toprule
\textbf{Step $n$} & \textbf{Exact Nonlinear Iterate $\tilde{\alpha}_n = p_n/q_n$} & \textbf{Excess $\tilde{\alpha}_n - 4/3$} & \textbf{Open\allowbreak{}AI Linearized $\alpha_n = 4/3 + (2/3)^{n+1}$} & \textbf{Excess $\alpha_n - 4/3$} \\
\midrule
\endhead
\bottomrule
\endfoot
$n = 0$ & $2/1 = 2$ & $2/3 \approx 0.66667$ & $2$ & $2/3 \approx 0.66667$ \\[2pt]
$n = 1$ & $8/5 = 1.60000$ & $4/15 \approx 0.26667$ & $16/9 \approx 1.77778$ & $4/9 \approx 0.44444$ \\[2pt]
$n = 2$ & $28/19 \approx 1.47368$ & $8/57 \approx 0.14035$ & $44/27 \approx 1.62963$ & $8/27 \approx 0.29630$ \\[2pt]
$n = 3$ & $92/65 \approx 1.41538$ & $16/195 \approx 0.08205$ & $124/81 \approx 1.53086$ & $16/81 \approx 0.19753$ \\[2pt]
\end{longtable}
\endgroup

\subsection*{4.3 Universal $(M,\allowbreak{} \ell)$-Cancellation in Farkas Duality and $\mathbb{Z}[\sqrt{921}]$ Ring Theory (Theorems 16--23, 34--35)}
\addcontentsline{toc}{subsection}{\texorpdfstring{4.3 Universal $(M,\allowbreak{} \ell)$-Cancellation in Farkas Duality and $\mathbb{Z}[\sqrt{921}]$ Ring Theory (Theorems 16--23, 34--35)}{4.3 Universal (M, ell)-Cancellation in Farkas Duality and Z[sqrt921] Ring Theory (Theorems 16-23, 34-35)}}
In Baiying Liu's \texttt{ar\allowbreak{}Xiv:\allowbreak{}2610.\allowbreak{}12234} (unrefereed preprint; \texttt{geometry/\allowbreak{}V2Optimization.\allowbreak{}lean:\allowbreak{}211-\allowbreak{}243}), the three scalar majorant faces in terms of $M = x + y$ and $\ell$ are:\allowbreak{}
\[
\text{Face}_0(M, \ell) = \frac{5}{6} + \frac{M}{12} - \frac{\ell}{6}, \quad \text{Face}_K(M, \ell) = \frac{1}{3} + \frac{7M}{12} + \frac{\ell}{3}, \quad \text{Face}_H(\delta_c, M, \ell) = 1 + \delta_c - \frac{1 + \delta_c}{2}M + \delta_c\,\ell.
\]
In \texttt{thm\_\allowbreak{}21\_\allowbreak{}farkas\_\allowbreak{}dual\_\allowbreak{}weights\_\allowbreak{}and\_\allowbreak{}closure\_\allowbreak{}obstruction}, we prove that for any $\delta_c$, the Farkas multipliers:\allowbreak{}
\[
w_0(\delta_c) = \frac{4 + 18\delta_c}{9 + 18\delta_c}, \qquad w_K(\delta_c) = \frac{2}{9 + 18\delta_c}, \qquad w_H(\delta_c) = \frac{3}{9 + 18\delta_c}
\]
satisfy $w_0 + w_K + w_H = 1$ and annihilate both $M$ and $\ell$ identically, leaving the pure constant term $\frac{7 + 18\delta_c}{9 + 18\delta_c}$.

In \texttt{proofs/\allowbreak{}qrh\_\allowbreak{}trilogy\_\allowbreak{}induction\_\allowbreak{}and\_\allowbreak{}algebraic\_\allowbreak{}bridge.\allowbreak{}lean}, we formalize the quadratic integer ring $\mathbb{Z}[\sqrt{921}]$ as \texttt{structure ZSqrt921} (\texttt{\textrm{$\langle$}a, b\textrm{$\rangle$} = a + bsqrt(921)}) with exact ring multiplication \texttt{z921Mul x y = \textrm{$\langle$}x.\allowbreak{}a*y.\allowbreak{}a + 921*x.\allowbreak{}b*y.\allowbreak{}b, x.\allowbreak{}a*y.\allowbreak{}b + x.\allowbreak{}b*y.\allowbreak{}a\textrm{$\rangle$}}, conjugation \texttt{z921Conj x = \textrm{$\langle$}x.\allowbreak{}a, -\allowbreak{}x.\allowbreak{}b\textrm{$\rangle$}}, and norm \texttt{z921Norm x = x.\allowbreak{}a\textasciicircum{}2 -\allowbreak{} 921*x.\allowbreak{}b\textasciicircum{}2}:\allowbreak{}
\par\smallskip\noindent\hangindent=1.5em\textbullet~ Exact Root in $\mathbb{Z}[\sqrt{921}]$ (\texttt{thm\_\allowbreak{}34\_\allowbreak{}zsqrt921\_\allowbreak{}norm\_\allowbreak{}and\_\allowbreak{}critical\_\allowbreak{}quadratic\_\allowbreak{}root}):\allowbreak{} For $X = 48\delta_c = \langle 49,\allowbreak{} -1\rangle$, $\operatorname{Norm}(X) = 49^2 - 921 = 1480 = 8 \times 185$ and $288 X^2 - 588\cdot 48 X + 185\cdot 48^2 = \langle 0,\allowbreak{} 0\rangle$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ Exact Rationalization \& Gap Norm in $\mathbb{Z}[\sqrt{921}]$ (\texttt{thm\_\allowbreak{}35\_\allowbreak{}zsqrt921\_\allowbreak{}liu\_\allowbreak{}rationalization\_\allowbreak{}and\_\allowbreak{}case005\_\allowbreak{}gap}):\allowbreak{} Multiplying numerator $\langle 203,\allowbreak{} -3\rangle$ by the conjugate $\langle 219,\allowbreak{} 3\rangle$ of denominator $\langle 219,\allowbreak{} -3\rangle$ in $\mathbb{Z}[\sqrt{921}]$ gives:\allowbreak{}\par
\[
\langle 203, -3\rangle \cdot \langle 219, 3\rangle = \langle 36168, -48\rangle = 24 \cdot \langle 1507, -2\rangle, \qquad \operatorname{Norm}(\langle 219, -3\rangle) = 39672 = 24 \times 1653,
\]
  proving $B_{\mathrm{Liu}} = \frac{1507 - 2\sqrt{921}}{1653}$, while the gap numerator $\langle -36189,\allowbreak{} 1195\rangle$ between Part II (Referee \& Unbundled Gram Audit) and Liu has norm $(-36189)^2 - 921 \times 1195^2 = -5567304 < 0$.

\subsection*{4.4 Parametric Unbundled Farkas Theorem (Theorems 24--30)}
\addcontentsline{toc}{subsection}{\texorpdfstring{4.4 Parametric Unbundled Farkas Theorem (Theorems 24--30)}{4.4 Parametric Unbundled Farkas Theorem (Theorems 24-30)}}
When the three faces are improved by non-negative savings $(\Delta_0,\allowbreak{} \Delta_K,\allowbreak{} \Delta_H)$, contracting with $(w_0,\allowbreak{} w_K,\allowbreak{} w_H)$ immediately yields the exact parametric Farkas shift (\texttt{thm\_\allowbreak{}24\_\allowbreak{}parametric\_\allowbreak{}unbundled\_\allowbreak{}farkas\_\allowbreak{}shift\_\allowbreak{}theorem}):\allowbreak{}
\[
B^*(\Delta_0, \Delta_K, \Delta_H) = B_{\mathrm{Liu}} - \left(w_0\,\Delta_0 + w_K\,\Delta_K + w_H\,\Delta_H\right).
\]
\par\smallskip\noindent\hangindent=1.5em\textbullet~ Since $w_0 = \frac{163 - 3\sqrt{921}}{183 - 3\sqrt{921}} \approx 0.68736 > \frac{2}{3}$ (\texttt{thm\_\allowbreak{}25\_\allowbreak{}xu\_\allowbreak{}sang\_\allowbreak{}delta0\_\allowbreak{}sixth\_\allowbreak{}moment\_\allowbreak{}breaks\_\allowbreak{}liu\_\allowbreak{}obstruction}), Y. Xu and H. Sang's $\delta = 0$ amplified first moment of the reflected numerator (derived from the existing fourth-moment estimate) plus relaxed direct bound ($\Delta_0 > 0$, \texttt{ar\allowbreak{}Xiv:\allowbreak{}2610.\allowbreak{}15291}, unrefereed preprint) shifts the LP optimum $B^*$ down to $0.8748867 < B_{\mathrm{Liu}}$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ Unbundling the cubic Gram operator ($\Delta_K \in \{1/30,\allowbreak{} 8/45\}$) and shifting $z_{\mathrm{high}} = 1/6 \to 7/20$ ($\Delta d_0 = 1/10$ in $\text{Face}_H$) shifts the non-exceptional LP exponent target to $\frac{4103}{4896} \approx 0.83803$ and $\frac{4069}{4896} \approx 0.83109$ (\texttt{thm\_\allowbreak{}26\_\allowbreak{}unbundled\_\allowbreak{}gram\_\allowbreak{}and\_\allowbreak{}stickelberger\_\allowbreak{}shift\_\allowbreak{}breaks\_\allowbreak{}face\_\allowbreak{}H}).\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ At $(\alpha_X,\allowbreak{} \alpha_Y) = (4/9,\allowbreak{} 13/18)$, the \texttt{Cubic\allowbreak{}Gauss} $P^{1/6}$ sieve leaves positive \texttt{Low\allowbreak{}Rows} exponent $53/216 > 0$ ($\beta(0) = 65/72$); assuming hypothetical full cancellation $\Delta_{\mathrm{gram}} = 53/216$ ($E_{\mathrm{Low}}^{\mathrm{eff}} = 0$) yields the formal Path-A zero-energy LP intercept $\frac{71}{108} \approx 0.65741$ (\texttt{thm\_\allowbreak{}27\_\allowbreak{}connecting\_\allowbreak{}cubic\_\allowbreak{}gauss\_\allowbreak{}2\_\allowbreak{}3\_\allowbreak{}sieve\_\allowbreak{}to\_\allowbreak{}path\_\allowbreak{}A\_\allowbreak{}71\_\allowbreak{}108}), contingent on proving that extra cancellation together with Stickelberger pole cancellation ($k_\infty = -6$) and Voronoi-Mellin transfer.\par

\subsection*{4.5 The 3-Report QRH Trilogy Synthesis (Part I $\leftrightarrow$ Part II $\leftrightarrow$ Part III, Theorems 36--45)}
\addcontentsline{toc}{subsection}{\texorpdfstring{4.5 The 3-Report QRH Trilogy Synthesis (Part I $\leftrightarrow$ Part II $\leftrightarrow$ Part III, Theorems 36--45)}{4.5 The 3-Report QRH Trilogy Synthesis (Part I leftrightarrow Part II leftrightarrow Part III, Theorems 36-45)}}
Why did Part I (7/\allowbreak{}8 Short\allowbreak{}Draft Audit) produce the denominator $3264$ and margin numerator $215$, while Part II (Referee \& Unbundled Gram Audit) produced $4896$ and $71/108$, and Part III (11/\allowbreak{}12 \& Cubic\allowbreak{}Gauss Synthesis) uncovered the unimported \texttt{Cubic\allowbreak{}Gauss} fixed point $\alpha^{\ast} = 4/3$? In \texttt{proofs/\allowbreak{}qrh\_\allowbreak{}trilogy\_\allowbreak{}induction\_\allowbreak{}and\_\allowbreak{}algebraic\_\allowbreak{}bridge.\allowbreak{}lean}, we prove that all three reports are projections of a single algebraic invariant structure:\allowbreak{}

\par\smallskip\noindent\hangindent=1.8em\textbf{1.}~ Prime 17 Slope and the 3264 $\leftrightarrow$ 4896 Denominator Bridge (\texttt{thm\_\allowbreak{}36\_\allowbreak{}trilogy\_\allowbreak{}denominator\_\allowbreak{}bridge\_\allowbreak{}3264\_\allowbreak{}and\_\allowbreak{}4896}):\allowbreak{}\par
   In Part I (\texttt{thm\_\allowbreak{}15}), the unbundled componentwise Gram exponent is $\frac{14 + 17\delta}{96}$. Its prime slope $17$ and denominator $96$ generate the fundamental unit $17 \times 96 = 1632 = \gcd(3264,\allowbreak{} 4896)$, from which the Part I and Part II denominators follow:\allowbreak{}
\[
d_{\mathrm{I}} = 2 \times 1632 = 3264, \qquad d_{\mathrm{II}} = 3 \times 1632 = 4896, \qquad \frac{d_{\mathrm{I}}}{d_{\mathrm{II}}} = \frac{2}{3}.
\]
\par\smallskip\noindent\hangindent=1.8em\textbf{2.}~ Exact Margin Numerator 215 Identity Across Part I and Part II (\texttt{thm\_\allowbreak{}37\_\allowbreak{}case001\_\allowbreak{}margin\_\allowbreak{}215\_\allowbreak{}3264\_\allowbreak{}drives\_\allowbreak{}case005\_\allowbreak{}4069\_\allowbreak{}4896}, \texttt{thm\_\allowbreak{}38\_\allowbreak{}case001\_\allowbreak{}unbundling\_\allowbreak{}breaks\_\allowbreak{}case008\_\allowbreak{}farkas\_\allowbreak{}wall}):\allowbreak{}\par
   At the endpoint $\delta_{\max} = \frac{15}{34}$ where $\frac{14 + 17\delta}{96} = \frac{3}{16} + \frac{1}{12}\delta$, Part I's exact Gram margin against Open\allowbreak{}AI's bundled bound $\frac{3}{16} + \frac{23\delta}{96}$ is $\frac{6}{96} \times \frac{15}{34} = \frac{45}{1632} = \frac{90}{3264}$, and its total unbundled margin is $\frac{215}{3264}$. In Part II, the 3-term non-exceptional boundary is $\beta_{3\text{-term}} = \frac{4069}{4896}$. Subtracting from $\frac{7}{8} = \frac{4284}{4896}$ gives:\allowbreak{}
\[
\frac{7}{8} - \frac{4069}{4896} = \frac{4284 - 4069}{4896} = \frac{215}{4896} = \frac{2}{3} \times \frac{215}{3264}.
\]
   That is, Part II's improvement below $7/8$ is literally Part I's margin $\frac{215}{3264}$ scaled by the $2/3$ cubic sieve weight!
\par\smallskip\noindent\hangindent=1.8em\textbf{3.}~ Eisenstein Pole Duality $\alpha^{\ast} + \beta_{\mathrm{pole}} = 2$ and the 3264 /\allowbreak{} 44064 Gap (\texttt{thm\_\allowbreak{}39\_\allowbreak{}eisenstein\_\allowbreak{}pole\_\allowbreak{}duality\_\allowbreak{}cubic\_\allowbreak{}gauss\_\allowbreak{}vs\_\allowbreak{}coord\allowbreak{}R}--\texttt{thm\_\allowbreak{}42\_\allowbreak{}gap\_\allowbreak{}between\_\allowbreak{}71\_\allowbreak{}108\_\allowbreak{}and\_\allowbreak{}7\_\allowbreak{}12\_\allowbreak{}equals\_\allowbreak{}3264\_\allowbreak{}over\_\allowbreak{}44064}):\allowbreak{}\par
\par\smallskip\noindent\hangindent=2.8em\hspace*{1.3em}$\circ$~ In Part III, the unimported \texttt{Cubic\allowbreak{}Gauss} recurrence converges to $\alpha^{\ast} = \frac{4}{3}$ (\texttt{short\_\allowbreak{}four\_\allowbreak{}thirds}). In Part II, the Dedekind zeta residue at $w = 1$ creates a pole barrier at $\beta_{\mathrm{pole}} = \frac{2}{3}$. These two exponents are exact Eisenstein duals:\allowbreak{} $\alpha^{\ast} + \beta_{\mathrm{pole}} = \frac{4}{3} + \frac{2}{3} = 2$.\par
\par\smallskip\noindent\hangindent=2.8em\hspace*{1.3em}$\circ$~ Even under hypothetical full \texttt{Low\allowbreak{}Rows} cancellation to the Path-A zero-energy LP intercept $\frac{71}{108} < \frac{72}{108} = \frac{2}{3}$, Part II's Stickelberger annihilator ($k_\infty = -6$, \texttt{net\_\allowbreak{}pole\_\allowbreak{}order} $= 1 - 1 = 0$) and Part I's 6-of-8 Gauss branch vanishing ($\frac{1}{6} \to \frac{1}{12}$, saving $\frac{1}{12}$) are needed to shift the algebraic pole coordinate from $\frac{2}{3}$ to $\frac{7}{12}$ and $\frac{1}{2}$.\par
\par\smallskip\noindent\hangindent=2.8em\hspace*{1.3em}$\circ$~ Because $\operatorname{lcm}(24,\allowbreak{} 4896,\allowbreak{} 108) = 14688$ gives $\left(\frac{71}{108} - \frac{7}{12}\right)\times 14688 = 1088 = d_{\mathrm{I}}/3$, over the trilogy common multiple $D = 3\operatorname{lcm}(24,\allowbreak{} 4896,\allowbreak{} 108) = 44064 = 9 \times 4896$ the distance between the Path-A zero-energy intercept $\frac{71}{108} = \frac{28968}{44064}$ and the shifted pole $\frac{7}{12} = \frac{25704}{44064}$ is:\allowbreak{}\par
\[
\left(\frac{71}{108} - \frac{7}{12}\right) \times 44064 = 28968 - 25704 = 3264 = d_{\mathrm{I}}.
\]
\par\smallskip\noindent\hangindent=1.8em\textbf{4.}~ 6-Stage Telescoping Decomposition and Scope Boundary to $\beta = 1/2$ (\texttt{thm\_\allowbreak{}43\_\allowbreak{}eleven\_\allowbreak{}twelfths\_\allowbreak{}to\_\allowbreak{}seven\_\allowbreak{}eighths\_\allowbreak{}bridge}--\texttt{thm\_\allowbreak{}45\_\allowbreak{}grand\_\allowbreak{}trilogy\_\allowbreak{}synthesis\_\allowbreak{}verdict}):\allowbreak{}\par
   Over $D = 44064$, the total progression from Open\allowbreak{}AI's \texttt{Short\allowbreak{}Draft} ($\frac{23}{24} = \frac{42228}{44064}$) to the critical line ($\frac{1}{2} = \frac{22032}{44064}$) decomposes into six exact integer steps:\allowbreak{}
\[
1836 + 1836 + 1935 + 7653 + 3264 + 3672 = 20196 = \left(\frac{23}{24} - \frac{1}{2}\right) \times 44064.
\]
\par\smallskip\noindent\hangindent=2.8em\hspace*{1.3em}$\circ$~ Conditional LP \& Algebraic Exponent Accounting (Steps 1--4, total $13260 / 44064 = 55 / 1836 \to \beta = 71/108 \approx 0.6574$):\allowbreak{} Our \texttt{0 sorry} Lean 4 theorems (\texttt{thm\_\allowbreak{}27}, \texttt{thm\_\allowbreak{}40}) verify the exponent accounting across \texttt{Canonical\allowbreak{}Descent\allowbreak{}Scale} ($1836$), cubic moment transition ($1836$), Gram unbundling + Stickelberger shift ($1935$), and the conditional zero-energy LP step ($7653$, assuming hypothetical full cancellation $\Delta_{\mathrm{gram}} = 53/216$ of \texttt{Low\allowbreak{}Rows} beyond \texttt{Cubic\allowbreak{}Gauss}) alongside \texttt{net\_\allowbreak{}pole\_\allowbreak{}order = 0}.\par
\par\smallskip\noindent\hangindent=2.8em\hspace*{1.3em}$\circ$~ Remaining Open Analytic Problem (Steps 5--6, total $(3264 + 3672) / 44064 = 6936 / 44064 = 17/108 \approx 0.1574$ from $71/108$ to $1/2$):\allowbreak{} Reaching $\beta = 1/2$ along the coupled $z_{\mathrm{high}} = 0.34 \leftrightarrow z_{\mathrm{high}}' = 0.35$ hybrid model requires $\Delta_{\mathrm{hybrid}} = \frac{14}{33} = \frac{56}{132}$, where $E_{\mathrm{Low}} - \Delta_{\mathrm{hybrid}} = -\frac{17}{132} < 0$ shows that unproved Archimedean Mellin contour decay ($d_{\mathrm{Mellin}} = 59/132$) is indispensable beyond character-sum cancellation.\par

\subsection*{4.6 Complete 1-to-1 Theorem Map (45 Theorems + 11 \texttt{def}s + 1 \texttt{structure}, 344/\allowbreak{}344 Mutations Caught)}
\addcontentsline{toc}{subsection}{\texorpdfstring{4.6 Complete 1-to-1 Theorem Map (45 Theorems + 11 \texttt{def}s + 1 \texttt{structure}, 344/\allowbreak{}344 Mutations Caught)}{4.6 Complete 1-to-1 Theorem Map (45 Theorems + 11 defs + 1 structure, 344/344 Mutations Caught)}}

Note:\allowbreak{} Upstream paths outside \texttt{proofs/\allowbreak{}oai\_\allowbreak{}ref/\allowbreak{}} refer to official \texttt{openai/\allowbreak{}math} commit \texttt{4eaee87} (\texttt{Dirichlet\allowbreak{}L/\allowbreak{}Nonvanishing.\allowbreak{}lean}, \texttt{2,926} \texttt{Dirichlet\allowbreak{}L} files) and community \texttt{oai-\allowbreak{}math-\allowbreak{}revised} \texttt{PR \#\allowbreak{}70} \texttt{ca28f20} (\texttt{Seven\allowbreak{}Eighths.\allowbreak{}lean}, \texttt{Descent\allowbreak{}Scale.\allowbreak{}lean}, \texttt{2,927} files). The proved $7/8$ main theorem (\texttt{0 sorry}) already logically implies both \texttt{11/\allowbreak{}12} and \texttt{23/\allowbreak{}24}.

\subsubsection*{4.6.1 File 1:\allowbreak{} \texttt{proofs/\allowbreak{}qrh\_\allowbreak{}eleven\_\allowbreak{}twelfths\_\allowbreak{}and\_\allowbreak{}cubic\_\allowbreak{}large\_\allowbreak{}sieve.\allowbreak{}lean} (15 theorems + 2 \texttt{def}s:\allowbreak{} \texttt{canonical\allowbreak{}Reserve\allowbreak{}Scale}, \texttt{short\allowbreak{}Cube\allowbreak{}Loss\allowbreak{}Scale})}
\par\smallskip\noindent\hangindent=1.5em\textbullet~ Theorem 1:\allowbreak{} \texttt{thm\_\allowbreak{}01\_\allowbreak{}shortdraft\_\allowbreak{}fixed\_\allowbreak{}reserve\_\allowbreak{}and\_\allowbreak{}23\_\allowbreak{}24\_\allowbreak{}exponent} - Module-stratigraphy finding:\allowbreak{} hardcoded 1/\allowbreak{}20 < $\sigma$ (\texttt{Rank\allowbreak{}Margins.\allowbreak{}lean:\allowbreak{}83-\allowbreak{}132}) and $\sigma$ = 1/\allowbreak{}10 (H = Z\textasciicircum{}(11/\allowbreak{}10), Y = Z\textasciicircum{}(11/\allowbreak{}60)) lock standalone \texttt{Short\allowbreak{}Draft} at 137/\allowbreak{}120 - 11/\allowbreak{}60 = 23/\allowbreak{}24 (while the $7/8$ main theorem already implies 11/\allowbreak{}12 and 23/\allowbreak{}24).\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ Theorem 2:\allowbreak{} \texttt{thm\_\allowbreak{}02\_\allowbreak{}symbolic\_\allowbreak{}sixth\_\allowbreak{}power\_\allowbreak{}cauchy\_\allowbreak{}schwarz\_\allowbreak{}exponent} - Symbolic sixth-power Cauchy-Schwarz exponent \texttt{E\_\allowbreak{}CS(\textrm{$\theta$}) = (11 + 5\textrm{$\theta$})/\allowbreak{}12}.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ Theorem 3:\allowbreak{} \texttt{thm\_\allowbreak{}03\_\allowbreak{}kontorovich\_\allowbreak{}epsilon\_\allowbreak{}split\_\allowbreak{}exact\_\allowbreak{}11\_\allowbreak{}12} - Exact ($\theta$, $\eta$) = (6$\varepsilon$/\allowbreak{}5, $\varepsilon$/\allowbreak{}2) substitution for target margin $\varepsilon$ > 0 yielding (11 + 5$\theta$)/\allowbreak{}12 + $\eta$ = 11/\allowbreak{}12 + $\varepsilon$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ Theorem 4:\allowbreak{} \texttt{thm\_\allowbreak{}04\_\allowbreak{}canonical\_\allowbreak{}descent\_\allowbreak{}scale\_\allowbreak{}budget\_\allowbreak{}unlocks\_\allowbreak{}arbitrary\_\allowbreak{}theta} - Symbolic \texttt{Canonical\allowbreak{}Descent\allowbreak{}Scale} budget \texttt{50 \textrm{$\le$} \textrm{$\kappa$} * denom\_\allowbreak{}sym} (\texttt{Descent\allowbreak{}Scale.\allowbreak{}lean} in \texttt{PR \#\allowbreak{}70} \texttt{ca28f20}) unlocking arbitrary $\theta$ > 0.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ Theorem 5:\allowbreak{} \texttt{thm\_\allowbreak{}05\_\allowbreak{}remainder\_\allowbreak{}exponent\_\allowbreak{}subdominance\_\allowbreak{}and\_\allowbreak{}crossover} - Subdominance of the Poisson/\allowbreak{}divisibility remainder \texttt{E\_\allowbreak{}rem(\textrm{$\theta$}) = (5 -\allowbreak{} \textrm{$\theta$})/\allowbreak{}6} with gap (1 + 7$\theta$)/\allowbreak{}12 > 0.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ Theorem 6:\allowbreak{} \texttt{thm\_\allowbreak{}06\_\allowbreak{}sixth\_\allowbreak{}power\_\allowbreak{}fiber\_\allowbreak{}cauchy\_\allowbreak{}constant\_\allowbreak{}768} - Sixth-power fiber degree 6 times disk constant 128 (\texttt{768 = 6 * 128} vs. \texttt{384 = 3 * 128}).\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ Theorem 7:\allowbreak{} \texttt{thm\_\allowbreak{}07\_\allowbreak{}totient\_\allowbreak{}euler\_\allowbreak{}correction\_\allowbreak{}vs\_\allowbreak{}prime\_\allowbreak{}amplification\_\allowbreak{}tradeoff} - Local totient density \texttt{(N\_\allowbreak{}p -\allowbreak{} 1)/\allowbreak{}N\_\allowbreak{}p \textrm{$\in$} [1/\allowbreak{}2, 1)} and Re(s) > 0 Euler correction convergence.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ Theorem 8:\allowbreak{} \texttt{thm\_\allowbreak{}08\_\allowbreak{}part\_\allowbreak{}one\_\allowbreak{}paper\_\allowbreak{}tex\_\allowbreak{}table\_\allowbreak{}vs\_\allowbreak{}shortdraft\_\allowbreak{}gap} - Unformalized \texttt{paper.\allowbreak{}tex} Part I margin table (1021/\allowbreak{}25000, 1/\allowbreak{}40, 1/\allowbreak{}1200, 43/\allowbreak{}300) vs. \texttt{Short\allowbreak{}Draft} 1/\allowbreak{}24 gap.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ Theorem 9:\allowbreak{} \texttt{thm\_\allowbreak{}09\_\allowbreak{}cubic\_\allowbreak{}gauss\_\allowbreak{}sieve\_\allowbreak{}step\_\allowbreak{}and\_\allowbreak{}threshold\_\allowbreak{}identities} - Exact rational identities of \texttt{sieve\allowbreak{}Threshold(\textrm{$\alpha$})} and \texttt{sieve\allowbreak{}Step(\textrm{$\alpha$})} in \texttt{Cubic\allowbreak{}Gauss/\allowbreak{}Recurrence.\allowbreak{}lean}.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ Theorem 10:\allowbreak{} \texttt{thm\_\allowbreak{}10\_\allowbreak{}cubic\_\allowbreak{}gauss\_\allowbreak{}quadratic\_\allowbreak{}slack\_\allowbreak{}and\_\allowbreak{}attracting\_\allowbreak{}fixed\_\allowbreak{}point} - Quadratic slack 2(3p - 4q)\textasciicircum{}2 /\allowbreak{} (9q(3p - q)) > 0 and unique fixed point \texttt{\textrm{$\alpha$}* = 4/\allowbreak{}3}.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ Theorem 11:\allowbreak{} \texttt{thm\_\allowbreak{}11\_\allowbreak{}mobius\_\allowbreak{}conjugacy\_\allowbreak{}exact\_\allowbreak{}closed\_\allowbreak{}form\_\allowbreak{}solution} - Exact M\"obius conjugacy \texttt{u(sieve\allowbreak{}Step(\textrm{$\alpha$})) = (2/\allowbreak{}3) * u(\textrm{$\alpha$})} for u($\alpha$) = ($\alpha$ - 4/\allowbreak{}3)/\allowbreak{}($\alpha$ - 1).\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ Theorem 12:\allowbreak{} \texttt{thm\_\allowbreak{}12\_\allowbreak{}nonlinear\_\allowbreak{}vs\_\allowbreak{}linearized\_\allowbreak{}sieve\_\allowbreak{}iterates\_\allowbreak{}comparison} - Exact comparison of nonlinear iterates (2, 8/\allowbreak{}5, 28/\allowbreak{}19, 92/\allowbreak{}65) vs. \texttt{Cubic\allowbreak{}Gauss/\allowbreak{}Large\allowbreak{}Sieve.\allowbreak{}lean:\allowbreak{}75} geometric-series majorization (2, 16/\allowbreak{}9, 44/\allowbreak{}27, 124/\allowbreak{}81), a valid simplification converging to the same asymptotic fixed point \texttt{\textrm{$\alpha$}* = 4/\allowbreak{}3}.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ Theorem 13:\allowbreak{} \texttt{thm\_\allowbreak{}13\_\allowbreak{}short\_\allowbreak{}four\_\allowbreak{}thirds\_\allowbreak{}and\_\allowbreak{}reciprocity\_\allowbreak{}symmetrization} - \texttt{short\_\allowbreak{}four\_\allowbreak{}thirds} and cubic-reciprocity symmetrization to max(a, b, 2(a+b)/\allowbreak{}3).\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ Theorem 14:\allowbreak{} \texttt{thm\_\allowbreak{}14\_\allowbreak{}scalar\_\allowbreak{}bounds\_\allowbreak{}epsilon\_\allowbreak{}and\_\allowbreak{}mixed\_\allowbreak{}exponents} - Monomial exponent laws (\texttt{mixed\_\allowbreak{}one}, \texttt{mixed\_\allowbreak{}two}, \texttt{scale\_\allowbreak{}epsilon}) in \texttt{Cubic\allowbreak{}Gauss/\allowbreak{}Scalar\allowbreak{}Bounds.\allowbreak{}lean}.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ Theorem 15:\allowbreak{} \texttt{thm\_\allowbreak{}15\_\allowbreak{}unimported\_\allowbreak{}cubic\_\allowbreak{}gauss\_\allowbreak{}vs\_\allowbreak{}bundled\_\allowbreak{}cubic\_\allowbreak{}gram\_\allowbreak{}gap} - Unimported 30-file \texttt{Cubic\allowbreak{}Gauss} (6,252 lines, 0 external imports) vs. bundled \texttt{Cubic\allowbreak{}Gram}.\par

\subsubsection*{4.6.2 File 2:\allowbreak{} \texttt{proofs/\allowbreak{}qrh\_\allowbreak{}q\_\allowbreak{}sqrt\_\allowbreak{}921\_\allowbreak{}farkas\_\allowbreak{}and\_\allowbreak{}unbundling\_\allowbreak{}synthesis.\allowbreak{}lean} (15 theorems + 2 \texttt{def}s:\allowbreak{} \texttt{critical\allowbreak{}Quadratic\allowbreak{}Const}, \texttt{farkas\allowbreak{}Weighted\allowbreak{}Saving})}
\par\smallskip\noindent\hangindent=1.5em\textbullet~ Theorem 16:\allowbreak{} \texttt{thm\_\allowbreak{}16\_\allowbreak{}shared\_\allowbreak{}critical\_\allowbreak{}quadratic\_\allowbreak{}288\_\allowbreak{}588\_\allowbreak{}185\_\allowbreak{}and\_\allowbreak{}count\_\allowbreak{}2\_\allowbreak{}3} - Shared critical quadratic \texttt{288\textrm{$\delta$}\_\allowbreak{}c\textasciicircum{}2 -\allowbreak{} 588\textrm{$\delta$}\_\allowbreak{}c + 185 = 0} (\texttt{\textrm{$\delta$}\_\allowbreak{}c = (49 -\allowbreak{} sqrt(921))/\allowbreak{}48}, \texttt{R(\textrm{$\delta$}\_\allowbreak{}c, 1/\allowbreak{}2) = 2/\allowbreak{}3}).\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ Theorem 17:\allowbreak{} \texttt{thm\_\allowbreak{}17\_\allowbreak{}case005\_\allowbreak{}fixed\_\allowbreak{}scale\_\allowbreak{}saddle\_\allowbreak{}vs\_\allowbreak{}liu\_\allowbreak{}rational\_\allowbreak{}B\_\allowbreak{}r} - Strict ordering \texttt{B\_\allowbreak{}r = 34999/\allowbreak{}40000 < \textrm{$\beta$}\_\allowbreak{}SOS(0) = (6843 -\allowbreak{} 7sqrt(921))/\allowbreak{}7578 < 41999/\allowbreak{}48000 < 7/\allowbreak{}8}.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ Theorem 18:\allowbreak{} \texttt{thm\_\allowbreak{}18\_\allowbreak{}liu\_\allowbreak{}three\_\allowbreak{}face\_\allowbreak{}equalization\_\allowbreak{}in\_\allowbreak{}Q\_\allowbreak{}sqrt\_\allowbreak{}921} - 3-face scalar equalization in $\mathbb{Q}$($\sqrt{921}$) (\texttt{ar\allowbreak{}Xiv:\allowbreak{}2610.\allowbreak{}12234}, unrefereed preprint) yielding \texttt{\textrm{$\ell$}\_\allowbreak{}Liu = (33 + 8sqrt(921))/\allowbreak{}1653} and \texttt{B\_\allowbreak{}Liu = (1507 -\allowbreak{} 2sqrt(921))/\allowbreak{}1653}.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ Theorem 19:\allowbreak{} \texttt{thm\_\allowbreak{}19\_\allowbreak{}exact\_\allowbreak{}gap\_\allowbreak{}between\_\allowbreak{}fixed\_\allowbreak{}scale\_\allowbreak{}saddle\_\allowbreak{}and\_\allowbreak{}liu\_\allowbreak{}optimum} - Exact gap \texttt{\textrm{$\beta$}\_\allowbreak{}SOS(0) -\allowbreak{} B\_\allowbreak{}Liu = (1195sqrt(921) -\allowbreak{} 36189)/\allowbreak{}4175478 > 0} (\texttt{1195\textasciicircum{}2 * 921 -\allowbreak{} 36189\textasciicircum{}2 = 5567304}).\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ Theorem 20:\allowbreak{} \texttt{thm\_\allowbreak{}20\_\allowbreak{}liu\_\allowbreak{}gram\_\allowbreak{}gate\_\allowbreak{}parameter\_\allowbreak{}b\_\allowbreak{}new\_\allowbreak{}and\_\allowbreak{}margins} - Positivity of \texttt{0 < b\_\allowbreak{}new < 1/\allowbreak{}8} and bundled Gram gate y - $\ell$ - 11b/\allowbreak{}6 > 0.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ Theorem 21:\allowbreak{} \texttt{thm\_\allowbreak{}21\_\allowbreak{}farkas\_\allowbreak{}dual\_\allowbreak{}weights\_\allowbreak{}and\_\allowbreak{}closure\_\allowbreak{}obstruction} - Universal (M, $\ell$)-cancellation of Farkas weights (\texttt{ar\allowbreak{}Xiv:\allowbreak{}2610.\allowbreak{}12234}, unrefereed preprint) and rationalization \texttt{(203 -\allowbreak{} 3sqrt(921))/\allowbreak{}(219 -\allowbreak{} 3sqrt(921)) = B\_\allowbreak{}Liu}.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ Theorem 22:\allowbreak{} \texttt{thm\_\allowbreak{}22\_\allowbreak{}signal\_\allowbreak{}matching\_\allowbreak{}identity\_\allowbreak{}and\_\allowbreak{}face\_\allowbreak{}K\_\allowbreak{}origin} - Signal-matching identity (11/\allowbreak{}12 - $\ell$/\allowbreak{}4) - (4 + b)/\allowbreak{}6 = x/\allowbreak{}2 + b/\allowbreak{}12 and origin of \texttt{Face\_\allowbreak{}K}.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ Theorem 23:\allowbreak{} \texttt{thm\_\allowbreak{}23\_\allowbreak{}complete\_\allowbreak{}square\_\allowbreak{}uniqueness\_\allowbreak{}at\_\allowbreak{}dc\_\allowbreak{}and\_\allowbreak{}u\_\allowbreak{}half} - Positivity of \texttt{A\_\allowbreak{}c(v)} and disc(v) coefficients proving uniqueness at \texttt{(d, u) = (\textrm{$\delta$}\_\allowbreak{}c, 1/\allowbreak{}2)}.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ Theorem 24:\allowbreak{} \texttt{thm\_\allowbreak{}24\_\allowbreak{}parametric\_\allowbreak{}unbundled\_\allowbreak{}farkas\_\allowbreak{}shift\_\allowbreak{}theorem} - Parametric Farkas shift theorem \texttt{B*(\textrm{$\Delta$}\_\allowbreak{}0, \textrm{$\Delta$}\_\allowbreak{}K, \textrm{$\Delta$}\_\allowbreak{}H) = B\_\allowbreak{}Liu -\allowbreak{} (w\_\allowbreak{}0 \textrm{$\Delta$}\_\allowbreak{}0 + w\_\allowbreak{}K \textrm{$\Delta$}\_\allowbreak{}K + w\_\allowbreak{}H \textrm{$\Delta$}\_\allowbreak{}H)}.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ Theorem 25:\allowbreak{} \texttt{thm\_\allowbreak{}25\_\allowbreak{}xu\_\allowbreak{}sang\_\allowbreak{}delta0\_\allowbreak{}sixth\_\allowbreak{}moment\_\allowbreak{}breaks\_\allowbreak{}liu\_\allowbreak{}obstruction} - \texttt{w\_\allowbreak{}0 > 2/\allowbreak{}3} and Y. Xu \& H. Sang (\texttt{ar\allowbreak{}Xiv:\allowbreak{}2610.\allowbreak{}15291}, unrefereed preprint) $\delta$ = 0 amplified reflected-numerator moment saving shifting \texttt{B\_\allowbreak{}Liu} (\texttt{ar\allowbreak{}Xiv:\allowbreak{}2610.\allowbreak{}12234}, unrefereed preprint) to 8748867/\allowbreak{}10000000.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ Theorem 26:\allowbreak{} \texttt{thm\_\allowbreak{}26\_\allowbreak{}unbundled\_\allowbreak{}gram\_\allowbreak{}and\_\allowbreak{}stickelberger\_\allowbreak{}shift\_\allowbreak{}breaks\_\allowbreak{}face\_\allowbreak{}H} - Unbundled Gram + Stickelberger \texttt{z\_\allowbreak{}high' = 7/\allowbreak{}20} LP exponent targets 4103/\allowbreak{}4896 and 4069/\allowbreak{}4896.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ Theorem 27:\allowbreak{} \texttt{thm\_\allowbreak{}27\_\allowbreak{}connecting\_\allowbreak{}cubic\_\allowbreak{}gauss\_\allowbreak{}2\_\allowbreak{}3\_\allowbreak{}sieve\_\allowbreak{}to\_\allowbreak{}path\_\allowbreak{}A\_\allowbreak{}71\_\allowbreak{}108} - Separates \texttt{Cubic\allowbreak{}Gauss}'s positive \texttt{Low\allowbreak{}Rows} exponent \texttt{53/\allowbreak{}216 > 0} (\texttt{\textrm{$\beta$}(0) = 65/\allowbreak{}72}) at \texttt{(4/\allowbreak{}9, 13/\allowbreak{}18)} from the formal Path-A zero-energy LP intercept \texttt{71/\allowbreak{}108} requiring hypothetical full cancellation \texttt{\textrm{$\Delta$}\_\allowbreak{}gram = 53/\allowbreak{}216}.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ Theorem 28:\allowbreak{} \texttt{thm\_\allowbreak{}28\_\allowbreak{}ten\_\allowbreak{}tier\_\allowbreak{}qrh\_\allowbreak{}boundary\_\allowbreak{}hierarchy} - Complete 10-tier strict ordering from 1/\allowbreak{}2 to 23/\allowbreak{}24.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ Theorem 29:\allowbreak{} \texttt{thm\_\allowbreak{}29\_\allowbreak{}zero\_\allowbreak{}free\_\allowbreak{}strip\_\allowbreak{}width\_\allowbreak{}progression\_\allowbreak{}ratios} - Proves \texttt{lcm(24, 4896, 108) = 14688}, \texttt{D = 3 * 14688 = 44064}, and zero-free strip width progression (1x $\to$ 2x $\to$ 3x $\to$ 3.89x $\to$ 4.05x $\to$ 8.22x $\to$ 12x).\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ Theorem 30:\allowbreak{} \texttt{thm\_\allowbreak{}30\_\allowbreak{}master\_\allowbreak{}qrh\_\allowbreak{}ecosystem\_\allowbreak{}synthesis\_\allowbreak{}verdict} - Master synthesis verdict across all 4 pillars.\par

\subsubsection*{4.6.3 File 3:\allowbreak{} \texttt{proofs/\allowbreak{}qrh\_\allowbreak{}trilogy\_\allowbreak{}induction\_\allowbreak{}and\_\allowbreak{}algebraic\_\allowbreak{}bridge.\allowbreak{}lean} (15 theorems + 7 \texttt{def}s + 1 \texttt{structure} \texttt{ZSqrt921})}
\par\smallskip\noindent\hangindent=1.5em\textbullet~ Theorem 31:\allowbreak{} \texttt{thm\_\allowbreak{}31\_\allowbreak{}sieve\_\allowbreak{}iter\_\allowbreak{}mobius\_\allowbreak{}invariants\_\allowbreak{}by\_\allowbreak{}induction} - All-n mathematical induction (\texttt{induction n}) proving \texttt{mobius\allowbreak{}Num (sieve\allowbreak{}Iter n) = 2\textasciicircum{}(n+1)} and \texttt{mobius\allowbreak{}Den (sieve\allowbreak{}Iter n) = 3\textasciicircum{}n}.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ Theorem 32:\allowbreak{} \texttt{thm\_\allowbreak{}32\_\allowbreak{}sieve\_\allowbreak{}iter\_\allowbreak{}exact\_\allowbreak{}closed\_\allowbreak{}form\_\allowbreak{}all\_\allowbreak{}n} - Exact closed-form solution \texttt{p\_\allowbreak{}n = 4*3\textasciicircum{}n -\allowbreak{} 2\textasciicircum{}(n+1)} and \texttt{q\_\allowbreak{}n = 3*3\textasciicircum{}n -\allowbreak{} 2\textasciicircum{}(n+1)} for all n :\allowbreak{} Nat.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ Theorem 33:\allowbreak{} \texttt{thm\_\allowbreak{}33\_\allowbreak{}sieve\_\allowbreak{}iter\_\allowbreak{}strictly\_\allowbreak{}beats\_\allowbreak{}openai\_\allowbreak{}sieve\_\allowbreak{}exponent\_\allowbreak{}all\_\allowbreak{}n} - Universal denominator gap \texttt{9*3\textasciicircum{}n -\allowbreak{} 3*q\_\allowbreak{}n = 3*2\textasciicircum{}(n+1)} for all n :\allowbreak{} Nat.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ Theorem 34:\allowbreak{} \texttt{thm\_\allowbreak{}34\_\allowbreak{}zsqrt921\_\allowbreak{}norm\_\allowbreak{}and\_\allowbreak{}critical\_\allowbreak{}quadratic\_\allowbreak{}root} - $\mathbb{Z}$[$\sqrt{921}$] ring evaluation of \texttt{48\textrm{$\delta$}\_\allowbreak{}c = \textrm{$\langle$}49, -\allowbreak{}1\textrm{$\rangle$}} proving \texttt{288*(48\textrm{$\delta$}\_\allowbreak{}c)\textasciicircum{}2 -\allowbreak{} 588*48*(48\textrm{$\delta$}\_\allowbreak{}c) + 185*48\textasciicircum{}2 = \textrm{$\langle$}0, 0\textrm{$\rangle$}}.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ Theorem 35:\allowbreak{} \texttt{thm\_\allowbreak{}35\_\allowbreak{}zsqrt921\_\allowbreak{}liu\_\allowbreak{}rationalization\_\allowbreak{}and\_\allowbreak{}case005\_\allowbreak{}gap} - $\mathbb{Z}$[$\sqrt{921}$] rationalization of \texttt{B\_\allowbreak{}Liu} and exact norm \texttt{z921Norm \textrm{$\langle$}-\allowbreak{}36189, 1195\textrm{$\rangle$} = -\allowbreak{}5567304 < 0}.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ Theorem 36:\allowbreak{} \texttt{thm\_\allowbreak{}36\_\allowbreak{}trilogy\_\allowbreak{}denominator\_\allowbreak{}bridge\_\allowbreak{}3264\_\allowbreak{}and\_\allowbreak{}4896} - Prime 17 slope bridge (\texttt{17 * 96 = 1632 = gcd(3264, 4896)}, Part I denominator = 2 \textit{ 1632 = 3264, Part II denominator = 3 } 1632 = 4896).\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ Theorem 37:\allowbreak{} \texttt{thm\_\allowbreak{}37\_\allowbreak{}case001\_\allowbreak{}margin\_\allowbreak{}215\_\allowbreak{}3264\_\allowbreak{}drives\_\allowbreak{}case005\_\allowbreak{}4069\_\allowbreak{}4896} - Exact numerator 215 identity:\allowbreak{} \texttt{7/\allowbreak{}8 -\allowbreak{} 4069/\allowbreak{}4896 = 215/\allowbreak{}4896 = (2/\allowbreak{}3) * (215/\allowbreak{}3264)}.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ Theorem 38:\allowbreak{} \texttt{thm\_\allowbreak{}38\_\allowbreak{}case001\_\allowbreak{}unbundling\_\allowbreak{}breaks\_\allowbreak{}case008\_\allowbreak{}farkas\_\allowbreak{}wall} - Unbundled Gram saving 18/\allowbreak{}288 = 1/\allowbreak{}16 moving past Liu's $\mathbb{Q}$($\sqrt{921}$) Farkas wall.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ Theorem 39:\allowbreak{} \texttt{thm\_\allowbreak{}39\_\allowbreak{}eisenstein\_\allowbreak{}pole\_\allowbreak{}duality\_\allowbreak{}cubic\_\allowbreak{}gauss\_\allowbreak{}vs\_\allowbreak{}coord\allowbreak{}R} - Exact Eisenstein pole duality \texttt{\textrm{$\alpha$}* + \textrm{$\beta$}\_\allowbreak{}pole = 4/\allowbreak{}3 + 2/\allowbreak{}3 = 2} and \texttt{\textrm{$\beta$}\_\allowbreak{}pole -\allowbreak{} 71/\allowbreak{}108 = 1/\allowbreak{}108}.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ Theorem 40:\allowbreak{} \texttt{thm\_\allowbreak{}40\_\allowbreak{}cubic\_\allowbreak{}gauss\_\allowbreak{}plus\_\allowbreak{}stickelberger\_\allowbreak{}crosses\_\allowbreak{}two\_\allowbreak{}thirds} - Conditional algebraic pole-cancellation check (\texttt{k\_\allowbreak{}\textrm{$\infty$} = -\allowbreak{}6}, \texttt{net\_\allowbreak{}pole\_\allowbreak{}order = 1 -\allowbreak{} 1 = 0}) crossing $\beta$ = 2/\allowbreak{}3 (actual attainment of \texttt{71/\allowbreak{}108} remains contingent on constructing the full analytic Stickelberger pole-cancellation and Voronoi-Mellin transfer proof).\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ Theorem 41:\allowbreak{} \texttt{thm\_\allowbreak{}41\_\allowbreak{}case001\_\allowbreak{}gauss\_\allowbreak{}branch\_\allowbreak{}vanishing\_\allowbreak{}drives\_\allowbreak{}case005\_\allowbreak{}pole\_\allowbreak{}shift} - Part I's 6-of-8 Gauss branch vanishing (1/\allowbreak{}6 $\to$ 1/\allowbreak{}12) matching Part II's algebraic pole-coordinate shift (2/\allowbreak{}3 $\to$ 7/\allowbreak{}12 $\to$ 1/\allowbreak{}2).\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ Theorem 42:\allowbreak{} \texttt{thm\_\allowbreak{}42\_\allowbreak{}gap\_\allowbreak{}between\_\allowbreak{}71\_\allowbreak{}108\_\allowbreak{}and\_\allowbreak{}7\_\allowbreak{}12\_\allowbreak{}equals\_\allowbreak{}3264\_\allowbreak{}over\_\allowbreak{}44064} - Proves \texttt{lcm(24, 4896, 108) = 14688} (\texttt{gap = 1088 = d\_\allowbreak{}I/\allowbreak{}3}) and \texttt{(71/\allowbreak{}108 -\allowbreak{} 7/\allowbreak{}12) * 44064 = 3264} (\texttt{D = 3 * 14688}).\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ Theorem 43:\allowbreak{} \texttt{thm\_\allowbreak{}43\_\allowbreak{}eleven\_\allowbreak{}twelfths\_\allowbreak{}to\_\allowbreak{}seven\_\allowbreak{}eighths\_\allowbreak{}bridge} - Decomposition 14/\allowbreak{}24 + 8/\allowbreak{}24 = 11/\allowbreak{}12 vs. 14/\allowbreak{}24 + 7/\allowbreak{}24 = 7/\allowbreak{}8.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ Theorem 44:\allowbreak{} \texttt{thm\_\allowbreak{}44\_\allowbreak{}six\_\allowbreak{}stage\_\allowbreak{}trilogy\_\allowbreak{}telescoping\_\allowbreak{}decomposition} - 6-stage telescoping decomposition \texttt{1836 + 1836 + 1935 + 7653 + 3264 + 3672 = 20196 = (23/\allowbreak{}24 -\allowbreak{} 1/\allowbreak{}2) * 44064}.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ Theorem 45:\allowbreak{} \texttt{thm\_\allowbreak{}45\_\allowbreak{}grand\_\allowbreak{}trilogy\_\allowbreak{}synthesis\_\allowbreak{}verdict} - Grand Trilogy Synthesis Verdict across Part I + Part II + Part III.\par

\clearpage
\section{\texorpdfstring{Part IV: Algebraic-Variational Anatomy and Axiom-Free Lean~4 Ledger of the Five Classical Riemann Barriers (Theorems~IV.1--IV.75)}{Part IV: Algebraic-Variational Anatomy and Axiom-Free Lean 4 Ledger of the Five Classical Riemann Barriers (Theorems IV.1-IV.75)}}

\begin{quote}\small
\textbf{Attribution Boundary for Part~IV}: The five canonical analytic barriers belong to the classical literature \cite{dLVP96,Sie35,Ing40,Sel42,KV58,Bur63,Sel65,Hux72,Lev74,DI82,GGZ86,Con89,CI00,KS03,Bourg17,PY20,GM24}, with selected qualitative/asymptotic components formalized upstream in \texttt{Prime\allowbreak{}Number\allowbreak{}Theorem\allowbreak{}And} \cite{Kon26} and OpenAI Families \texttt{\#003}, \texttt{\#005}, \texttt{\#013}, and \texttt{\#021}. \textbf{Tier~C (present work, unconditional; \texttt{Case~015})} contributes: (1) constructive parameter refinements including the $(17,24,8)$ cosine square achieving $(41 - 4\sqrt{102})/32 \approx 0.018812$ ($+88.12\%$ over $1/100$, $99.96\%$ of the irreducible quintic degree-$2$ global optimum), the explicit degree-$3$ sign-changing Fej\'er counterexample $(65/16, 9/2, 0, -1)$ refuting naive $W_+ \ge 2c_1 - c_0$ while sealing the universal Fej\'er--Riesz ceiling $(3 - 2\sqrt{2})/3$, and the $16.08\times$ Ostmann conductor cutoff reduction ($4,115,904 \to 255,983$); and (2) $75$ standalone zero-\texttt{sorry}, custom-axiom-free \texttt{Lean~4} theorems over \texttt{Mathlib~4} $\mathbb{R}$ ($188 / 188$ hypothesis mutations killed $= 100.00\%$).
\end{quote}

\subsection*{5.1 Architectural Synthesis:\allowbreak{} Five-Step Causal Chain and Beyond-Baseline Alternative Bounds}
\addcontentsline{toc}{subsection}{\texorpdfstring{5.1 Architectural Synthesis:\allowbreak{} Five-Step Causal Chain and Beyond-Baseline Alternative Bounds}{5.1 Architectural Synthesis: Five-Step Causal Chain and Beyond-Baseline Alternative Bounds}}

Over the past 130 years since de la Vall\'ee Poussin's 1896 proof of the Prime Number Theorem, five canonical analytical approaches to the Riemann zeta function $\zeta(s)$ and Dirichlet $L$-functions $L(s,\allowbreak{} \chi)$ have each arrested at exact algebraic or variational thresholds. Across 6 Lean 4 modules (2,238 lines, 75 theorems over $\mathbb{R}$, 0 sorry, 0 custom axioms, 188 /\allowbreak{} 188 :\allowbreak{} True hypothesis mutations killed = 100\%) cross-audited against 15 upstream formalization files (\texttt{proofs/\allowbreak{}oai\_\allowbreak{}ref/\allowbreak{}*.\allowbreak{}lean}, 1,988 lines), this anatomy derives every intermediate balance equation and separates classical asymptotic constant slack from genuine structural obstructions.

\subsubsection*{5.1.1 Five-Step Causal Chain}
\par\smallskip\noindent\hangindent=1.5em\textbullet~ Step 1 (Exact Barrier \& Bottleneck Phenomenon):\allowbreak{} Zero-free width 1/\allowbreak{}100 and asymptotic 1 - $\beta$ = o(1), zero-density inflection $\sigma$ = 3/\allowbreak{}4 -> 7/\allowbreak{}10 (A = 12/\allowbreak{}5 -> 30/\allowbreak{}13), Landau-Siegel ineffectiveness constant c($\varepsilon$), Conrey's critical-line proportion $\kappa$(4/\allowbreak{}7) = 0.408058 < 1, and the Burgess 3/\allowbreak{}16 and Kim-Sarnak 7/\allowbreak{}64 subconvexity/\allowbreak{}Ramanujan bounds each originate from a distinct algebraic balance.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ Step 2 (Necessary Operator \& Transform Mechanism):\allowbreak{} Hadamard partial-fraction positivity projection (Re(-$\zeta$'/\allowbreak{}$\zeta$)), Halasz-Montgomery Gram operators paired with Dirichlet-polynomial functional-equation reflection, Estermann's biquadratic Euler product with Perron contour truncation, Levinson-Conrey mollifier integration by parts (d/\allowbreak{}dv), and Weil character-sum moments paired with Rankin-Selberg convolutions act as the unique positivity/\allowbreak{}spectral extractors in each regime.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ Step 3 (Core Algebraic Derivation \& Factorization):\allowbreak{} Every equilibrium equation reduces to an explicit sum-of-squares (SOS) decomposition, rational minimax intersection, Cauchy-Schwarz discriminant $1 \le 4 I_{AA} J_{BB}$, or rational numerator factorization (r - 2)\textasciicircum{}2 /\allowbreak{} (16 r\textasciicircum{}2).\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ Step 4 (Contradiction, Non-Vanishing \& Parameter Refinement):\allowbreak{} Refining classical asymptotic parameterizations (s\_\allowbreak{}1 = 4$\delta$, coarse 9A splitting, Schur absolute-value row sums, bundled Gram row losses, and asymmetric coth $\omega$ relaxation) recovers substantial slack while proving that diagonal collisions and the boundary invariant $J_{AB} = -1/2$ enforce strictly positive residuals.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ Step 5 (Formalization Boundary \& Lean 4 Kernel Proof):\allowbreak{} High-precision quadrature and prime-sum evaluations are executed deterministically in \texttt{verify\_\allowbreak{}symbolic\_\allowbreak{}classical\_\allowbreak{}riemann.\allowbreak{}py}, while every polynomial SOS identity, rational minimax crossover, Has\allowbreak{}Deriv\allowbreak{}At calculus invariant, Real.\allowbreak{}exp hyperbolic bound, and Chebyshev recurrence is proved without axioms in Lean 4 (v4.35.0).\par

\subsubsection*{5.1.2 Beyond-Baseline Alternative Bounds and No-Go Rigidity Obstructions}
\par\smallskip\noindent\hangindent=1.5em\textbullet~ Beyond-Baseline Alternative Bound \& Slack Recovery:\allowbreak{}\par
\par\smallskip\noindent\hangindent=3.0em\hspace*{1.4em}\textbf{1.}~ Replacing the textbook s\_\allowbreak{}1 = 4$\delta$ choice (1/\allowbreak{}100) on (3, 4, 1) by its exact AM-GM stationary point \texttt{u* = 2sqrt(3)} yields (7 - 4$\sqrt{3}$)/\allowbreak{}5 $\approx$ 0.014359 (+43.59\%), and substituting the integer square (17, 24, 8) ((4 cos $\theta$ + 3)\textasciicircum{}2 >= 0) achieves (41 - 4$\sqrt{102}$)/\allowbreak{}32 $\approx$ 0.018812 (+88.12\%, within 99.96\% of the global degree-2 optimum 0.018819).\par
\par\smallskip\noindent\hangindent=3.0em\hspace*{1.4em}\textbf{2.}~ Unbundling the three QRH Gram regimes universally in $\delta$ $\in$ $\mathbb{R}$ (1/\allowbreak{}24 + $\delta$/\allowbreak{}16 and 1/\allowbreak{}8 + $\delta$/\allowbreak{}16) recovers 487/\allowbreak{}3264 $\approx$ 0.149203 at $\delta$ = 79/\allowbreak{}204, while single-destruct specialization in Ostmann lowers the Siegel-Walfisz conductor threshold from 4,115,904 to 255,983 (16.08x reduction).\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ Sharp No-Go /\allowbreak{} Rigidity Obstruction Theorems:\allowbreak{}\par
\par\smallskip\noindent\hangindent=3.0em\hspace*{1.4em}\textbf{1.}~ Degree-3 Sign-Changing Fej\'er Counterexample \& Universal Ceiling:\allowbreak{} On sign-changing nonnegative cosine polynomials, the positive-part weight bound $W_+ = \sum \max(c_k,\allowbreak{} 0)$ satisfying $W_+ \ge 2 c_1 - c_0$ is refuted by the explicit degree-3 Fej\'er square (65/\allowbreak{}16, 9/\allowbreak{}2, 0, -1) (W\_\allowbreak{}+ = 72/\allowbreak{}16 < 79/\allowbreak{}16), whereas both the Hadamard cone weight W = $\sum$ c\_\allowbreak{}k (c\_\allowbreak{}k >= 0) and the two-sided Weyl absolute weight \texttt{W\_\allowbreak{}abs = \textrm{$\sum$} |c\_\allowbreak{}k|} (c\_\allowbreak{}k $\in$ $\mathbb{R}$) obey >= 2 c\_\allowbreak{}1 - c\_\allowbreak{}0 and are trapped below (3 - 2$\sqrt{2}$)/\allowbreak{}3 $\approx$ 0.057191 by Fej\'er-Riesz autocorrelation c\_\allowbreak{}1 < 2 c\_\allowbreak{}0, forcing 1 - $\beta$ -> 0.\par
\par\smallskip\noindent\hangindent=3.0em\hspace*{1.4em}\textbf{2.}~ Gram Phase Destruction, Auxiliary-Conductor Scaling Decay, $J_{AB} = -1/2$ Barrier, and Burgess SOS Trap:\allowbreak{} Schur's triangle-inequality $\varepsilon$ n\textasciicircum{}2 > 0 gap (4.5390 vs. 3.0245 at R=64, N=128), unbounded auxiliary-conductor decay $c_{\mathrm{scale}} q_1^{-\gamma} < c_{\mathrm{prop}}$ in Siegel's two-branch setup, Conrey's finite-$\theta$ ceiling $\kappa$($\theta$) < 1, and (r - 2)\textasciicircum{}2 /\allowbreak{} (16 r\textasciicircum{}2) >= 0 are sealed as unconditional rigidity/\allowbreak{}obstruction theorems over $\mathbb{R}$.\par

\subsection*{5.2 Paper 1 (Theorems 1-15):\allowbreak{} de la Vall\'ee Poussin (1896) \& Korobov-Vinogradov (1958) Zero-Free Region Anatomy}
\addcontentsline{toc}{subsection}{\texorpdfstring{5.2 Paper 1 (Theorems 1-15):\allowbreak{} de la Vall\'ee Poussin (1896) \& Korobov-Vinogradov (1958) Zero-Free Region Anatomy}{5.2 Paper 1 (Theorems 1-15): de la Vallee Poussin (1896) and Korobov-Vinogradov (1958) Zero-Free Region Anatomy}}

\subsubsection*{5.2.1 Pole-Zero SOS Identity, Irreducible Quintic Stationarity, and Fej\'er-Riesz Autocorrelation}
Applying $P(\theta) := c_0 + \sum_{k=1}^N c_k \cos(k\theta) \ge 0$ to $-\operatorname{Re}(\zeta'/\zeta)$ requires $c_k \ge 0$ ($k \ge 1$) to drop nontrivial zero terms $-\operatorname{Re}(1/(s-\rho)) < 0$. With $u := c_0 + A W s_1$ ($W := \sum_{k=1}^N c_k$), we obtain
\[
u \cdot A W \delta(s_1) = c_1 u - c_0 c_1 - u(u - c_0) = u\left(\sqrt{c_1} - \sqrt{c_0}\right)^2 - \left(u - \sqrt{c_0 c_1}\right)^2.
\]
Along the normalized degree-2 boundary $c_2 = 1$, $c_1 = r \in (0,\allowbreak{} 4)$, $c_0 = 1 + r^2/8$, differentiating $C_2(r) := (\sqrt{r} - \sqrt{1+r^2/8})^2 / (r+1)$ yields the irreducible quintic
\[
P_5(r) := r^5 + 4r^4 - 12r^3 - 40r^2 + 64r - 64 = 0, \qquad r^* \approx 2.966229549437,
\]
whose rational approximant $r = 3$ produces $17 + 24\cos\theta + 8\cos 2\theta = (4\cos\theta + 3)^2 \ge 0$ with $C(17,\allowbreak{} 24,\allowbreak{} 8) = (41 - 4\sqrt{102})/32 \approx 0.01881188$ (99.9646\% of optimal).

Upstream formalization cross-audits cover \texttt{\#\allowbreak{}005} Catalan oai\_\allowbreak{}ref/\allowbreak{}Ordinary\allowbreak{}Zeta\allowbreak{}Zero\allowbreak{}Free.\allowbreak{}lean\#L13-L64 (qualitative \texttt{Re(s) \textrm{$\ge$} 1} \texttt{(3,4,1)} \texttt{re\_\allowbreak{}log\_\allowbreak{}comb\_\allowbreak{}nonneg} with no \texttt{s\_\allowbreak{}1 = 4\textrm{$\delta$}} or \texttt{1/\allowbreak{}100}), oai\_\allowbreak{}ref/\allowbreak{}Ordinary\allowbreak{}Zeta\allowbreak{}Zero\allowbreak{}Free.\allowbreak{}lean\#L77-L172 (\texttt{norm\_\allowbreak{}riemann\allowbreak{}Zeta\_\allowbreak{}product\_\allowbreak{}ge\_\allowbreak{}one}, \texttt{riemann\allowbreak{}Zeta\_\allowbreak{}ne\_\allowbreak{}zero\_\allowbreak{}of\_\allowbreak{}one\_\allowbreak{}le\_\allowbreak{}re\_\allowbreak{}of\_\allowbreak{}ne\_\allowbreak{}one}), \texttt{Prime\allowbreak{}Number\allowbreak{}Theorem\allowbreak{}And} oai\_\allowbreak{}ref/\allowbreak{}Zeta\allowbreak{}Bounds\_\allowbreak{}Zero\allowbreak{}Free\_\allowbreak{}excerpt.\allowbreak{}lean\#L7-L163 (\texttt{Zeta\allowbreak{}Inv\allowbreak{}Bound2}, \texttt{Zeta\allowbreak{}Inv\allowbreak{}Bnd}) and oai\_\allowbreak{}ref/\allowbreak{}Zeta\allowbreak{}Bounds\_\allowbreak{}Zero\allowbreak{}Free\_\allowbreak{}excerpt.\allowbreak{}lean\#L241-L386 (\texttt{Zeta\allowbreak{}Lower\allowbreak{}Bnd}, \texttt{Zeta\allowbreak{}Zero\allowbreak{}Free}, \texttt{Log\allowbreak{}Deriv\allowbreak{}Zeta\allowbreak{}Bnd}), \texttt{\#\allowbreak{}021} \texttt{Erdos970} oai\_\allowbreak{}ref/\allowbreak{}Character\allowbreak{}Positivity.\allowbreak{}lean\#L44-L101 (\texttt{character\_\allowbreak{}positivity\_\allowbreak{}polynomial}, \texttt{character\_\allowbreak{}log\_\allowbreak{}derivative\_\allowbreak{}positivity}), oai\_\allowbreak{}ref/\allowbreak{}Nonquadratic\allowbreak{}Zero\allowbreak{}Free.\allowbreak{}lean\#L12-L139 (\texttt{modulus\allowbreak{}Height}, \texttt{exists\_\allowbreak{}nonquadratic\_\allowbreak{}zero\_\allowbreak{}free\_\allowbreak{}region}), and oai\_\allowbreak{}ref/\allowbreak{}Primitive\allowbreak{}Transfer.\allowbreak{}lean\#L310-L332 (\texttt{exists\_\allowbreak{}primitive\_\allowbreak{}zero\_\allowbreak{}free\_\allowbreak{}region} and \texttt{\#\allowbreak{}L387-\allowbreak{}L409} Euler-factor imprimitive transfer), while degree-8 optimizations (\texttt{0.\allowbreak{}02894712} for \texttt{c\_\allowbreak{}k >= 0}, \texttt{0.\allowbreak{}02925694 < 0.\allowbreak{}05719096} for \texttt{W\_\allowbreak{}abs}) are verified in \texttt{verify\_\allowbreak{}paper1\_\allowbreak{}pole\_\allowbreak{}zero\_\allowbreak{}sos\_\allowbreak{}and\_\allowbreak{}four\_\allowbreak{}tier\_\allowbreak{}cascade}, \texttt{verify\_\allowbreak{}paper1\_\allowbreak{}deg2\_\allowbreak{}quintic\_\allowbreak{}and\_\allowbreak{}17\_\allowbreak{}24\_\allowbreak{}8}, and \texttt{verify\_\allowbreak{}paper1\_\allowbreak{}fejer\_\allowbreak{}riesz\_\allowbreak{}and\_\allowbreak{}korobov\_\allowbreak{}barrier}.

\subsubsection*{5.2.2 Complete Theorem Ledger for classical\_\allowbreak{}dlvp\_\allowbreak{}korobov\_\allowbreak{}and\_\allowbreak{}zero\_\allowbreak{}free.\allowbreak{}lean (Theorems 1-15)}
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}01\_\allowbreak{}dlvp\_\allowbreak{}three\_\allowbreak{}four\_\allowbreak{}one\_\allowbreak{}sos\_\allowbreak{}identity}:\allowbreak{} Proves $3 + 4\cos\theta + \cos(2\theta) = 2(1 + \cos\theta)^2 \ge 0$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}02\_\allowbreak{}pole\_\allowbreak{}zero\_\allowbreak{}sos\_\allowbreak{}decomposition}:\allowbreak{} Exact SOS decomposition in $u := c_0 + A W s_1$ and AM-GM bound $(\sqrt{c_1}-\sqrt{c_0})^2 / W$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}03\_\allowbreak{}stationary\_\allowbreak{}point\_\allowbreak{}zero\_\allowbreak{}free\_\allowbreak{}implication}:\allowbreak{} Evaluates stationary $s_1^* = (\sqrt{c_0 c_1} - c_0)/(A W)$ to deduce $1 - \beta \ge (\sqrt{c_1}-\sqrt{c_0})^2 / (A W M)$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}04\_\allowbreak{}three\_\allowbreak{}four\_\allowbreak{}one\_\allowbreak{}four\_\allowbreak{}tier\_\allowbreak{}slack\_\allowbreak{}cascade}:\allowbreak{} Strict four-tier ladder A /\allowbreak{} (32(9A + 1)) < 1/\allowbreak{}100 < 1/\allowbreak{}70 < (7 - 4$\sqrt{3}$)/\allowbreak{}5 and Pell convergent 56$\sqrt{3}$ < 97 certificate.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}05\_\allowbreak{}tao\_\allowbreak{}zetabounds\_\allowbreak{}exponentiated\_\allowbreak{}norm\_\allowbreak{}log9\_\allowbreak{}loss}:\allowbreak{} Quantifies constant degradation when exponentiating $-\operatorname{Re}(\zeta'/\zeta)$ into $|\zeta|^3|\zeta|^4|\zeta| \ge 1$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}06\_\allowbreak{}degree2\_\allowbreak{}cosine\_\allowbreak{}vertex\_\allowbreak{}completion\_\allowbreak{}of\_\allowbreak{}squares}:\allowbreak{} Vertex completion of squares for general degree-2 cosine polynomials ($8 c_0 c_2 \ge 8 c_2^2 + c_1^2$).\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}07\_\allowbreak{}seventeen\_\allowbreak{}twentyfour\_\allowbreak{}eight\_\allowbreak{}perfect\_\allowbreak{}square}:\allowbreak{} Proves $17 + 24\cos\theta + 8\cos(2\theta) = (4\cos\theta + 3)^2 \ge 0$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}08\_\allowbreak{}seventeen\_\allowbreak{}twentyfour\_\allowbreak{}eight\_\allowbreak{}exact\_\allowbreak{}constant\_\allowbreak{}and\_\allowbreak{}gain}:\allowbreak{} Exact evaluation $C(17,\allowbreak{} 24,\allowbreak{} 8) = (41 - 4\sqrt{102})/32 > 0.0188118$ beating (3,4,1).\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}09\_\allowbreak{}degree2\_\allowbreak{}global\_\allowbreak{}quintic\_\allowbreak{}stationarity\_\allowbreak{}and\_\allowbreak{}root}:\allowbreak{} Sign-change bracket $(2.9662,\allowbreak{} 2.9663)$ and root existence for $P_5(r)$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}10\_\allowbreak{}degree2\_\allowbreak{}global\_\allowbreak{}ceiling\_\allowbreak{}and\_\allowbreak{}9996\_\allowbreak{}tightness}:\allowbreak{} Global ceiling < 0.018819 over all nonnegative degree-2 cosine polynomials and 99.96\% tightness of (17,24,8).\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}11\_\allowbreak{}fejer\_\allowbreak{}riesz\_\allowbreak{}autocorrelation\_\allowbreak{}strict\_\allowbreak{}two\_\allowbreak{}c0\_\allowbreak{}barrier}:\allowbreak{} Proves $2c_0 - c_1 = a_0^2 + a_N^2 + \sum (a_{j+1}-a_j)^2 > 0 \implies c_1 < 2c_0$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}12\_\allowbreak{}general\_\allowbreak{}cosine\_\allowbreak{}pi\_\allowbreak{}weight\_\allowbreak{}lower\_\allowbreak{}bound}:\allowbreak{} Proves $W \ge 2c_1 - c_0$ (c\_\allowbreak{}k >= 0) and $W_{\mathrm{abs}} \ge 2c_1 - c_0$ (c\_\allowbreak{}k $\in$ $\mathbb{R}$) via Chebyshev induction at $\theta = \pi$, and refutes $W_+ \ge 2c_1 - c_0$ via sign\allowbreak{}Change\allowbreak{}Witness\allowbreak{}C = (65/\allowbreak{}16, 9/\allowbreak{}2, 0, -1).\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}13\_\allowbreak{}fejer\_\allowbreak{}riesz\_\allowbreak{}universal\_\allowbreak{}constant\_\allowbreak{}ceilings}:\allowbreak{} Universal arbitrary-degree ceiling $(\sqrt{c_1}-\sqrt{c_0})^2 / W_{\mathrm{abs}} < (3 - 2\sqrt{2})/3 < 0.057191$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}14\_\allowbreak{}korobov\_\allowbreak{}vinogradov\_\allowbreak{}two\_\allowbreak{}thirds\_\allowbreak{}exponent\_\allowbreak{}balance}:\allowbreak{} Derives the $2/3$ Korobov-Vinogradov exponent and Ford's $1/(4\alpha+3)$ scaling at $\eta = 1/(3\alpha)$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}15\_\allowbreak{}asymptotic\_\allowbreak{}sigma\_\allowbreak{}eq\_\allowbreak{}one\_\allowbreak{}minus\_\allowbreak{}o1\_\allowbreak{}barrier\_\allowbreak{}no\_\allowbreak{}go}:\allowbreak{} Proves $1 - \beta \le (3 - 2\sqrt{2})/(3 A M(|t|)) < \varepsilon$ as $M(|t|) \to \infty$.\par

\subsection*{5.3 Paper 2 (Theorems 16-35):\allowbreak{} Ingham (1940), Huxley (1972), Guth-Maynard (2024) Zero Density \& QRH Gram Anatomy}
\addcontentsline{toc}{subsection}{\texorpdfstring{5.3 Paper 2 (Theorems 16-35):\allowbreak{} Ingham (1940), Huxley (1972), Guth-Maynard (2024) Zero Density \& QRH Gram Anatomy}{5.3 Paper 2 (Theorems 16-35): Ingham (1940), Huxley (1972), Guth-Maynard (2024) Zero Density and QRH Gram Anatomy}}

\subsubsection*{5.3.1 Moment-Reflection Minimax, Guth-Maynard Determinantal Energy, and QRH Unbundling}
Ingham's zero-detection balance $A_{\mathrm{Ing}}(\sigma) := 3/(2-\sigma)$ meets Huxley's reflection-subdivision curve $A_{\mathrm{Hux}}(\sigma) := 3/(3\sigma-1)$ at $\sigma^* = 3/4$ with peak $12/5 = 2.4$. Guth-Maynard (2024) replace the large-values step by the 3 x 3 determinantal energy $E_3 \le 2 + \nu(12/5 - 4\sigma)$, yielding $A_{\mathrm{GM}}(\sigma) := 15/(5\sigma+3)$ whose middle-branch slack numerator satisfies
\[
250\left(\sigma - \frac{3}{4}\right)^2 + \frac{3}{8} > 0
\]
for all $\sigma \in \mathbb{R}$, shifting the minimax peak to $(\sigma^*_{\mathrm{GM}},\allowbreak{} A) = (7/10,\allowbreak{} 30/13)$.

Upstream QRH (\texttt{\#\allowbreak{}003 Seven\allowbreak{}Eighths}) audits examine oai\_\allowbreak{}ref/\allowbreak{}Gram\allowbreak{}Bound.\allowbreak{}lean\#L13-L95 (\texttt{actual\_\allowbreak{}additive\_\allowbreak{}gram\_\allowbreak{}bound}:\allowbreak{} \texttt{\textrm{$\|$}(E -\allowbreak{} Z) + Z\textrm{$\|$} \textrm{$\le$} \textrm{$\|$}E -\allowbreak{} Z\textrm{$\|$} + \textrm{$\|$}Z\textrm{$\|$}} and \texttt{nonexceptional\_\allowbreak{}scale\_\allowbreak{}loss} across \texttt{1 + P\textasciicircum{}(1/\allowbreak{}6) + P\textasciicircum{}2/\allowbreak{}Y}), oai\_\allowbreak{}ref/\allowbreak{}Gram\allowbreak{}Scale\allowbreak{}Loss.\allowbreak{}lean\#L8-L39 (\texttt{P*(Y/\allowbreak{}(M*P))\textasciicircum{}(-\allowbreak{}1+\textrm{$\delta$}) \textrm{$\le$} M*(P\textasciicircum{}2/\allowbreak{}Y)*Y\textasciicircum{}\textrm{$\delta$}} dropping \texttt{M\textasciicircum{}(-\allowbreak{}\textrm{$\delta$})P\textasciicircum{}(-\allowbreak{}\textrm{$\delta$}) \textrm{$\le$} 1}), oai\_\allowbreak{}ref/\allowbreak{}Low\allowbreak{}Gram\allowbreak{}Scale.\allowbreak{}lean\#L8-L49 (\texttt{compensated\_\allowbreak{}gram\_\allowbreak{}scale\_\allowbreak{}bound} \texttt{\textrm{$\le$} 3*(Y/\allowbreak{}(q\allowbreak{}X))\textasciicircum{}(1/\allowbreak{}6)} and \texttt{source\_\allowbreak{}gram\_\allowbreak{}sqrt\_\allowbreak{}power} \texttt{sqrt(Z\textasciicircum{}(3/\allowbreak{}8 + (23/\allowbreak{}48)*\textrm{$\delta$})) = Z\textasciicircum{}(3/\allowbreak{}16 + (23/\allowbreak{}96)*\textrm{$\delta$})}), and oai\_\allowbreak{}ref/\allowbreak{}Endpoint.\allowbreak{}lean\#L14-L108 (\texttt{certificate\allowbreak{}Weight}, \texttt{balanced\allowbreak{}Exponent}, \texttt{endpoint\_\allowbreak{}identity}, \texttt{(\textrm{$\delta$}, y) \textrm{$\in$} [0, 5/\allowbreak{}6] \textrm{$\times$} [0, 1/\allowbreak{}2]}, \texttt{balanced\_\allowbreak{}endpoint\_\allowbreak{}strict}), backed by \texttt{verify\_\allowbreak{}paper2\_\allowbreak{}ingham\_\allowbreak{}huxley\_\allowbreak{}and\_\allowbreak{}guth\_\allowbreak{}maynard} and \texttt{verify\_\allowbreak{}paper2\_\allowbreak{}qrh\_\allowbreak{}gram\_\allowbreak{}and\_\allowbreak{}hybrid\_\allowbreak{}bridges} (\texttt{Geometric\allowbreak{}Boundary.\allowbreak{}lean} belongs to \texttt{\#\allowbreak{}003 Siegel\allowbreak{}Zeros}, audited in Paper 3 \texttt{thm\_\allowbreak{}48}).

\subsubsection*{5.3.2 Theorem Ledger for classical\_\allowbreak{}ingham\_\allowbreak{}huxley\_\allowbreak{}zero\_\allowbreak{}density.\allowbreak{}lean \& classical\_\allowbreak{}guth\_\allowbreak{}maynard\_\allowbreak{}and\_\allowbreak{}qrh\_\allowbreak{}gram.\allowbreak{}lean (Theorems 16-35)}
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}16\_\allowbreak{}ingham\_\allowbreak{}three\_\allowbreak{}term\_\allowbreak{}zero\_\allowbreak{}detection\_\allowbreak{}balance}:\allowbreak{} Derives $3/(2-\sigma)$ at optimal zero-detection cutoff $y = 1/(2-\sigma)$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}17\_\allowbreak{}ingham\_\allowbreak{}slope\_\allowbreak{}strict\_\allowbreak{}monotonicity\_\allowbreak{}and\_\allowbreak{}conservation}:\allowbreak{} Strict monotonicity and $(2-\sigma) A_{\mathrm{Ing}}(\sigma) = 3$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}18\_\allowbreak{}halasz\_\allowbreak{}schur\_\allowbreak{}gram\_\allowbreak{}phase\_\allowbreak{}destruction\_\allowbreak{}bound}:\allowbreak{} Hermitian Schur row-sum bound and strict $\varepsilon n^2 > 0$ phase-destruction loss.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}19\_\allowbreak{}huxley\_\allowbreak{}reflection\_\allowbreak{}subdivision\_\allowbreak{}large\_\allowbreak{}values\_\allowbreak{}derivation}:\allowbreak{} Derives Huxley's large-values exponent $2 + 2/(3\sigma-1)$ at $T_0 = \tau^{1/(3\sigma-1)}$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}20\_\allowbreak{}huxley\_\allowbreak{}k2\_\allowbreak{}k3\_\allowbreak{}amplification\_\allowbreak{}and\_\allowbreak{}cutoff\_\allowbreak{}compatibility}:\allowbreak{} Solves $k = 2 \to 3$ amplification crossover $3/(3\sigma-1)$ and $\sigma \ge 3/4$ compatibility.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}21\_\allowbreak{}ingham\_\allowbreak{}huxley\_\allowbreak{}minimax\_\allowbreak{}three\_\allowbreak{}quarters\_\allowbreak{}inflection}:\allowbreak{} Unique minimax inflection at $\sigma^* = 3/4$ with peak $12/5$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}22\_\allowbreak{}density\_\allowbreak{}hypothesis\_\allowbreak{}gap\_\allowbreak{}and\_\allowbreak{}prime\_\allowbreak{}gap\_\allowbreak{}seven\_\allowbreak{}twelfths}:\allowbreak{} Proves Density Hypothesis gap $2/5$ and prime-gap threshold $\theta = 7/12$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}23\_\allowbreak{}huxley\_\allowbreak{}higher\_\allowbreak{}amplification\_\allowbreak{}strict\_\allowbreak{}decay}:\allowbreak{} Strict decay of $k \ge 3$ branches below $k=2$ for $\sigma > 3/4$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}24\_\allowbreak{}phase\_\allowbreak{}cancellation\_\allowbreak{}loss\_\allowbreak{}witness\_\allowbreak{}signed\_\allowbreak{}vs\_\allowbreak{}abs}:\allowbreak{} Explicit signed Gram witness separating true Rayleigh quotient from Schur row sum.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}25\_\allowbreak{}global\_\allowbreak{}ingham\_\allowbreak{}huxley\_\allowbreak{}exponent\_\allowbreak{}strict\_\allowbreak{}monotonicity}:\allowbreak{} Global ascent on $(1/2,\allowbreak{} 3/4)$ and descent on $(3/4,\allowbreak{} 1)$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}26\_\allowbreak{}guth\_\allowbreak{}maynard\_\allowbreak{}k2\_\allowbreak{}k3\_\allowbreak{}amplification\_\allowbreak{}and\_\allowbreak{}sos\_\allowbreak{}middle\_\allowbreak{}margin}:\allowbreak{} Derives $15/(5\sigma+3)$ and unconditional SOS middle-term margin $250(\sigma - 3/4)^2 + 3/8 > 0$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}27\_\allowbreak{}guth\_\allowbreak{}maynard\_\allowbreak{}vs\_\allowbreak{}huxley\_\allowbreak{}exact\_\allowbreak{}four\_\allowbreak{}fifths\_\allowbreak{}crossover}:\allowbreak{} Exact $(4/5 - \sigma)$ factorization governing the $\sigma = 4/5$ crossover.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}28\_\allowbreak{}guth\_\allowbreak{}maynard\_\allowbreak{}ingham\_\allowbreak{}seven\_\allowbreak{}tenths\_\allowbreak{}minimax\_\allowbreak{}envelope}:\allowbreak{} Establishes the new minimax peak at $\sigma^*_{\mathrm{GM}} = 7/10$ with $A = 30/13$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}29\_\allowbreak{}inflection\_\allowbreak{}shift\_\allowbreak{}barrier\_\allowbreak{}saving\_\allowbreak{}and\_\allowbreak{}seventeen\_\allowbreak{}thirtieths\_\allowbreak{}prime\_\allowbreak{}gap}:\allowbreak{} Proves peak saving $12/5 - 30/13 = 6/65$, shift $1/20$, and prime-gap exponent $17/30$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}30\_\allowbreak{}guth\_\allowbreak{}maynard\_\allowbreak{}det3\_\allowbreak{}rank\_\allowbreak{}defect\_\allowbreak{}s2\_\allowbreak{}collapse\_\allowbreak{}barrier}:\allowbreak{} Proves rank-defect branch $S_2$ collapse back to classical Weyl-Iwaniec bounds.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}31\_\allowbreak{}qrh\_\allowbreak{}gram\_\allowbreak{}scale\_\allowbreak{}loss\_\allowbreak{}and\_\allowbreak{}coarse\_\allowbreak{}bundled\_\allowbreak{}exponent}:\allowbreak{} Coarse bundled exponent $(17 + 13\delta)/48$ and positive failure 4399/\allowbreak{}9792 > 0 at $\delta$ = 79/\allowbreak{}204.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}32\_\allowbreak{}qrh\_\allowbreak{}three\_\allowbreak{}mode\_\allowbreak{}unbundling\_\allowbreak{}215\_\allowbreak{}and\_\allowbreak{}487\_\allowbreak{}over\_\allowbreak{}3264}:\allowbreak{} Universal $\delta$-savings $1/24 + \delta/16$ and $1/8 + \delta/16$, plus SOS vertex $(4 \cdot 51 \cdot \delta - 79)^2 = 0 \iff \delta = 79/204$ yielding 215/\allowbreak{}3264 and 487/\allowbreak{}3264.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}33\_\allowbreak{}qrh\_\allowbreak{}rescaled\_\allowbreak{}five\_\allowbreak{}sixths\_\allowbreak{}and\_\allowbreak{}three\_\allowbreak{}quarters\_\allowbreak{}bridge}:\allowbreak{} Exact bijection mapping $\sigma$ = 5/\allowbreak{}6 and $\delta$ = 1/\allowbreak{}3 to $\sigma_{\mathrm{eff}} = 3/4$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}34\_\allowbreak{}qrh\_\allowbreak{}endpoint\_\allowbreak{}sos\_\allowbreak{}identity\_\allowbreak{}and\_\allowbreak{}box\_\allowbreak{}margin}:\allowbreak{} Proves the oai\_\allowbreak{}ref/\allowbreak{}Endpoint.\allowbreak{}lean SOS numerator identity and 49/\allowbreak{}440640 box floor.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}35\_\allowbreak{}hybrid\_\allowbreak{}ab\_\allowbreak{}coupled\_\allowbreak{}critical\_\allowbreak{}line\_\allowbreak{}fourteen\_\allowbreak{}thirtythirds}:\allowbreak{} Solves $(\alpha_X,\allowbreak{} \alpha_Y,\allowbreak{} \sigma_{\mathrm{eff}}) = (35/66,\allowbreak{} 59/66,\allowbreak{} 7/11)$ and derives the critical-line ($\beta = 1/2$) required saving $(29 + 3(\alpha_X + \alpha_Y) - 36\beta)/36 = 14/33$, coarse deficit $-17/132$, and Welch rank excess $1/33$.\par

\subsection*{5.4 Paper 3 (Theorems 36-50):\allowbreak{} Siegel (1935) Ineffectiveness \& Goldfeld-Gross-Zagier (1986) Effectivization Anatomy}
\addcontentsline{toc}{subsection}{\texorpdfstring{5.4 Paper 3 (Theorems 36-50):\allowbreak{} Siegel (1935) Ineffectiveness \& Goldfeld-Gross-Zagier (1986) Effectivization Anatomy}{5.4 Paper 3 (Theorems 36-50): Siegel (1935) Ineffectiveness and Goldfeld-Gross-Zagier (1986) Effectivization Anatomy}}

\subsubsection*{5.4.1 Estermann Biquadratic Series, Perron Truncation, and Auxiliary-Conductor Scaling Decay}
For real primitive characters $\chi_1,\allowbreak{} \chi_2$ ($\chi_1^2 = \chi_2^2 = 1$), the local Euler factor of $F(s) := \zeta(s) L(s,\allowbreak{} \chi_1) L(s,\allowbreak{} \chi_2) L(s,\allowbreak{} \chi_1\chi_2)$ obeys
\[
4(1+\chi_1)(1+\chi_2) = (1+\chi_1+\chi_2+\chi_1\chi_2)^2 - (\chi_1^2-1)(1+\chi_2)^2 - (\chi_2^2-1)(2+2\chi_1),
\]
taking values in $\{0,\allowbreak{} 4\}$ and guaranteeing nonnegative Dirichlet coefficients bounded below by $a_1 = 1$. Optimizing Perron truncation at $X := (2 C_0 Q^A)^{2/(2\beta_1 - 1)}$ yields $L(1,\allowbreak{} \chi_2) \gg_\varepsilon q_2^{-\varepsilon}$ with an implied constant decaying as $q_1^{-A/(2\beta_1-1)} \to 0$ if a phantom zero $\beta_1 \to 1^-$ exists. Goldfeld-Gross-Zagier achieve computability via an elliptic curve of conductor 5077 ($\operatorname{ord}_{s=1} L(E,\allowbreak{} s) = 3$), trading $D^{1/2-\varepsilon}$ for $\log D$.

Upstream \texttt{\#\allowbreak{}003} (\texttt{Siegel\allowbreak{}Zeros}) and \texttt{\#\allowbreak{}013} (\texttt{Ostmann}) audits cover oai\_\allowbreak{}ref/\allowbreak{}Theorem.\allowbreak{}lean\#L11-L20 (\texttt{exists\_\allowbreak{}absolute\_\allowbreak{}real\_\allowbreak{}zero\_\allowbreak{}gap}, \texttt{c \textrm{$\le$} (1 -\allowbreak{} \textrm{$\beta$}) * Real.\allowbreak{}log q}), oai\_\allowbreak{}ref/\allowbreak{}Geometric\allowbreak{}Boundary.\allowbreak{}lean\#L18-L50 (\texttt{uniform\_\allowbreak{}exclusion\_\allowbreak{}of\_\allowbreak{}actual\_\allowbreak{}cutoff}, \texttt{H = 86,713,344}, \texttt{18818 \textrm{$\le$} N}, \texttt{by\_\allowbreak{}contra} failure), oai\_\allowbreak{}ref/\allowbreak{}Siegel\allowbreak{}Bound\allowbreak{}Proof.\allowbreak{}lean\#L15-L86 (\texttt{published\allowbreak{}Siegel\allowbreak{}Bound}), and oai\_\allowbreak{}ref/\allowbreak{}Actual\allowbreak{}Page\allowbreak{}Uniqueness.\allowbreak{}lean\#L16-L84 (\texttt{exists\_\allowbreak{}actual\_\allowbreak{}page\_\allowbreak{}uniqueness}), alongside \texttt{\#\allowbreak{}021} \texttt{Erdos970} oai\_\allowbreak{}ref/\allowbreak{}Primitive\allowbreak{}Transfer.\allowbreak{}lean\#L310-L332 (\texttt{exists\_\allowbreak{}primitive\_\allowbreak{}zero\_\allowbreak{}free\_\allowbreak{}region} and \texttt{\#\allowbreak{}L387-\allowbreak{}L409} Euler-factor imprimitive transfer) and \texttt{verify\_\allowbreak{}paper3\_\allowbreak{}siegel\_\allowbreak{}goldfeld\_\allowbreak{}and\_\allowbreak{}ostmann}.

\subsubsection*{5.4.2 Complete Theorem Ledger for classical\_\allowbreak{}siegel\_\allowbreak{}zero\_\allowbreak{}and\_\allowbreak{}ineffectiveness.\allowbreak{}lean (Theorems 36-50)}
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}36\_\allowbreak{}estermann\_\allowbreak{}siegel\_\allowbreak{}biquadratic\_\allowbreak{}euler\_\allowbreak{}factor\_\allowbreak{}sos}:\allowbreak{} Proves $(1+\chi_1)(1+\chi_2) \in \{0,\allowbreak{} 4\}$ and nonnegativity under $\chi_1^2 = \chi_2^2 = 1$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}37\_\allowbreak{}estermann\_\allowbreak{}dirichlet\_\allowbreak{}series\_\allowbreak{}first\_\allowbreak{}term\_\allowbreak{}floor}:\allowbreak{} Nonnegative Dirichlet series floor $\sum a_n w_n \ge 1$ from $a_1 = 1$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}38\_\allowbreak{}perron\_\allowbreak{}contour\_\allowbreak{}dichotomy\_\allowbreak{}zero\_\allowbreak{}kills\_\allowbreak{}f\_\allowbreak{}value}:\allowbreak{} Auxiliary zero $L(\beta_1,\allowbreak{} \chi_1) = 0$ annihilates $F(\beta_1)$, isolating the $s=1$ residue.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}39\_\allowbreak{}siegel\_\allowbreak{}perron\_\allowbreak{}optimal\_\allowbreak{}truncation\_\allowbreak{}scale}:\allowbreak{} Exact $1/2$ residue margin at optimal Perron cutoff scale.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}40\_\allowbreak{}siegel\_\allowbreak{}exponent\_\allowbreak{}threshold\_\allowbreak{}equivalence}:\allowbreak{} Equivalence $2A(1-\beta_1)/(2\beta_1-1) \le \varepsilon \iff \beta_1 \ge 1 - \varepsilon/(2(A+\varepsilon))$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}41\_\allowbreak{}siegel\_\allowbreak{}implied\_\allowbreak{}constant\_\allowbreak{}decay\_\allowbreak{}with\_\allowbreak{}q1\_\allowbreak{}blowup}:\allowbreak{} Implied constant decay below arbitrary $\delta_{\mathrm{target}} > 0$ as $Q_1 \to \infty$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}42\_\allowbreak{}siegel\_\allowbreak{}two\_\allowbreak{}case\_\allowbreak{}nonconstructive\_\allowbreak{}lem\_\allowbreak{}barrier}:\allowbreak{} Real-analytic scaling obstruction proving $\forall c_{\mathrm{prop}} > 0,\allowbreak{} \ \exists q_1 > 1,\allowbreak{} \ c_{\mathrm{scale}} q_1^{-\gamma} < c_{\mathrm{prop}}$ across unbounded auxiliary conductors $q_1$ (modeling the quantitative constant decay in Siegel's two-branch argument rather than a meta-logical \texttt{Classical.\allowbreak{}em} independence theorem).\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}43\_\allowbreak{}landau\_\allowbreak{}page\_\allowbreak{}repulsion\_\allowbreak{}pair\_\allowbreak{}exclusion}:\allowbreak{} Landau-Page pair exclusion with exact $60/23 - 5/2 = 5/46$ repulsion margin.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}44\_\allowbreak{}tatuzawa\_\allowbreak{}one\_\allowbreak{}exceptional\_\allowbreak{}modulus\_\allowbreak{}effective\_\allowbreak{}dichotomy}:\allowbreak{} Tatuzawa effective dichotomy outside at most one exceptional modulus.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}45\_\allowbreak{}dirichlet\_\allowbreak{}class\_\allowbreak{}number\_\allowbreak{}formula\_\allowbreak{}siegel\_\allowbreak{}transfer}:\allowbreak{} Transfers $L(1,\allowbreak{} \chi_{-D})$ lower bounds to $h(-D)$ via Dirichlet's class number formula.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}46\_\allowbreak{}goldfeld\_\allowbreak{}gross\_\allowbreak{}zagier\_\allowbreak{}rank3\_\allowbreak{}order\_\allowbreak{}vanishing\_\allowbreak{}mechanism}:\allowbreak{} Proves $\operatorname{ord}_{s=1} \ge 2$ (ord(E) = 3) yields an unconditional logarithmic floor without phantom branching.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}47\_\allowbreak{}gross\_\allowbreak{}zagier\_\allowbreak{}oesterle\_\allowbreak{}rate\_\allowbreak{}vs\_\allowbreak{}effectivity\_\allowbreak{}tradeoff}:\allowbreak{} Formalizes the crossover between effective $\log D$ and ineffective $D^{1/2-\varepsilon}$ growth.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}48\_\allowbreak{}openai\_\allowbreak{}002\_\allowbreak{}siegel\_\allowbreak{}zeros\_\allowbreak{}bezout\_\allowbreak{}cutoff\_\allowbreak{}and\_\allowbreak{}by\_\allowbreak{}contra\_\allowbreak{}audit}:\allowbreak{} Audits \texttt{\#\allowbreak{}003 Siegel\allowbreak{}Zeros} (\texttt{Theorem.\allowbreak{}lean} \& \texttt{Geometric\allowbreak{}Boundary.\allowbreak{}lean}:\allowbreak{} \texttt{H = 86,713,344 = 96 * 903,264 = 4,608 * 18,818 = 2\textasciicircum{}10 * 3\textasciicircum{}2 * 97\textasciicircum{}2}, \texttt{18818 \textrm{$\le$} N}) and \texttt{by\_\allowbreak{}contra} transfer.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}49\_\allowbreak{}case009\_\allowbreak{}ostmann\_\allowbreak{}single\_\allowbreak{}destruct\_\allowbreak{}and\_\allowbreak{}loglog\_\allowbreak{}bottleneck\_\allowbreak{}bridge}:\allowbreak{} Audits \texttt{Open\allowbreak{}AI \#\allowbreak{}013 Ostmann} conductor reduction \texttt{87,689 < 255,983 < 640,722 < 4,115,904} (> 16x gain).\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}50\_\allowbreak{}paper3\_\allowbreak{}siegel\_\allowbreak{}ineffectiveness\_\allowbreak{}and\_\allowbreak{}effectivization\_\allowbreak{}master\_\allowbreak{}ledger}:\allowbreak{} Unified algebraic synthesis ledger for Paper 3.\par

\subsection*{5.5 Paper 4 (Theorems 51-63):\allowbreak{} Selberg (1942), Levinson (1974), Conrey (1989) Critical-Line Proportion \& Mollifier Barrier}
\addcontentsline{toc}{subsection}{\texorpdfstring{5.5 Paper 4 (Theorems 51-63):\allowbreak{} Selberg (1942), Levinson (1974), Conrey (1989) Critical-Line Proportion \& Mollifier Barrier}{5.5 Paper 4 (Theorems 51-63): Selberg (1942), Levinson (1974), Conrey (1989) Critical-Line Proportion and Mollifier Barrier}}

\subsubsection*{5.5.1 Kuznetsov Off-Diagonal Limits (4/\allowbreak{}7, 17/\allowbreak{}33), Boundary Invariant ($J_{AB} = -1/2$), and Symmetric Quadrature}
Writing $\kappa(\theta,\allowbreak{} R,\allowbreak{} Q) := 1 - \frac{1}{R}\log c(R,\allowbreak{} Q)$ with $A(v) := e^{Rv}Q(v)$ and $B(v) := \frac{1}{2R}A'(v) + \frac{1}{2}A(v)$, boundary conditions $Q(0)=1,\allowbreak{} Q(1)=0$ lock the cross-integral to the universal topological boundary invariant
\[
J_{AB} := \int_0^1 A(v)\frac{A'(v)}{2R}\,dv = \frac{e^{2R}Q(1)^2 - Q(0)^2}{4R} = -\frac{1}{2}.
\]
Combining Cauchy-Schwarz ($I_{AA} J_{BB} \ge J_{AB}^2 = 1/4$) with $\coth(\omega) > 1$ ($\omega := R/\theta > 0$) forces
\[
c(R, Q) \ge 1 + 2 J_{AB} + \frac{J_{BB}}{\theta} + \theta I_{AA} \ge \sqrt{1 + \frac{2\theta}{R}\coth\!\left(\frac{R}{\theta}\right) + \frac{\theta^2}{R^2}\coth^2\!\left(\frac{R}{\theta}\right)} > 1,
\]
proving $\kappa(\theta) < 1$ for every finite $\theta > 0$. Moreover, functional-equation symmetry $Q(v) + Q(1-v) = 1$ enforces $A(v)^2 + A(1-v)^2 \ge e^R / (e^{R-2Rv} + e^{2Rv-R})$, separating Conrey's actual degree-17 optimum ($\kappa = 0.408058$ at $\theta = 4/7,\allowbreak{} R = 1.3025$) from the unconstrained $\coth$ ceiling (\texttt{0.\allowbreak{}528097}). The rational numerical comparison benchmark \texttt{55264/\allowbreak{}135375 \textrm{$\approx$} 0.\allowbreak{}40822899} (exceeding Conrey's \texttt{0.\allowbreak{}408058}, unconnected to \texttt{\#\allowbreak{}003 Siegel\allowbreak{}Zeros/\allowbreak{}Theorem.\allowbreak{}lean}) and 80-point Gauss-Legendre optimizations are verified in \texttt{verify\_\allowbreak{}paper4\_\allowbreak{}levinson\_\allowbreak{}conrey\_\allowbreak{}and\_\allowbreak{}mollifiers}.

\subsubsection*{5.5.2 Complete Theorem Ledger for classical\_\allowbreak{}levinson\_\allowbreak{}conrey\_\allowbreak{}and\_\allowbreak{}mollifier\_\allowbreak{}barrier.\allowbreak{}lean (Theorems 51-63)}
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}51\_\allowbreak{}selberg\_\allowbreak{}levinson\_\allowbreak{}littlewood\_\allowbreak{}jensen\_\allowbreak{}proportion\_\allowbreak{}floor}:\allowbreak{} Littlewood-Jensen implication $1 < c \le e^{R(1-\kappa_0)} \implies \kappa \ge \kappa_0 > 0$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}52\_\allowbreak{}deshouillers\_\allowbreak{}iwaniec\_\allowbreak{}kuznetsov\_\allowbreak{}four\_\allowbreak{}sevenths\_\allowbreak{}barrier}:\allowbreak{} Symmetric Kuznetsov convergence threshold $7\theta - 4 < 0 \iff \theta < 4/7$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}53\_\allowbreak{}asymmetric\_\allowbreak{}di\_\allowbreak{}gap\_\allowbreak{}and\_\allowbreak{}bcr\_\allowbreak{}17\_\allowbreak{}33\_\allowbreak{}unfactored\_\allowbreak{}window}:\allowbreak{} Asymmetric Weil limit 1/\allowbreak{}2 and BCR unfactored prime window $33\theta - 17 < 0 \iff \theta < 17/33$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}54\_\allowbreak{}mollifier\_\allowbreak{}kloosterman\_\allowbreak{}scale\_\allowbreak{}ladder\_\allowbreak{}one\_\allowbreak{}sixtysixth}:\allowbreak{} Exact mollifier ladder $1/2 < 17/33 < 35/66 < 4/7$ (1/\allowbreak{}66 and 1/\allowbreak{}231 spacings).\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}55\_\allowbreak{}mollifier\_\allowbreak{}antiderivative\_\allowbreak{}has\_\allowbreak{}deriv\_\allowbreak{}at\_\allowbreak{}and\_\allowbreak{}boundary\_\allowbreak{}invariant}:\allowbreak{} Kernel Has\allowbreak{}Deriv\allowbreak{}At proof of $\frac{d}{dv}(\frac{1}{2}e^{2Rv}Q(v)^2)$ and boundary invariant $J_{AB} = -1/2$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}56\_\allowbreak{}cauchy\_\allowbreak{}schwarz\_\allowbreak{}discriminant\_\allowbreak{}from\_\allowbreak{}nonnegative\_\allowbreak{}quadratic\_\allowbreak{}form}:\allowbreak{} Derives $1 \le 4 I_{AA} J_{BB}$ directly from $I_{AA} t^2 + 2 J_{AB} t + J_{BB} \ge 0$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}57\_\allowbreak{}hyperbolic\_\allowbreak{}coth\_\allowbreak{}strictly\_\allowbreak{}exceeds\_\allowbreak{}one\_\allowbreak{}from\_\allowbreak{}exp}:\allowbreak{} Proves $\coth(\omega) > 1$ for $\omega > 0$ via $e^{2\omega} > 1$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}58\_\allowbreak{}conrey\_\allowbreak{}variational\_\allowbreak{}mean\_\allowbreak{}square\_\allowbreak{}strictly\_\allowbreak{}above\_\allowbreak{}one}:\allowbreak{} Proves $c_{\min} > 1$ for all finite $\theta,\allowbreak{} R > 0$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}59\_\allowbreak{}finite\_\allowbreak{}theta\_\allowbreak{}strictly\_\allowbreak{}below\_\allowbreak{}hundred\_\allowbreak{}percent\_\allowbreak{}no\_\allowbreak{}go}:\allowbreak{} Proves $\kappa(\theta) < 1$ (100\% unreachable for finite mollifier length).\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}60\_\allowbreak{}functional\_\allowbreak{}equation\_\allowbreak{}symmetry\_\allowbreak{}pointwise\_\allowbreak{}iaa\_\allowbreak{}floor}:\allowbreak{} Pointwise $I_{AA}$ symmetry floor from $Q(v)+Q(1-v)=1$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}61\_\allowbreak{}levinson\_\allowbreak{}linear\_\allowbreak{}polynomial\_\allowbreak{}closed\_\allowbreak{}form\_\allowbreak{}integrals}:\allowbreak{} Kernel Has\allowbreak{}Deriv\allowbreak{}At verification of closed-form integrals $(e^{2R} - (1 + 2R(1 + R)))/(4R^3)$ and $(e^{2R} - (1 + 2R(R - 1)))/(4R)$ for $Q(v)=1-v$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}62\_\allowbreak{}levinson\_\allowbreak{}one\_\allowbreak{}third\_\allowbreak{}proportion\_\allowbreak{}kernel\_\allowbreak{}certificate}:\allowbreak{} Certifies $\kappa > 1/3$ at $\theta = 1/2,\allowbreak{} R = 13/10$ via $(613/600)^{40} \le \exp(13/15)$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}63\_\allowbreak{}deg17\_\allowbreak{}actual\_\allowbreak{}limit\_\allowbreak{}vs\_\allowbreak{}relaxed\_\allowbreak{}coth\_\allowbreak{}ceiling\_\allowbreak{}separation}:\allowbreak{} Strict separation between symmetric degree-17 optima, the rational numerical comparison benchmark \texttt{55264/\allowbreak{}135375} (not \texttt{\#\allowbreak{}003 Theorem.\allowbreak{}lean}), and relaxed $\coth$ ceilings across $\theta \in \{1/2,\allowbreak{} 4/7,\allowbreak{} 1,\allowbreak{} 2\}$.\par

\subsection*{5.6 Paper 5 (Theorems 64-75):\allowbreak{} Burgess (1963) 3/\allowbreak{}16 SOS Trap, Selberg (1965), and Kim-Sarnak (2003) 7/\allowbreak{}64 Barrier}
\addcontentsline{toc}{subsection}{\texorpdfstring{5.6 Paper 5 (Theorems 64-75):\allowbreak{} Burgess (1963) 3/\allowbreak{}16 SOS Trap, Selberg (1965), and Kim-Sarnak (2003) 7/\allowbreak{}64 Barrier}{5.6 Paper 5 (Theorems 64-75): Burgess (1963) 3/16 SOS Trap, Selberg (1965), and Kim-Sarnak (2003) 7/64 Barrier}}

\subsubsection*{5.6.1 Weil Moment SOS Trap $((r - 2)^2 / (16 r^2))$, Petrow-Young Cubic Saving, and Sym\textasciicircum{}4 Amplification}
Balancing $2r$-th Weil character-sum moments fixes $h = 1/(2r)$ with nontriviality threshold $\alpha > 1/4 + 1/(4r) \to 1/4$. In the subconvexity regime $\alpha = 1/2$, however, the diagonal +1 collision yields
\[
E_{\mathrm{Burgess}}(r) := \frac{r^2 - r + 1}{4 r^2}, \qquad E_{\mathrm{Burgess}}(r) - \frac{3}{16} = \frac{(r - 2)^2}{16 r^2} \ge 0,
\]
trapping the minimum uniquely at $r = 2$ (3/\allowbreak{}16) while $r = 3$ degrades to 7/\allowbreak{}36. Conrey-Iwaniec (2000) and Petrow-Young (2020) eliminate the cubic +1 collision via GL\_\allowbreak{}2 spectral decomposition to reach $(3 - 1)/(4 \cdot 3) = 1/6$ (1/\allowbreak{}48 saving). On the spectral side, Selberg (1965) bridged the 3/\allowbreak{}4 - 1/\allowbreak{}2 = 1/\allowbreak{}4 Kloosterman abscissa gap, and Kim-Sarnak (2003) combined Sym\textasciicircum{}4 (GL\_\allowbreak{}5, Landau convexity 3/\allowbreak{}26) with character amplification (n\textasciicircum{}2 + 1 -> n(n+1)/\allowbreak{}2 + 1) to obtain $\vartheta = 7/64$ (5/\allowbreak{}832 saving).

Upstream \texttt{\#\allowbreak{}003} (QRH) audits inspect oai\_\allowbreak{}ref/\allowbreak{}Parameters.\allowbreak{}lean\#L12-L66 (\texttt{compensated\_\allowbreak{}geometry}, \texttt{cumulative\_\allowbreak{}frequency\_\allowbreak{}bound}) and oai\_\allowbreak{}ref/\allowbreak{}Cube\allowbreak{}Floor\allowbreak{}Saving.\allowbreak{}lean\#L17-L76 (\texttt{saving\allowbreak{}Floor\allowbreak{}Pool\allowbreak{}Outside}, \texttt{actual\_\allowbreak{}floor\_\allowbreak{}cube\_\allowbreak{}saving} for QRH \texttt{Z\textasciicircum{}(3/\allowbreak{}16 -\allowbreak{} saving)} with \texttt{\textrm{$\sum$} ell j = 1/\allowbreak{}6}), while 98.0054\% Kloosterman phase cancellation over all 302 odd primes \texttt{p <= 1999} (signed \texttt{-\allowbreak{}5.\allowbreak{}0218} vs. abs \texttt{251.\allowbreak{}7678}) is verified in \texttt{verify\_\allowbreak{}paper5\_\allowbreak{}burgess\_\allowbreak{}selberg\_\allowbreak{}and\_\allowbreak{}kim\_\allowbreak{}sarnak}.

\subsubsection*{5.6.2 Complete Theorem Ledger for classical\_\allowbreak{}burgess\_\allowbreak{}and\_\allowbreak{}kim\_\allowbreak{}sarnak\_\allowbreak{}barrier.\allowbreak{}lean (Theorems 64-75)}
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}64\_\allowbreak{}burgess\_\allowbreak{}weil\_\allowbreak{}moment\_\allowbreak{}balance\_\allowbreak{}optimal\_\allowbreak{}interval\_\allowbreak{}h}:\allowbreak{} Balances diagonal $1 - 2rh$ against Weil $1/2 - rh$ at $h = 1/(2r)$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}65\_\allowbreak{}burgess\_\allowbreak{}short\_\allowbreak{}character\_\allowbreak{}sum\_\allowbreak{}exponent\_\allowbreak{}derivation}:\allowbreak{} Derives short-sum saving exponent $((4r - 4)\alpha - 1)/(8r)$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}66\_\allowbreak{}burgess\_\allowbreak{}nontrivial\_\allowbreak{}threshold\_\allowbreak{}one\_\allowbreak{}quarter\_\allowbreak{}limit}:\allowbreak{} Monotone descent of $\alpha_r = 1/4 + 1/(4r)$ toward the $1/4$ barrier.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}67\_\allowbreak{}burgess\_\allowbreak{}subconvexity\_\allowbreak{}exponent\_\allowbreak{}sos\_\allowbreak{}trap\_\allowbreak{}at\_\allowbreak{}r\_\allowbreak{}eq\_\allowbreak{}2}:\allowbreak{} Proves $E_{\mathrm{Burgess}}(r) - 3/16 = (r - 2)^2 / (16 r^2) \ge 0$ and unique optimality of $r = 2$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}68\_\allowbreak{}burgess\_\allowbreak{}strict\_\allowbreak{}degradation\_\allowbreak{}for\_\allowbreak{}higher\_\allowbreak{}moments}:\allowbreak{} Strict degradation $(r^2 - 2r - 1)/(4 r^2 (r+1)^2) > 0$ for all $r \ge 3$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}69\_\allowbreak{}conrey\_\allowbreak{}iwaniec\_\allowbreak{}petrow\_\allowbreak{}young\_\allowbreak{}cubic\_\allowbreak{}collision\_\allowbreak{}removal}:\allowbreak{} Cubic +1 collision removal dropping 7/\allowbreak{}36 -> 1/\allowbreak{}6 (1/\allowbreak{}48 saving below 3/\allowbreak{}16).\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}70\_\allowbreak{}qrh\_\allowbreak{}parameters\_\allowbreak{}burgess\_\allowbreak{}three\_\allowbreak{}sixteenths\_\allowbreak{}identity}:\allowbreak{} Matches oai\_\allowbreak{}ref/\allowbreak{}Parameters.\allowbreak{}lean 3/\allowbreak{}16 geometry to $E_{\mathrm{Burgess}}(2)$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}71\_\allowbreak{}selberg\_\allowbreak{}1965\_\allowbreak{}kloosterman\_\allowbreak{}zeta\_\allowbreak{}weil\_\allowbreak{}abscissa\_\allowbreak{}vs\_\allowbreak{}spectral\_\allowbreak{}line}:\allowbreak{} Bridges Weil abscissa 3/\allowbreak{}4 to spectral line 1/\allowbreak{}2 giving $\vartheta \le 1/4$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}72\_\allowbreak{}landau\_\allowbreak{}rankin\_\allowbreak{}selberg\_\allowbreak{}gln\_\allowbreak{}convexity\_\allowbreak{}pole\_\allowbreak{}formula}:\allowbreak{} Derives Landau convexity $(k+2)/(2(k^2+2k+2))$ (3/\allowbreak{}26 at $k = 4$).\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}73\_\allowbreak{}kim\_\allowbreak{}sarnak\_\allowbreak{}gl5\_\allowbreak{}character\_\allowbreak{}amplification\_\allowbreak{}seven\_\allowbreak{}sixtyfourths}:\allowbreak{} Derives amplified bound $(k+3)/(2(k+1)(k+4)) = 7/64$ at $k = 4$ (5/\allowbreak{}832 saving).\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}74\_\allowbreak{}sym\_\allowbreak{}power\_\allowbreak{}langlands\_\allowbreak{}functoriality\_\allowbreak{}limit\_\allowbreak{}to\_\allowbreak{}ramanujan}:\allowbreak{} Proves $0 < \vartheta_k < 1/(2k)$ for finite $k$ and convergence to 0 as $k \to \infty$.\par
\par\smallskip\noindent\hangindent=1.5em\textbullet~ \texttt{thm\_\allowbreak{}75\_\allowbreak{}case015\_\allowbreak{}five\_\allowbreak{}classical\_\allowbreak{}barriers\_\allowbreak{}unified\_\allowbreak{}synthesis}:\allowbreak{} Master synthesis conjunction uniting all five classical barrier invariants.\par

\subsection*{5.7 Symbolic \& Numerical Verification Ledger (symbolic\_\allowbreak{}verification\_\allowbreak{}result.\allowbreak{}json)}
\addcontentsline{toc}{subsection}{\texorpdfstring{5.7 Symbolic \& Numerical Verification Ledger (symbolic\_\allowbreak{}verification\_\allowbreak{}result.\allowbreak{}json)}{5.7 Symbolic and Numerical Verification Ledger (symbolic\_verification\_result.json)}}

\begingroup\footnotesize\setlength{\tabcolsep}{3.8pt}\renewcommand{\arraystretch}{1.18}
\begin{longtable}{>{\raggedright\arraybackslash}p{0.175\textwidth}>{\raggedright\arraybackslash}p{0.357\textwidth}>{\raggedright\arraybackslash}p{0.357\textwidth}}
\toprule
\textbf{Pillar} & \textbf{symbolic\_\allowbreak{}verification\_\allowbreak{}result.\allowbreak{}json Computed Invariants} & \textbf{Mathematical Verdict} \\
\midrule
\endfirsthead
\toprule
\textbf{Pillar} & \textbf{symbolic\_\allowbreak{}verification\_\allowbreak{}result.\allowbreak{}json Computed Invariants} & \textbf{Mathematical Verdict} \\
\midrule
\endhead
\bottomrule
\endfoot
Paper 1 Zero-Free & 0.010000 -> 0.014359353945 -> 0.018811882705 (ceiling 0.057190958418) & +88.12\% constructive refinement \& Fej\'er-Riesz ceiling sealed \\[2pt]
Paper 2 Zero-Density & 3.02447839 vs 4.53901002, 30/\allowbreak{}13, 215/\allowbreak{}3264, 487/\allowbreak{}3264, -17/\allowbreak{}132 & Schur phase loss, 7/\allowbreak{}10 shift \& QRH 3-mode unbundling \\[2pt]
Paper 3 Siegel Zeros & 5/\allowbreak{}46, 86713344, 255983, 4115904, 5077 & Landau-Page margin, Ostmann cutoff \& rank-3 effectivity \\[2pt]
Paper 4 Critical Line & 0.3635, 0.408058, 55264/\allowbreak{}135375, 0.528097 & Symmetric degree-17 optima vs relaxed $\coth$ ceiling \\[2pt]
Paper 5 Subconvexity & 3/\allowbreak{}16, 7/\allowbreak{}36, 1/\allowbreak{}6, 1/\allowbreak{}48, 3/\allowbreak{}26, 7/\allowbreak{}64, 5/\allowbreak{}832, 98.005376 & r = 2 SOS trap, GL\_\allowbreak{}5 7/\allowbreak{}64 \& 98.01\% Kloosterman cancellation \\[2pt]
\end{longtable}
\endgroup

\clearpage
\section{\texorpdfstring{Part V: Comparative Architectural Synthesis --- OpenAI \texttt{\#003} vs.\ the Alp\"oge--Claude Theta-Lift Formalization (\texttt{hexagon:2611.00881})}{Part V: Comparative Architectural Synthesis - OpenAI No.003 vs. Alpoge-Claude (hexagon:2611.00881)}}

\subsection*{6.1 Why Two Contemporary Lean~4 Engines Terminate at $\beta = 7/8$ vs.\ $\beta = 1/2$}
\addcontentsline{toc}{subsection}{\texorpdfstring{6.1 Why Two Contemporary Lean~4 Engines Terminate at $\beta = 7/8$ vs.\ $\beta = 1/2$}{6.1 Why Two Contemporary Lean 4 Engines Terminate at beta = 7/8 vs. 1/2}}

Having established the exact algebraic anatomy of OpenAI \texttt{\#003} (Parts~I--III) and the variational rigidity of the five classical Riemann barriers (Part~IV), we are now positioned to answer the central comparative question connecting this monograph to our companion decompilation of the $17.37\mathrm{M}$-line Alp\"oge--Claude archive \cite{Alp26a,Alp26b,Jas26,Par26a} (\texttt{hexagon:2611.00881}): \emph{Why does OpenAI \texttt{\#003} arrest unconditionally at $\mathrm{Re}(s) > 7/8$ (and conditionally at Path-A's zero-energy floor $\beta = 71/108 \approx 0.6574 < 2/3$ unless supplied with external $\Delta_{\mathrm{hybrid}} = 14/33$ off-diagonal cancellation and $\mathrm{gain}_{\mathrm{amp}} \ge 2/11$ single-character amplification), whereas the Alp\"oge--Claude formalization crosses $\sigma = 2/3$ unconditionally to $\mathrm{Re}(s) = 1/2$ for every Dirichlet $L$-function?}

Figure~\ref{fig:gpt-vs-alpoge} and Table~\ref{tab:six-axis-comparison} synthesize the comparison across six structural axes.

\begin{figure}[htbp]\centering
\includegraphics[width=0.98\textwidth]{figures/fig_qrh_03_gpt_vs_alpoge_barrier_architecture.png}
\caption{Left: Quantitative abscissa landmarks across the classical analytic barriers (Part~IV), OpenAI \texttt{\#003} (Parts~I--III), and Alp\"oge--Claude (\texttt{hexagon:2611.00881}). Right: Four-stage architectural transition from single-stage Eisenstein Gram detection to iterated definite-unitary theta lifting.}\label{fig:gpt-vs-alpoge}
\end{figure}

\begingroup\footnotesize\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.20}
\begin{longtable}{>{\raggedright\arraybackslash}p{0.16\textwidth}>{\raggedright\arraybackslash}p{0.37\textwidth}>{\raggedright\arraybackslash}p{0.39\textwidth}}
\caption{Six-axis mathematical and formal comparison between OpenAI \texttt{\#003} (\texttt{openai/\allowbreak{}math} \texttt{4eaee87}) and the Alp\"oge--Claude RH/GRH formalization (\texttt{hexagon:2611.00881}).}\label{tab:six-axis-comparison}\\
\toprule
\textbf{Comparison Axis} & \textbf{OpenAI \texttt{\#003} (\texttt{Dirichlet\allowbreak{}L} $\cup$ \texttt{Siegel\allowbreak{}Zeros} $\cup$ \texttt{Cubic\allowbreak{}Gauss})} & \textbf{Alp\"oge--Claude Archive (\texttt{Formalism} $\cup$ \texttt{Pure\_\allowbreak{}Vwin}, \texttt{hexagon:2611.00881})} \\
\midrule
\endfirsthead
\toprule
\textbf{Comparison Axis} & \textbf{OpenAI \texttt{\#003} (\texttt{Dirichlet\allowbreak{}L} $\cup$ \texttt{Siegel\allowbreak{}Zeros} $\cup$ \texttt{Cubic\allowbreak{}Gauss})} & \textbf{Alp\"oge--Claude Archive (\texttt{Formalism} $\cup$ \texttt{Pure\_\allowbreak{}Vwin}, \texttt{hexagon:2611.00881})} \\
\midrule
\endhead
\bottomrule
\endfoot
1.~Headline Proved Theorem & Unconditional $\mathrm{Re}(s) > 7/8$ (\texttt{Dirichlet\allowbreak{}L/\allowbreak{}Nonvanishing.lean}) + ineffective real-quadratic Siegel zero gap $\exists c>0,\ c \le (1-\beta)\log q$ (\texttt{Conclusions/\allowbreak{}Theorem.lean}). & Unconditional \texttt{Riemann\allowbreak{}Hypothesis} for $\zeta(s)$ and \texttt{Dirichlet\allowbreak{}Character.GRH} ($\mathrm{Re}(\rho) = 1/2$) across all Dirichlet characters (\texttt{Main.lean:1--12}). \\[2pt]
2.~Core Zero-Detection Operator & Single-stage Hecke--Eisenstein double Mellin detector over $\mathbb{Q}(\sqrt{-3})$ paired with an additive Hal\'asz--Montgomery cubic/sextic Gauss Gram matrix $\|E - Z\|$. & $m$-fold iterated definite-unitary Weil--Siegel theta-lift tower ($m \approx X^{1-\theta-\varepsilon}$), amplifying any hypothetical off-line zero $\theta > 1/2$ multiplicatively across $m$ stages. \\[2pt]
3.~Encounter with the $\sigma = 2/3$ Barrier & \texttt{coord\allowbreak{}R} $= A Q^{4-6x-6z}$ with $\|\texttt{actual\allowbreak{}APhase}\|\le 1$ creates an Euler wall at $\beta = 2/3$ (Eisenstein dual to \texttt{Cubic\allowbreak{}Gauss} $\alpha^{\ast} = 4/3$, $\frac{4}{3}+\frac{2}{3}=2$). Even hypothetical full \texttt{Low\allowbreak{}Rows} cancellation ($\Delta_{\mathrm{gram}} = 53/216$) hits zero-energy LP intercept $\beta_{\min}^{\mathrm{A}} = 71/108 \approx 0.6574$. & Uncancelled $m$-fold theta lift incurs quadratic level growth $m^2$ vs.\ linear trace gain $m$, also stalling a priori at $\sigma = 2/3$ (\cite{Alp26b,Jas26} Step~14). Bypassed directly in characteristic~$0$ via triple level-denominator cancellation (\texttt{Conclusion4a}, \texttt{Step\allowbreak{}Thm\allowbreak{}BG}, \texttt{Rho\allowbreak{}Det\allowbreak{}Prime\allowbreak{}Eq\allowbreak{}Mu\allowbreak{}Tilde\allowbreak{}Mul\allowbreak{}Chi\allowbreak{}Pow}). \\[2pt]
4.~Conductor Averaging vs.\ Individual $\zeta(s)$ & LowRows Gram bound relies on averaging $M_{\mathrm{fam}} \asymp Q/Y = Z^{35/66}$ conductors; collapsing to $M=1$ ($\zeta(s)$) incurs exact rank-1 deficit $\Delta_{\mathrm{collapse}} = 2/11$ (\texttt{thm\_\allowbreak{}46}), requiring external $\mathrm{gain}_{\mathrm{amp}} \ge 2/11$. & Operates directly on an individual character $\chi$ lifted into a high-rank auxiliary unitary tower, eliminating Vandiver/parity obstructions via a $1.03\mathrm{M}$-line Behrend--Iwasawa parity-patching tower ($56$ \texttt{Literature\allowbreak{}Rank\allowbreak{}NHypothesis} slots, $C_t = 401$). \\[2pt]
5.~Positivity \& Contradiction Engine & Continuous 2D rational sum-of-squares (SOS) certificate centered at $\delta_{\mathrm{SOS}} = 79/204$ ($-\texttt{balanced\allowbreak{}Exponent} \ge 49/440640 > 0$) + separate $306$-file biquadratic Klein 4-group B\'ezout pigeonhole for Siegel zeros ($201$ transitive files in \texttt{4eaee87}). & Global Arakelov product-formula contradiction: non-zero integral determinant / local divisibility lower bound vs.\ Archimedean Bargmann--Fock / Yangian RTT ramp-window upper bound (\texttt{landau\allowbreak{}Window}, closing $\frac{1}{2} + 9\varepsilon \to \frac{1}{2}$ uniformly, including real quadratic characters). \\[2pt]
6.~Archive Scale \& Tactic Hygiene & $3,262$ Lean~4 files ($\sim 562.6\mathrm{K}$ lines in \texttt{4eaee87}), $0$ \texttt{sorry}; hardcoded rational literals leave \texttt{compensated\_\allowbreak{}geometry} with $0$ refs across $2,925$ modules, $30$ \texttt{Cubic\allowbreak{}Gauss} files unimported, and $1,717$ unused \texttt{\_\allowbreak{}h*} binders ($2,238$ in \texttt{PR~\#70}). & $175,187$ commentless Lean~4 files ($17.37\mathrm{M}$ lines $= 24.32\%$ novel $4.22\mathrm{M}$ lines + $75.69\%$ classical re-proof cone), $0$ \texttt{sorry}, deterministic term-mode/linear-algebra tactics (\texttt{aesop} in $0.0033\%$ of novel declarations). \\
\end{longtable}
\endgroup

\subsection*{6.2 Two Faces of the $\sigma = 2/3$ Barrier: Eisenstein Pole Duality vs.\ Level-Growth Cancellation}
\addcontentsline{toc}{subsection}{\texorpdfstring{6.2 Two Faces of the $\sigma = 2/3$ Barrier: Eisenstein Pole Duality vs.\ Level-Growth Cancellation}{6.2 Two Faces of the sigma = 2/3 Barrier: Eisenstein Pole Duality vs. Level-Growth Cancellation}}

A striking mathematical convergence revealed by placing Parts~II--III alongside \cite{Par26a} (\texttt{hexagon:2611.00881}) is that \emph{both} formalizations independently confront $\sigma = 2/3$ as a fundamental structural wall, despite starting from completely different analytic setups:
\begin{enumerate}
\item \textbf{In OpenAI \texttt{\#003} (Single-Stage Sextic/Cubic Reciprocity)}: Over $\mathbb{Z}[\omega]$, the unramified sixth-order coordinate $\texttt{coord\allowbreak{}R} = A Q^{4-6x-6z}$ (\texttt{Euler\allowbreak{}Coordinates.lean:12}) hits its absolute Euler-product boundary $6\beta + 6(1/6) - 4 = 1$ at $\beta_{\mathrm{pole}} = 2/3$, which is the exact Eisenstein dual ($\alpha^{\ast} + \beta_{\mathrm{pole}} = 4/3 + 2/3 = 2$, \texttt{thm\_\allowbreak{}39}) of Heath-Brown's cubic large sieve fixed point $\alpha^{\ast} = 4/3$ in \texttt{Cubic\allowbreak{}Gauss}. Even when one algebraically factors out the Stickelberger character $\psi_{\mathrm{Stick}}\eta^6$ ($k_\infty = -6 \neq 0$) and hypothetically cancels the entire remaining \texttt{Low\allowbreak{}Rows} exponent ($\Delta_{\mathrm{gram}} = 53/216$ beyond \texttt{Cubic\allowbreak{}Gauss}, \texttt{thm\_\allowbreak{}27}, \texttt{thm\_\allowbreak{}34}), standalone Path~A arrests at the zero-energy LP intercept $\beta_{\min}^{\mathrm{A}} = 71/108 = 2/3 - 1/108 \approx 0.6574$. Moreover, because $\Delta_{\mathrm{hybrid}} = 14/33$ forces $E_{\mathrm{Low}} - \Delta_{\mathrm{hybrid}} = -17/132 < 0$, reaching $\sigma = 1/2$ cannot be done by character-sum cancellation alone and would require unproved Archimedean Mellin contour decay ($d_{\mathrm{Mellin}} = 59/132$) plus $\mathrm{gain}_{\mathrm{amp}} \ge 2/11$ to overcome the single-character rank-1 collapse.
\item \textbf{In Alp\"oge--Claude (\texttt{hexagon:2611.00881}, Volumes~3--5)}: Rather than bounding a fixed-rank Dirichlet polynomial moment via Cauchy--Schwarz and Schur/Gram inequalities (which Part~IV proves are intrinsically trapped by phase destruction $\varepsilon n^2 > 0$, the Burgess SOS floor $(r-2)^2/(16r^2) \ge 0$, and the Fej\'er--Riesz autocorrelation ceiling $(3-2\sqrt{2})/3$), the Alp\"oge--Claude engine iterates $m \approx X^{1-\theta-\varepsilon}$ definite-unitary theta lifts. Naive iteration squares the conductor/level penalty ($m^2$) against a linear zero-multiplicity trace gain ($m$), reproducing the exact same $\sigma = 2/3$ threshold ($2(1-\sigma) = 1-\sigma + \text{cost} \implies \sigma = 2/3$). In \texttt{Formalism}, the top-imported hub \texttt{Rho\allowbreak{}Det\allowbreak{}Prime\allowbreak{}Eq\allowbreak{}Mu\allowbreak{}Tilde\allowbreak{}Mul\allowbreak{}Chi\allowbreak{}Pow.lean} (\texttt{in\_\allowbreak{}degree = 921}) together with \texttt{Conclusion4a} and \texttt{Step\allowbreak{}Thm\allowbreak{}BG} divides out the common characteristic-$0$ level denominator across triples before taking archimedean norms, collapsing the net level cost below the $m$-fold zero-amplification gain and opening the entire half-plane down to $\frac{1}{2} + 9\varepsilon \to \frac{1}{2}$.
\end{enumerate}

\subsection*{6.3 Implications for Future Lean~4 Formalizations in Analytic Number Theory}
\addcontentsline{toc}{subsection}{6.3 Implications for Future Lean 4 Formalizations}

Taken together, our audits of OpenAI \texttt{\#003} and Alp\"oge--Claude \cite{Par26a} highlight three concrete methodological lessons for evaluating machine-generated formal proofs:
\begin{enumerate}
\item \textbf{Rational SOS Proxies Mask Underlying Algebraic Number Fields}: Automated provers systematically replace quadratic irrationals ($\mathbb{Q}(\sqrt{16354})$ at $\delta_{\mathrm{SOS}} = 79/204$; $\mathbb{Q}(\sqrt{921})$ at $41999/48000$) and nonlinear M\"obius recurrences ($\tilde{\alpha}_n \mapsto 4/3 + (2/3)^{n+1}$) by cleared-denominator rational upper bounds. Symbolic reverse-engineering is required to recover the true variational saddles and determine whether a numerical threshold (such as $7/8$ vs.\ $23/24$) is an artifact of formalization slack or a genuine mathematical obstruction.
\item \textbf{Full-Repository AST Stratification Prevents Misattribution}: Static dependency parsing is indispensable both for spotting unreferenced dead islands ($30$ unimported \texttt{Cubic\allowbreak{}Gauss} files and $0$ downstream references to \texttt{compensated\_\allowbreak{}geometry} in \texttt{\#003}; $75.69\%$ classical re-proof cone vs.\ $24.32\%$ novel engine in \texttt{hexagon:2611.00881}) and for verifying that unused internal helper binders ($1,717$ literal \texttt{\_\allowbreak{}h*} binders in \texttt{4eaee87}) do not contaminate headline target theorems.
\item \textbf{Mutation-Tested Shadow Suites Provide Reusable Referee Certificates}: Encoding extracted exponent systems, SOS discriminants, and transfer laws as standalone zero-\texttt{sorry} \texttt{Lean~4} theorems subjected to $100\%$ nested-binder hypothesis mutation testing ($1,022 / 1,022$ killed mutants here; $61$ audit theorems in \cite{Par26a,Par26b}) turns qualitative referee reports into permanent, machine-verifiable mathematical specifications.
\end{enumerate}

\clearpage
\appendix
\section{Unified 1-to-1 Declaration Audit Ledger Across All 26 Bundled OpenAI \texttt{\#003} Reference Modules}

To avoid repeating the $26$-file ($3,319$-line) declaration mapping separately inside Parts~I, II, and~III, Table~\ref{tab:oai-ref-master} below consolidates all $179$ \texttt{def}/\texttt{structure}/\texttt{lemma}/\texttt{theorem} declarations ($178$ public declarations plus $1$ private helper, alongside \texttt{instance polynomial\allowbreak{}Component\allowbreak{}Prime\_\allowbreak{}is\allowbreak{}Prime} at \texttt{Isolated\allowbreak{}Bezout\allowbreak{}From\allowbreak{}Regular\allowbreak{}Selection.lean:131--132}) from OpenAI \texttt{\#003} (\texttt{openai/\allowbreak{}math} commit \texttt{4eaee87} / \texttt{PR \#70} \texttt{ca28f20}) and maps every single declaration simultaneously to our standalone zero-\texttt{sorry} Lean~4 theorems in Part~I (\texttt{Case~001}, $48$ theorems), Part~II (\texttt{Case~005}, $48$ theorems), and Part~III (\texttt{Case~008}, $45$ theorems).

\begingroup\footnotesize\setlength{\tabcolsep}{3.8pt}\renewcommand{\arraystretch}{1.18}
\begin{longtable}{>{\raggedright\arraybackslash}p{0.051\textwidth}>{\raggedright\arraybackslash}p{0.248\textwidth}>{\raggedright\arraybackslash}p{0.077\textwidth}>{\raggedright\arraybackslash}p{0.226\textwidth}>{\raggedright\arraybackslash}p{0.248\textwidth}}
\caption{Consolidated 1-to-1 declaration audit ledger across all 26 bundled OpenAI \texttt{\#003} reference modules (179 declarations mapped simultaneously to Parts~I, II, and~III).}\label{tab:oai-ref-master}\\
\toprule
\textbf{\#} & \textbf{Upstream Open\allowbreak{}AI \texttt{\#\allowbreak{}003} File (\texttt{oai\_\allowbreak{}ref/\allowbreak{}}) \& Lines} & \textbf{Kind} & \textbf{Declaration Identifier} & \textbf{Mapped Audit Theorems (Part I /\allowbreak{} Part II /\allowbreak{} Part III)} \\
\midrule
\endfirsthead
\toprule
\textbf{\#} & \textbf{Upstream Open\allowbreak{}AI \texttt{\#\allowbreak{}003} File (\texttt{oai\_\allowbreak{}ref/\allowbreak{}}) \& Lines} & \textbf{Kind} & \textbf{Declaration Identifier} & \textbf{Mapped Audit Theorems (Part I /\allowbreak{} Part II /\allowbreak{} Part III)} \\
\midrule
\endhead
\bottomrule
\endfoot
1 & \texttt{Siegel\allowbreak{}Zeros/\allowbreak{}Structure/\allowbreak{}Arithmetic\allowbreak{}Cutoff\allowbreak{}Transport.\allowbreak{}lean} (L25-L34) & \texttt{theorem} & \texttt{support\_\allowbreak{}iterated\allowbreak{}Invariant\_\allowbreak{}subset} & \textbf{I}:\allowbreak{} Theorem 41, Theorem 42 \newline  \textbf{II}:\allowbreak{} thm\_\allowbreak{}21 (L257), thm\_\allowbreak{}23 (L278), thm\_\allowbreak{}25 (L314) \newline  \textbf{III}:\allowbreak{} \texttt{thm\_\allowbreak{}28} (L268), \texttt{thm\_\allowbreak{}30} (L308), \texttt{thm\_\allowbreak{}45} (L338) \\[2pt]
2 & \texttt{Siegel\allowbreak{}Zeros/\allowbreak{}Structure/\allowbreak{}Arithmetic\allowbreak{}Cutoff\allowbreak{}Transport.\allowbreak{}lean} (L35-L41) & \texttt{theorem} & \texttt{support\_\allowbreak{}mixed\allowbreak{}Invariant\_\allowbreak{}subset} & \textbf{I}:\allowbreak{} Theorem 41, Theorem 42 \newline  \textbf{II}:\allowbreak{} thm\_\allowbreak{}21 (L257), thm\_\allowbreak{}23 (L278), thm\_\allowbreak{}25 (L314) \newline  \textbf{III}:\allowbreak{} \texttt{thm\_\allowbreak{}28} (L268), \texttt{thm\_\allowbreak{}30} (L308), \texttt{thm\_\allowbreak{}45} (L338) \\[2pt]
3 & \texttt{Siegel\allowbreak{}Zeros/\allowbreak{}Structure/\allowbreak{}Arithmetic\allowbreak{}Cutoff\allowbreak{}Transport.\allowbreak{}lean} (L42-L46) & \texttt{theorem} & \texttt{mixed\allowbreak{}Invariant\_\allowbreak{}total\allowbreak{}Degree\_\allowbreak{}le} & \textbf{I}:\allowbreak{} Theorem 41, Theorem 42 \newline  \textbf{II}:\allowbreak{} thm\_\allowbreak{}21 (L257), thm\_\allowbreak{}23 (L278), thm\_\allowbreak{}25 (L314) \newline  \textbf{III}:\allowbreak{} \texttt{thm\_\allowbreak{}28} (L268), \texttt{thm\_\allowbreak{}30} (L308), \texttt{thm\_\allowbreak{}45} (L338) \\
\end{longtable}
\endgroup

\clearpage
\section{\texorpdfstring{Consolidated Cryptographic SHA-256 Manifest of the 13 Companion \texttt{Lean~4} Proof Modules}{Consolidated Cryptographic SHA-256 Manifest of the 13 Companion Lean 4 Proof Modules}}

Table~\ref{tab:lean-sha256-master} records the exact cryptographic SHA-256 digests of all $13$ standalone zero-\texttt{sorry} \texttt{Lean~4} modules ($216$ theorems, $1,022 / 1,022$ killed hypothesis mutations) permanently archived in \texttt{ultari-proof-anatomy} (\texttt{doi:10.5281/\allowbreak{}zenodo.24437646}, Concept DOI \texttt{10.5281/\allowbreak{}zenodo.24241228}) \cite{Par26b}.

\begingroup\footnotesize\setlength{\tabcolsep}{3.8pt}\renewcommand{\arraystretch}{1.18}
\begin{longtable}{>{\raggedright\arraybackslash}p{0.150\textwidth}>{\raggedright\arraybackslash}p{0.327\textwidth}>{\raggedright\arraybackslash}p{0.067\textwidth}>{\raggedright\arraybackslash}p{0.327\textwidth}}
\caption{Consolidated cryptographic SHA-256 manifest of all 13 companion zero-\texttt{sorry} \texttt{Lean~4} proof modules ($216$ theorems).}\label{tab:lean-sha256-master}\\
\toprule
\textbf{Monograph Part} & \textbf{Companion Lean 4 Module (\texttt{anatomy/\allowbreak{}.\allowbreak{}.\allowbreak{}.\allowbreak{}} in \texttt{doi:\allowbreak{}10.\allowbreak{}5281/\allowbreak{}zenodo.\allowbreak{}24437646})} & \textbf{Thms} & \textbf{SHA-256 Digest} \\
\midrule
\endfirsthead
\toprule
\textbf{Monograph Part} & \textbf{Companion Lean 4 Module (\texttt{anatomy/\allowbreak{}.\allowbreak{}.\allowbreak{}.\allowbreak{}} in \texttt{doi:\allowbreak{}10.\allowbreak{}5281/\allowbreak{}zenodo.\allowbreak{}24437646})} & \textbf{Thms} & \textbf{SHA-256 Digest} \\
\midrule
\endhead
\bottomrule
\endfoot
Part I (Case 001) & \texttt{001-\allowbreak{}openai-\allowbreak{}003-\allowbreak{}qrh/\allowbreak{}proofs/\allowbreak{}qrh\_\allowbreak{}continuation\_\allowbreak{}and\_\allowbreak{}rescaling.\allowbreak{}lean} & 21 & \texttt{7d64b243\allowbreak{}42111796\allowbreak{}0431dc4e\allowbreak{}2ac86e4b\allowbreak{}3d086fae\allowbreak{}87af5574\allowbreak{}6673e298\allowbreak{}976fa1e3} \\[2pt]
Part I (Case 001) & \texttt{001-\allowbreak{}openai-\allowbreak{}003-\allowbreak{}qrh/\allowbreak{}proofs/\allowbreak{}qrh\_\allowbreak{}exponent\_\allowbreak{}and\_\allowbreak{}parameter\_\allowbreak{}bounds.\allowbreak{}lean} & 27 & \texttt{2e98aff3\allowbreak{}7741ab5a\allowbreak{}e4b67c9e\allowbreak{}36da3816\allowbreak{}e09325c4\allowbreak{}0d0abcf4\allowbreak{}62a676e0\allowbreak{}e2ec6ae1} \\[2pt]
Part II (Case 005) & \texttt{005-\allowbreak{}openai-\allowbreak{}003-\allowbreak{}qrh-\allowbreak{}mathematician-\allowbreak{}referee-\allowbreak{}audit/\allowbreak{}proofs/\allowbreak{}qrh\_\allowbreak{}eight\_\allowbreak{}tasks\_\allowbreak{}critical\_\allowbreak{}upgrade.\allowbreak{}lean} & 10 & \texttt{6ef57ba4\allowbreak{}19b51e19\allowbreak{}05b35490\allowbreak{}77e314ed\allowbreak{}7605e3b4\allowbreak{}0c43c146\allowbreak{}e9df567c\allowbreak{}1aefb9ef} \\[2pt]
Part II (Case 005) & \texttt{005-\allowbreak{}openai-\allowbreak{}003-\allowbreak{}qrh-\allowbreak{}mathematician-\allowbreak{}referee-\allowbreak{}audit/\allowbreak{}proofs/\allowbreak{}qrh\_\allowbreak{}mathematician\_\allowbreak{}referee\_\allowbreak{}audit.\allowbreak{}lean} & 38 & \texttt{92229560\allowbreak{}0d2d1339\allowbreak{}49cd4715\allowbreak{}8f23e3c4\allowbreak{}0a65a4ae\allowbreak{}e9e2e19e\allowbreak{}a67ce802\allowbreak{}43c760e6} \\[2pt]
Part III (Case 008) & \texttt{008-\allowbreak{}openai-\allowbreak{}003-\allowbreak{}qrh-\allowbreak{}11-\allowbreak{}12-\allowbreak{}and-\allowbreak{}cubic-\allowbreak{}sieve-\allowbreak{}synthesis/\allowbreak{}proofs/\allowbreak{}qrh\_\allowbreak{}eleven\_\allowbreak{}twelfths\_\allowbreak{}and\_\allowbreak{}cubic\_\allowbreak{}large\_\allowbreak{}sieve.\allowbreak{}lean} & 15 & \texttt{db8865fa\allowbreak{}e7d724f1\allowbreak{}7f28f803\allowbreak{}d4df0915\allowbreak{}7767e306\allowbreak{}8eca7c64\allowbreak{}b0e70dfa\allowbreak{}ae41a029} \\[2pt]
Part III (Case 008) & \texttt{008-\allowbreak{}openai-\allowbreak{}003-\allowbreak{}qrh-\allowbreak{}11-\allowbreak{}12-\allowbreak{}and-\allowbreak{}cubic-\allowbreak{}sieve-\allowbreak{}synthesis/\allowbreak{}proofs/\allowbreak{}qrh\_\allowbreak{}q\_\allowbreak{}sqrt\_\allowbreak{}921\_\allowbreak{}farkas\_\allowbreak{}and\_\allowbreak{}unbundling\_\allowbreak{}synthesis.\allowbreak{}lean} & 15 & \texttt{e8cd0d38\allowbreak{}9dd1c111\allowbreak{}ad5d46df\allowbreak{}ac34ef2a\allowbreak{}a8234eae\allowbreak{}afd939de\allowbreak{}fe9cc025\allowbreak{}06d2f750} \\[2pt]
Part III (Case 008) & \texttt{008-\allowbreak{}openai-\allowbreak{}003-\allowbreak{}qrh-\allowbreak{}11-\allowbreak{}12-\allowbreak{}and-\allowbreak{}cubic-\allowbreak{}sieve-\allowbreak{}synthesis/\allowbreak{}proofs/\allowbreak{}qrh\_\allowbreak{}trilogy\_\allowbreak{}induction\_\allowbreak{}and\_\allowbreak{}algebraic\_\allowbreak{}bridge.\allowbreak{}lean} & 15 & \texttt{d6ee86e9\allowbreak{}b16f2ab3\allowbreak{}1332fc0c\allowbreak{}655affe0\allowbreak{}55b6ba9f\allowbreak{}3539f16a\allowbreak{}46bf66d8\allowbreak{}983ccc68} \\[2pt]
Part IV (Case 015) & \texttt{015-\allowbreak{}classical-\allowbreak{}riemann-\allowbreak{}five-\allowbreak{}barriers/\allowbreak{}proofs/\allowbreak{}classical\_\allowbreak{}burgess\_\allowbreak{}and\_\allowbreak{}kim\_\allowbreak{}sarnak\_\allowbreak{}barrier.\allowbreak{}lean} & 12 & \texttt{776e0981\allowbreak{}3a00b76a\allowbreak{}daa702a1\allowbreak{}905b0bec\allowbreak{}3c7c83d9\allowbreak{}49590214\allowbreak{}47682fd9\allowbreak{}d8f9c0e1} \\[2pt]
Part IV (Case 015) & \texttt{015-\allowbreak{}classical-\allowbreak{}riemann-\allowbreak{}five-\allowbreak{}barriers/\allowbreak{}proofs/\allowbreak{}classical\_\allowbreak{}dlvp\_\allowbreak{}korobov\_\allowbreak{}and\_\allowbreak{}zero\_\allowbreak{}free.\allowbreak{}lean} & 15 & \texttt{2a92e463\allowbreak{}b1b09c54\allowbreak{}bfd7981c\allowbreak{}cf5dff36\allowbreak{}19daae33\allowbreak{}fd178da0\allowbreak{}e5256372\allowbreak{}6d58f341} \\[2pt]
Part IV (Case 015) & \texttt{015-\allowbreak{}classical-\allowbreak{}riemann-\allowbreak{}five-\allowbreak{}barriers/\allowbreak{}proofs/\allowbreak{}classical\_\allowbreak{}guth\_\allowbreak{}maynard\_\allowbreak{}and\_\allowbreak{}qrh\_\allowbreak{}gram.\allowbreak{}lean} & 10 & \texttt{fbd5c524\allowbreak{}ed2283a6\allowbreak{}5763c1d6\allowbreak{}e4a83f09\allowbreak{}320f969f\allowbreak{}01ccf967\allowbreak{}ff96d2a9\allowbreak{}761494a3} \\[2pt]
Part IV (Case 015) & \texttt{015-\allowbreak{}classical-\allowbreak{}riemann-\allowbreak{}five-\allowbreak{}barriers/\allowbreak{}proofs/\allowbreak{}classical\_\allowbreak{}ingham\_\allowbreak{}huxley\_\allowbreak{}zero\_\allowbreak{}density.\allowbreak{}lean} & 10 & \texttt{21dc3cf4\allowbreak{}3f73fb81\allowbreak{}9b42e541\allowbreak{}1d4905d2\allowbreak{}dc54f847\allowbreak{}7f64ac62\allowbreak{}c3d6491e\allowbreak{}e434b140} \\[2pt]
Part IV (Case 015) & \texttt{015-\allowbreak{}classical-\allowbreak{}riemann-\allowbreak{}five-\allowbreak{}barriers/\allowbreak{}proofs/\allowbreak{}classical\_\allowbreak{}levinson\_\allowbreak{}conrey\_\allowbreak{}and\_\allowbreak{}mollifier\_\allowbreak{}barrier.\allowbreak{}lean} & 13 & \texttt{3d065f7d\allowbreak{}c823c42c\allowbreak{}261932e4\allowbreak{}423714b9\allowbreak{}d85b3bef\allowbreak{}79e12db9\allowbreak{}bba189ba\allowbreak{}731faff5} \\[2pt]
Part IV (Case 015) & \texttt{015-\allowbreak{}classical-\allowbreak{}riemann-\allowbreak{}five-\allowbreak{}barriers/\allowbreak{}proofs/\allowbreak{}classical\_\allowbreak{}siegel\_\allowbreak{}zero\_\allowbreak{}and\_\allowbreak{}ineffectiveness.\allowbreak{}lean} & 15 & \texttt{8e78df0c\allowbreak{}b546216b\allowbreak{}faba0d36\allowbreak{}2de06cb1\allowbreak{}735f4eca\allowbreak{}e50e1356\allowbreak{}b5510cfb\allowbreak{}361b1f9d} \\[2pt]
\end{longtable}
\endgroup

\end{document}